\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1in,right=1in,top=1.00in,bottom=1in,headheight=22pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype,fancyhdr,xcolor,enumitem,titlesec,needspace}
\usepackage[scaled=.91]{helvet}
\usepackage{courier}
\microtypesetup{expansion=false}
\definecolor{ink}{HTML}{17232C}
\definecolor{sea}{HTML}{20485A}
\definecolor{mild}{HTML}{465D6D}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,unicode]{hyperref}
\usepackage{tikz}
\hypersetup{pdfauthor={Thomas Coverdale},pdftitle={The Computability Threshold for Spontaneous Magnetization in Periodic Ising Models},
pdfsubject={Computability in two dimensions and robust noncomputability in three},pdfkeywords={Ising model, spontaneous magnetization, Turing degree, Gibbs measure, Fisher graph, Lean 4}}
\newcommand{\runningpart}{Periodic Ising models}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{front}{\fancyhead[L]{}\fancyhead[R]{}\renewcommand{\headrulewidth}{0pt}}
\titleformat{\section}{\large\color{ink}\bfseries}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection.}{.4em}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 3pt}{3pt}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=1pt,parsep=1pt}

\newcommand{\Comp}{\operatorname{Comp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Halt}{\mathbf 0'}
\providecommand{\tightlist}{\setlength{\itemsep}{1.5pt}\setlength{\parskip}{2pt}}
\newtheoremstyle{fixed}{7pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{fixed}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\numberwithin{equation}{section}
\newcommand{\landmark}[2]{\Needspace{6\baselineskip}\begin{mainthm}[#2]\label{thm:#1}\addcontentsline{toc}{subsection}{Theorem #1. #2}}
\newcommand{\startpart}[3]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1. #2}%
\renewcommand{\runningpart}{#1\enspace $\cdot$\enspace #3}%
{\noindent\color{sea}\sffamily\bfseries\footnotesize PART #1\par}\vspace{2pt}%
{\noindent\color{ink}\bfseries\LARGE #2\par}\smallskip}
\newcommand{\guide}[2]{\hyperref[#1]{#2}\nobreak\dotfill\nobreak\pageref{#1}\par}
\newcommand{\entry}[2]{\guide{sec:#1}{\ref*{sec:#1}\enspace #2}}
\newcommand{\lid}[1]{{\small\ttfamily\detokenize{#1}}}
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.45em\rightmargin=1.45em}\item\small\textsc{Abstract.}\enspace}{\end{list}}
\newcommand{\disclosure}{\begingroup\renewcommand{\thefootnote}{}\footnotetext{%
\noindent\textsc{AI use declaration.} Thomas Coverdale directed the research through prompts.
OpenAI's ChatGPT and Codex developed the mathematics, wrote the proofs and manuscript,
searched the literature and produced the Lean formalization. Coverdale has not independently
checked the proofs or citations. The \hyperref[sec:formal]{appendix} describes the scope of formal verification.}\endgroup}
\title{The Computability Threshold for Spontaneous Magnetization in Periodic Ising Models}
\author{Thomas Coverdale}
\date{27 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}
\lefthyphenmin=2\righthyphenmin=3\hyphenpenalty=130
\thispagestyle{front}
\pdfbookmark[0]{The Computability Threshold for Spontaneous Magnetization in Periodic Ising Models}{title}
\begin{center}
{\fontsize{19.5}{23.8}\selectfont\bfseries\color{ink}The Computability Threshold for Spontaneous\\Magnetization in Periodic Ising Models\par}
\vspace{4pt}
{\large\itshape\color{sea}Computability in two dimensions and robust noncomputability in three\par}
\vspace{9pt}
{\large Thomas Coverdale\par}
{\small\href{mailto:thomasrcoverdale@gmail.com}{\texttt{thomasrcoverdale@gmail.com}}\enspace\textcolor{mild}{\textperiodcentered}\enspace\href{https://github.com/thomasrcoverdale-debug/Ising-Threshold}{\sffamily Lean 4 proofs on GitHub}\par}
\end{center}
\disclosure

\begin{abstract}
Three is the least dimension in which a periodic nearest-neighbor Ising model with computable couplings and computable positive inverse temperature can have noncomputable spontaneous magnetization. There is one binary spin per site. We use the right derivative of the limiting pressure per spin at zero uniform field.

On the square lattice one algorithm handles signed and vanishing bonds without a spectral-gap promise. We prove a spectral alternative for arbitrary positive periodic weights on the triangular-lattice Fisher graph. At a node the square-lattice model has a unique period-stationary zero-field Gibbs law.

On the simple cubic lattice, for any prescribed compact interval of positive inverse temperatures, we construct a rational open box of independently variable nonzero couplings. At computable parameters the magnetization has exactly the Turing degree of the halting set. Throughout the real region it is at least \(0.91\). The one-spin and two-spin expectations of any cell-ergodic zero-field Gibbs law compute the halting set, as does every convergence modulus of the dyadic pressure secants. Neither reduction needs the parameters. The secant error admits no positive power bound in the field. In every such ergodic law the connected correlations of the cell mean admit no positive power bound in distance. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}
Three is the first dimension in which the spontaneous magnetization of a periodic nearest-neighbor Ising model can be noncomputable at computable positive-temperature parameters. One can choose rational bonds and inverse temperature one. The field acts on every spin, so the quantity that records the halting problem is the bulk response of the magnet itself.

Why can a derivative be this hard to compute? In each finite free box, reversing all spins shows that the derivative at zero field is zero. The limiting pressure can acquire a corner. Its right derivative measures the largest mean spin in a stationary zero-field Gibbs state. Deleting bonds between large boxes gives a computable surface error for pressure, but division by a small field magnifies this error. Even successively better pressure secants from above supply no general stopping rule for the derivative.

Halve the positive field repeatedly. In the plane one can compute how many halvings suffice on a compact rational box of fixed period. In the cubic examples even a stopping rule for a single model reveals the halting set. The distinction persists for equilibrium laws. At computable inputs a planar maximizing law can be chosen computable. At computable points of the cubic region every maximizing law computes the halting set, yet nonergodic laws admit low names at any prescribed computable mean in \([-M,M]\).

\clearpage
\subsection{Which computational problem?}
Douglas and Mghirbi \cite{DMv} report a closely related fixed-temperature result. In a finite-alphabet, finite-range model on \(\mathbb Z^9\) at \(\beta=\log 2\), the largest invariant Gibbs mean of a designated one-site sign is a computable multiple of a weighted sum over nonhalting programs. It has the halting degree. Here the same degree occurs on the simple cubic lattice with one binary spin per site, nearest-neighbor pair interactions and a uniform field. It persists throughout a box of independent periodic perturbations at computable parameters. A late halt would force large blocks with opposite magnetizations. Bounds on their fluctuations give a deadline for that halt. This deadline also lets us read the halting set from a single ergodic law, even one that does not maximize the mean.

Two related questions have different inputs. Across a family one can ask whether order is present. Douglas and Mghirbi \cite{DMf} vary the interaction range in a 2,304-state system and obtain an undecidable alternative for visible Potts order at fixed temperature. In the present cubic box the answer to the presence question is always yes, with \(M\ge0.91\). One can also ask at what temperature order first appears. Theorem~C of \cite{DMo} realizes relatively effectively closed ordering sets bounded away from zero with signed periodic nearest-neighbor Ising bonds in \(\{-1,0,1\}\), in a dimension depending on the set. See also the finite-range cubic magnet of \cite{DMc}. An onset specifies where order occurs, leaving the degree of its magnitude at a given temperature a separate question.

The restrictions in our dimension statement matter. In the plane, \cite{DMw} studies symmetry breaking for a larger alphabet in promised temperature windows tending to zero. Under its construction hypotheses, version seven also gives robustness in a relatively open family of equal-spectrum tables. Pei \cite{Pei} obtains an undecidable cooling limit across finite-range square-lattice models. Earlier, Gu, Weedbrook, Perales and Nielsen \cite{G} encoded computations in periodic Ising ground states, using a field on the initial layer to supply initial data. Gu and Perales \cite{GP} describe the finite logic blocks. Our zero-field specification has no input layer, and the temperature is strictly positive.

There is a further distinction between computing an endpoint and separating a threshold from all equilibrium expectations. After grouping period cells, the invariant expectations of the cell mean fill \([-M,M]\) by reversal and convexity. A threshold inside this interval fails the promise in Fawzi, Fawzi and Scalet \cite[Box~1 and Theorem~2.3]{FFS}, even for rational model data. Their decision procedure under that promise is compatible with the noncomputability of the endpoint.

\subsection{Two routes from local data to bulk magnetization}
Yang's exact magnetization for the homogeneous square lattice \cite{Yang} and the critical-temperature criterion of Cimasoni and Duminil-Copin for doubly periodic planar ferromagnets \cite{CDC} give two points of comparison. Signed periodic bonds introduce a cancellation problem. The dimer representation forgets the global spin sign, yet we must add local means with their relative signs. Part~I first settles a spectral question for the entire positive triangular Fisher family. This proves the nonbipartite alternative of Kenyon, Sun and Wilson \cite[Section~1.2]{KSW} for these graphs. The argument does not address general nonbipartite dimers. The spectral result permits a calculation with even correlations away from a node and a decay argument at a node.

Part~II starts from the effect of a late halt on a block average. The task is to make this effect survive positive temperature. The construction uses self-simulation as in \cite{DRS}, with the additional requirement that summing over different descriptions of a pattern preserve the relative statistical weights needed at the next scale. For a separate stability problem involving aperiodic order in four dimensions see Mi\k{e}kisz and Taati \cite{MT}.

\Needspace{21\baselineskip}
\subsection*{Reading guide and contents}
After Sections~\ref{sec:results}--\ref{sec:general} either part can be read first. Sections~\ref{sec:fisher}--\ref{sec:node} contain the dimer argument. The algorithm is in Section~\ref{sec:compute}. For the cubic reduction, Section~\ref{sec:deadline} states exactly what is needed from the construction. Sections~\ref{sec:degree}--\ref{sec:states} apply it to two different oracles.

\medskip
\noindent\begin{minipage}[t]{.478\linewidth}\small\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea}Common results}\par\smallskip
\entry{intro}{Introduction}
\entry{results}{Main results}
\guide{thm:A}{\hspace{1em}A\enspace Dimensional threshold}
\guide{thm:B}{\hspace{1em}B\enspace Uniform planar algorithm}
\guide{thm:C}{\hspace{1em}C\enspace Robust halting degree}
\guide{thm:D}{\hspace{1em}D\enspace Equilibrium correlations}
\guide{thm:E}{\hspace{1em}E\enspace Fisher spectral theorem}
\entry{general}{General principles}
\medskip
{\sffamily\bfseries\color{sea}I\quad Square lattice}\par\smallskip
\entry{fisher}{Fisher representation}
\entry{classify}{Classification of zeros}
\entry{node}{Decay at a node}
\entry{compute}{Computing magnetization}
\end{minipage}\hfill
\begin{minipage}[t]{.477\linewidth}\small\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea}II\quad Simple cubic lattice}\par\smallskip
\entry{deadline}{The halting deadline}
\entry{hierarchy}{Hierarchical construction}
\entry{thermal}{Thermal stability}
\entry{physical}{Physical realization}
\entry{degree}{Exact degree and robustness}
\entry{states}{Individual Gibbs laws}
\medskip
{\sffamily\bfseries\color{sea}III\quad Consequences}\par\smallskip
\entry{consequences}{Consequences and questions}
\guide{cor:stack}{\hspace{1em}Dimensions and rates}
\guide{cor:probes}{\hspace{1em}Planar laws and fields}
\guide{cor:degreeslaws}{\hspace{1em}Degrees of Gibbs laws}
\guide{cor:rates}{\hspace{1em}Moduli and correlations}
\guide{cor:typical}{\hspace{1em}Almost every parameter}
\medskip
{\sffamily\bfseries\color{sea}Verification and sources}\par\smallskip
\guide{sec:formal}{Lean statements and reproduction}
\guide{sec:refs}{References}
\end{minipage}

\section{Main results}\label{sec:results}
Let \(d,p\ge1\). At each \(x\in\mathbb Z^d\) put one spin \(\sigma_x\in\{-1,1\}\). The bond from \(x\) to \(x+e_i\) has strength \(J_{x,i}\in\mathbb R\), periodic under \(p\mathbb Z^d\). We allow either sign and zero. There are \(dp^d\) coordinates. A full-rank period lattice admits such a common period by the adjugate identity. Fix \(0<\beta<\infty\). For a cube \(\Lambda\) define
\begin{equation}\label{eq:model}
 Z_\Lambda(h)=\sum_{\sigma\in\{\pm1\}^\Lambda}
 \exp\!\left(\beta\sum_{x,x+e_i\in\Lambda} J_{x,i}\sigma_x\sigma_{x+e_i}
             +h\sum_{x\in\Lambda}\sigma_x\right),\qquad
 P(h)=\lim_{\Lambda\uparrow\mathbb Z^d}\frac{\log Z_\Lambda(h)}{|\Lambda|}.
\end{equation}
The boundary is free. The field \(h\) is dimensionless and uniform, with no background field. Our observable is \(M=M(J,\beta)=P'(0+)\). A name gives rational approximations with error at most \(2^{-n}\) at precision \(n\). We write \(\Halt\) for the Turing degree of the halting set.

\landmark{A}{Sharp dimensional threshold}
Three is the least positive dimension in which a computable periodic coupling table and a computable positive inverse temperature can give noncomputable spontaneous magnetization in~\eqref{eq:model}. In dimension three a rational table and \(\beta=1\) suffice.
\end{mainthm}

\landmark{B}{Uniform planar computability}
There is one algorithm which, given any positive period \(p\), names of the \(2p^2\) bonds on the square lattice and of \(\beta>0\), and any \(n\in\mathbb N\), returns a rational \(q\) with \(|q-M|\le2^{-n}\). It terminates for every valid choice of names, without a promise on the spectral gap.
\end{mainthm}

\landmark{C}{Robust realization of the halting degree}
On the simple cubic lattice there are a positive period \(p\) and a box \(\mathcal B\) consisting of \(3p^3\) independent nonempty open intervals with rational endpoints, each avoiding zero, such that
\[
 \deg_T M(J,\beta)=\Halt\quad
  \text{for every computable }J\in\mathcal B\text{ and every computable }\beta\in[1,2].
\]
For all real \(J\in\mathcal B\) and \(\beta\in[1,2]\) we have \(M\ge0.91\) and \(P(h)-P(0)\ge0.91h\) for \(h\ge0\).
\end{mainthm}

One can replace \([1,2]\) in Theorems~\ref{thm:C} and~\ref{thm:D} by any prescribed compact interval in \((0,\infty)\), choosing one box for that interval (Section~\ref{sub:cbox}).

\landmark{D}{The halting problem in equilibrium correlations}
For the same period and box and \emph{all real} parameters in these ranges, every zero-field Gibbs law \(\nu\) ergodic under \(p\mathbb Z^3\) translations satisfies \(|\nu Y|\ge0.91\), where \(Y\) is the mean spin in one cell. Every name of the one-spin and two-spin expectations of \(\nu\) computes the halting set. In particular, every name of its finite-pattern probabilities does so. More generally, for any cell-stationary zero-field Gibbs law, the second moments of the spin averages on all cubes of whole cells, together with their limit, compute the halting set.
\end{mainthm}

These reductions need no oracle for the couplings or temperature. The same observations suffice for every maximizing law, even without ergodicity (Corollary~\ref{cor:rawmoments}). The assertion about each law gives a lower bound on its degree. The equality in Theorem~\ref{thm:C} concerns the scalar response. Within the box each bond keeps its sign. The variation is periodic, with no assertion about arbitrary aperiodic perturbations or the homogeneous ferromagnet.

\landmark{E}{Planar spectral classification}
Decorate every vertex of the hexagonal dual of the triangular lattice by a triangle. Give all external and internal edges arbitrary positive periodic weights, written with a common square period. For the signed matrix \(K\) of Section~\ref{sec:fisher}, the determinant is real and nonnegative on the unit torus. Either it is nonzero there or it has exactly one zero, in \(\{\pm1\}^2\). At that zero the matrix has complex corank two and the angular Hessian of its determinant is positive definite.
\end{mainthm}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The one-dimensional pressure is even and analytic by Lemma~\ref{lem:line}, so \(M=0\). In dimension two Theorem~\ref{thm:B} computes \(M\) on computable inputs. In dimension three choose the rational midpoint of each interval of Theorem~\ref{thm:C} and put \(\beta=1\). The degree is \(\Halt\), which excludes computability.
\end{proof}

\section{General principles}\label{sec:general}
\subsection{Names, programs and degrees}\label{sub:names}
A real is computable if it has a computable name in the sense of Section~\ref{sec:results}. A name for a table or a family of cylinder probabilities answers queries for an entry and a precision. A uniform algorithm is a single oracle program which halts at every precision for every valid input name, with the stated accuracy. Its finite computation at any precision reads only finitely much of the name. The definition neither supplies a complexity estimate nor requires that the input itself be computable.

Write \(A\le_T B\) if an algorithm with oracle \(B\) computes \(A\). Equality of Turing degrees means reducibility in both directions. Fix an effective universal numbering of programs and use its diagonal halting set. For a real \(r\), \(\deg_T r=\Halt\) means that every name of \(r\) computes this set and some name is computable from it. Extra information may be encoded in a particular name. We use strict inequalities as tests on computable reals. Refine the approximations until the relevant rational intervals separate. When searching for any successful test from a countable list, interleave the computations so each receives arbitrarily many steps.

\subsection{Cells and the pressure estimate}\label{sub:tiling}
Group the spins into cells \(Q=[0,p)^d\cap\mathbb Z^d\), of volume \(V=p^d\). Let \(\tau_z\) translate an observation by \(pz\) microscopic sites. Put
\[
 Y=V^{-1}\sum_{x\in Q}\sigma_x,\qquad
 X_l=l^{-d}\sum_{z\in[0,l)^d\cap\mathbb Z^d} Y\circ\tau_z .
\]
Let \(C\) bound the sum of \(|\beta J_{x,i}|\) over the bonds crossing any single face between two cells. Write \(P_l(h)\) for the free pressure per spin in a cube of \(l^d\) cells. Removing interactions of total absolute strength \(A\) changes the log partition sum by at most \(A\), by termwise comparison. Tile a large cube by cubes of \(l\) cells per side. Each tile contributes at most \(d l^{d-1}\) cut contacts, counting shared faces once. The leftover strip has vanishing relative volume at fixed \(l\). Its spins and incident bonds contribute a bounded cost per site, uniformly in the origin. Thus the upper and lower limits for arbitrary growing cubes both lie within \(dC/(Vl)\) of \(P_l(h)\). Letting \(l\) grow proves existence, independence of the origins and
\begin{equation}\label{eq:tiling}
                 |P_l(h)-P(h)|\le \frac{dC}{Vl}.
\end{equation}
Each finite sum is computable from names of the parameters and field, and a rational upper bound for \(C\) is enough. The pressure is consequently computable. The same argument works with periodic boundary conditions and, with a larger boundary constant, with a bounded computable finite-range interaction repeated in each cell. See also Gayral, Sablik and Taati \cite[Propositions~14--15]{GST} for pressure and effective tests on equilibrium laws.

The limit inherits convexity, evenness and the \(1\)-Lipschitz bound from the free pressures. Thus \(0\le M\le1\) and
\begin{equation}\label{eq:secants}
 s_k=2^k\bigl(P(2^{-k})-P(0)\bigr)\ \downarrow\ M .
\end{equation}
At computable inputs this makes \(M\) upper semicomputable. The predicate \(M<q\) for rational \(q\) is equivalent to \(\exists k\, (s_k<q)\). The halting set decides whether the search succeeds, so bisection gives a name of \(M\) relative to it in any dimension.

\subsection{Gibbs laws and boundary costs}\label{sub:gibbs}
A Gibbs law at \(h\) has conditional probabilities in every finite region given the exterior proportional to the Boltzmann weights including all interactions meeting the region. Equivalently, the difference of each interior pattern indicator and its prescribed probability integrates to zero against every exterior cylinder indicator, by extension from the cylinder algebra. See \cite[Chapter~6]{FV}. For a cube of \(l^d\) cells the logarithms of the free and conditional probabilities differ by at most \(4dCl^{d-1}\), allowing \(2dCl^{d-1}\) for crossing bonds and the same for normalization. The resulting multiplicative bounds also hold for arbitrary events in the cube and after averaging over exteriors.

Write \(\mathcal G_h\) for the Gibbs laws invariant under cell translations and \(\mathcal G=\mathcal G_0\). Ergodicity means that every event invariant modulo null sets under these translations has probability zero or one. Laws are compact in the topology of cylinder probabilities, by diagonal selection and consistency. The conditional equations are closed because the interaction has finite range, even as \(h\) tends to a finite limit. To see nonemptiness, periodically repeat a sample from a free box of cells and average over the translations of the cell origin in that box. Any fixed test and its interaction neighborhood avoid the seam except for a vanishing fraction of origins. A limit along increasing boxes therefore belongs to \(\mathcal G_h\).

\subsection{Magnetization as a maximum}\label{sub:support}
For \(\nu\in\mathcal G_h\), apply Jensen's inequality to \(\exp((k-h)Vl^d X_l)\). Under the free law its expectation is the ratio of the two partition sums. The boundary bound changes the logarithm by at most \(4dCl^{d-1}\). Divide by \(Vl^d\) and take \(l\to\infty\) to obtain \(P(k)\ge P(h)+(k-h)\nu Y\). In particular, \(\nu Y\le M\) at zero. For \(h>0\),
\[
 \frac{P(h)-P(0)}h\le\nu Y\le\frac{P(2h)-P(h)}h .
\]
Both secants tend to \(M\) as \(h\downarrow0\). Limit points of positive-field stationary laws attain equality at zero. Reversal and convexity give
\begin{equation}\label{eq:support}
 M=\max_{\nu\in\mathcal G}\nu Y,\qquad
 \{\nu Y:\nu\in\mathcal G\}=[-M,M].
\end{equation}

Conditioning on an almost surely invariant event of positive probability preserves membership in \(\mathcal G\). Approximate the event in measure by cylinders and translate each approximant off the test volume. Invariance keeps the error unchanged. The exterior tests then give the conditional equations in the limit. There exists a cell-ergodic maximizer. Starting with the compact maximizing set, maximize the probabilities of an enumeration of cylinders successively on nested compact faces. Any law in the intersection is extreme in \(\mathcal G\), since both terms of a nontrivial convex decomposition would agree with it on every cylinder. Conditioning on a nontrivial invariant event would contradict this extremality.

\subsection{The one-dimensional case}\label{sub:line}
\begin{lem}\label{lem:line}
For a chain of any positive period the pressure is real analytic in the field and \(M=0\).
\end{lem}
\begin{proof}
For \(s,t=\pm1\) set \(T_i(h)_{st}=\exp(\beta J_i st+hs)\) and \(T=T_0\cdots T_{p-1}\). A cyclic chain of \(m\) periods has partition sum \(\operatorname{tr}(T^m)\). Cutting the closing bond costs a bounded amount in the logarithm. The positive matrix \(T\) has a simple eigenvalue \(\lambda>0\) strictly larger in absolute value than the other eigenvalue. Indeed its discriminant is \((T_{11}-T_{22})^2+4T_{12}T_{21}>0\) and its trace is positive. The larger root is analytic, and the trace formula gives \(P(h)=p^{-1}\log\lambda(h)\). Evenness now gives \(P'(0)=0\).
\end{proof}

\startpart{I}{Computability in two dimensions}{Square lattice}

\section{Fisher graphs and spectral geometry}\label{sec:fisher}

A matching records spin products and loses the global sign. This suffices for even observables. How can it determine the response to a uniform field? Flip one sublattice of an ordered homogeneous square-lattice ferromagnet at zero field. In the resulting antiferromagnet the two sublattices of a doubled cell have means \(m\) and \(-m\) in the transformed state. Their magnitudes average to \(m>0\), but their signed average is zero. Section~\ref{sec:compute} recovers the relative signs and takes the maximum over stationary Gibbs laws.

For the dimer problem, the construction below and the strip argument in Section~\ref{sub:pl-strips} lead directly to Theorem~\ref{thm:E} in Section~\ref{sec:classify}. For the algorithm, the key inputs are the common law of spin differences and the fourth-power estimate in the gapped case, and the row bound at a node in Section~\ref{sec:node}. Section~\ref{sec:compute} combines the two cases without testing for a zero.

Throughout Part~I the square-lattice inputs have period \(p\). If the periods are given by two independent integer vectors, one may take the absolute value of their determinant for \(p\), by the adjugate identity. Write \(j_e=\beta J_e\), \(w_e=\exp(2j_e)\). The larger family used for the spectral argument will be specified separately.

\subsection{Matchings, orientations and inverse matrices}\label{sub:pl-edges}

Draw the southwest--northeast diagonal of each square and give it coupling zero.
Replace each vertex of the hexagonal dual by a triangle. An external edge, crossing
a primal bond \(e\), has weight \(w_e=\exp(2j_e)\). The three internal edges of each
decorating triangle have weight one. We use the low-temperature correspondence
of \cite[Fig.~7]{KSW}. Select an external edge if the two primal spins agree. Each primal
triangle has one or three agreements, so its decoration has a unique completion
to a matching. Conversely the products prescribed on primal bonds by a perfect
matching multiply to one around every triangle. Integration from one pinned spin
recovers the two lifts on the plane, interchanged by global reversal.

On a torus the two signs acquired on going around the generators give four spin
boundary conditions. Each matching has two lifts in its own sector. Its weight is
\(\exp(\sum_e j_e)\) times the Boltzmann weight of either lift, with the boundary
signs included in the spin comparisons. Thus the positive dimer partition function
\(Z_N\) on an \(N\) by \(N\) array of cells is \(\tfrac12\exp(\sum_e j_e)\) times the
sum of the four spin partition functions. We always use the positive dimer law
on \emph{all four} sectors.

\noindent\textbf{Signs and periods.}
Index the three ports of each decorating triangle by the horizontal, vertical and
diagonal sides of the primal triangle, in that cyclic order. Give the skew matrix
entry from a port to its successor sign \(-1\), and the entry along an external
edge from a lower-right triangle to an upper-left triangle sign \(+1\).
Reverse entries have opposite signs. This is a periodic Kasteleyn choice. With
positive entries directed forward, a clockwise tour of a triangle follows all
three arrows. Around a remaining face the six external edges alternate in
direction, and the six internal edges run against the tour. Figure~\ref{fig:fisher} fixes both seam conventions.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.44\linewidth}
\centering\footnotesize
\begin{tikzpicture}[x=1.04pt,y=1.04pt,>=stealth]
\draw[mild!70,thin] (0,0) rectangle (132,132);
\draw[mild!72,dashed,thin] (0,0) -- (132,132);
\foreach \x/\y in {0/0,132/0,0/132,132/132}{\fill[mild!80] (\x,\y) circle[radius=1.4pt];}
\begin{scope}[ink,line width=.62pt,->,shorten >=2.25pt]
\draw (77,22) -- (77,55);
\draw (77,55) -- (110,55);
\draw (110,55) -- (77,22);
\draw (55,110) -- (55,77);
\draw (55,77) -- (22,77);
\draw (22,77) -- (55,110);
\end{scope}
\begin{scope}[sea,line width=1.4pt,->]
\draw[shorten >=2.25pt] (77,55) -- (55,77);
\draw (77,22) -- (66,0);
\draw[shorten >=2.25pt] (66,132) -- (55,110);
\draw (110,55) -- (132,66);
\draw[shorten >=2.25pt] (0,66) -- (22,77);
\end{scope}
\foreach \x/\y in {77/22,77/55,110/55,55/110,55/77,22/77}{\fill[ink] (\x,\y) circle[radius=2.3pt];}
\foreach \x/\y/\s in {86/20/h,114/47/v,69/51/d,46/112/h,18/85/v,63/81/d}{\node[ink] at (\x,\y) {$\s$};}
\node[sea] at (66,-8) {$w^{-1}$};
\node[sea] at (141,66) {$z$};
\node[sea] at (66,140) {$w^{-1}$};
\node[sea] at (-9,66) {$z$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.53\linewidth}
\small
\textbf{One square with opposite sides identified.} Arrows indicate positive matrix entries.
The three thick edges form the all-external reference matching. The dashed line is the primal diagonal.
\par\medskip
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Port & Displacement & Phase\\
\midrule
Horizontal $h$ & $(0,-1)$ & $w^{-1}$\\
Vertical $v$ & $(1,0)$ & $z$\\
Diagonal $d$ & $(0,0)$ & $1$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The Fisher decoration for a one-square period. The two pieces of each seam edge carry one factor in total. For a larger cell only crossings of the outer boundary carry a phase. Real twists set $z,w$ to signs.}
\label{fig:fisher}
\end{figure}

Write \(K\) for this weighted skew matrix on the plane. For cell vertices \(i,j\)
and displacement \(\ell\in\mathbb Z^2\), let \(k_{ij}(\ell)\) be its entry from
\((i,0)\) to \((j,\ell)\). Use the convention
\begin{equation}\label{eq:pl-symbol}
 K(z,w)_{ij}=\sum_\ell k_{ij}(\ell)z^{\ell_1}w^{\ell_2},
 \qquad \mathcal D(z,w)=\det K(z,w).
\end{equation}
Thus \(K(z,w)^*=-K(z,w)\) on the unit torus. The four real matrices
\(K_N^\tau\), \(\tau\in\{\pm1\}^2\), impose the corresponding boundary signs on
translation by \(N\) cells. More generally, folding into \(m\) by \(n\) cells
gives the determinant \cite[Eq.~(6)]{KSW}
\[
 \prod_{z^m=s,\ w^n=t}\mathcal D(z,w)
\]
at multipliers \(s,t\) of modulus one. Indeed the two translations on the larger
cell have joint character spaces indexed by these roots, and the restriction to
each is the indicated original symbol. In particular enlargement preserves the
gap. Multiplying the two basic seam signs by fixed signs just changes the signs
of the arguments.

Write \(\operatorname{Pf}\) for the Pfaffian in a fixed vertex order. The
genus-one formula \cite[Theorems~5.1 and~5.3]{CR} gives signs \(\epsilon_\tau\) such that
\[
 Z_N=\tfrac12\sum_\tau\epsilon_\tau\operatorname{Pf}K_N^\tau,
 \qquad |\operatorname{Pf}K_N^\tau|\le Z_N .
\]
The first identity holds matching by matching. The second follows by taking absolute values in the expansion. Thus the identity also holds with any common test on
matchings inserted into the sums, even if a Pfaffian vanishes.

\noindent\textbf{The inverse and its computation.}
From here through Section~\ref{sub:pl-point} assume that \(\mathcal D\) has no unit-torus zero. We call this the \emph{gapped} case.
Use normalized angular coordinates \((x,y)\in(\mathbb R/\mathbb Z)^2\),
so that \(z=e^{2\pi ix}\), \(w=e^{2\pi iy}\). The coefficient of \(z^{\ell_1}w^{\ell_2}\)
in \(K(z,w)^{-1}\) is the block \(G(\ell)\) of the inverse from cell \(0\)
to cell \(\ell\). These coefficients decay exponentially. For example, if
\(a>\max |\mathcal D|^2\) on the torus, expand the inverse as
\[
 \frac{\overline{\mathcal D}\,\operatorname{adj}K}{a}
       \sum_{m\ge0}(1-|\mathcal D|^2/a)^m .
\]
Each summand is a Laurent polynomial with range growing at most linearly in
\(m\), and its supremum norm decreases geometrically. This gives both absolute
summability and the two convolution inverse identities.

Here is a certificate that makes the bounds effective without a supplied gap size.
For a matrix Laurent polynomial let \(\|\cdot\|_\Sigma\) denote the sum of the
absolute values of all scalar coefficients. Search through rational matrix
Laurent polynomials \(T\) for
\[
                  \|R\|_\Sigma<1/4,\qquad R=I-KT.
\]
Run the strict tests in parallel. Truncation and rational approximation of \(G\)
give such trials, and a successful trial implies invertibility at every unit
frequency. Indeed \(G=T\sum_{m\ge0}R^m\). If the supports of \(T,R\) lie in
\(|\ell|_1\le b\), \(b\ge1\), choose rational \(0<q<1\) with \(q^b\ge1/2\).
The coefficient norm weighted by \(q^{-|\ell|_1}\) is submultiplicative and
gives \(R\) norm less than \(1/2\). Hence each entry of \(G(\ell)\) is bounded
by \(4\|T\|_\Sigma q^{|\ell|_1}\). For another trial \(T'\), the identity
\(G-T'=G(I-KT')\) bounds the entrywise error by
\(4\|T\|_\Sigma\|I-KT'\|_\Sigma\). Searching for successively smaller residuals
computes every entry uniformly.

The finite inverses have the image formula
\[
 G_N^\tau(\ell)=\sum_{a\in\mathbb Z^2}
          \tau_1^{a_1}\tau_2^{a_2}G(\ell+Na)
\]
for displacements of the chosen representatives. Applying the finite matrix to
this absolutely convergent sum gives the identity. Put
\(d_N(\ell)=\min_a|\ell+Na|_1\). After increasing \(q\) within \((0,1)\) there is
a common \(C\) such that, entrywise,
\[
 |G_N^\tau(\ell)|\le Cq^{d_N(\ell)},\qquad
 |G_N^\tau(\ell)-G(\ell)|\le Cq^{\max(0,N-|\ell|_1)} .
\]
For the second estimate omit \(a=0\). Both follow by reserving half the
exponent to sum over the distinct images in \(\mathbb Z^2\).

\noindent\textbf{Finite observations.}
Let \(S\) be a list of disjoint decorated edges, with endpoints ordered in
successive pairs. Denote the partner of \(i\) by \(\bar i\).
For \(A=K_N^\tau\), normalize its signed matching expansion by
\(\operatorname{Pf}A\). Let \(q_N^\tau(y)\) be the resulting signed mass of
a presence and absence pattern \(y\in\{0,1\}^{S}\). On the endpoints put
\[
 W_{ij}=A_{i\bar i}(A^{-1})_{\bar i j}.
\]
Give each edge variables \(a_e,b_e\) for presence and absence, respectively,
and use the same letters for diagonal matrices repeating each variable at
its two endpoints. Then
\begin{equation}\label{eq:pl-gen}
 \left(\sum_y q_N^\tau(y)\prod_{e:y_e=1}a_e
                            \prod_{e:y_e=0}b_e\right)^2
                 =\det\bigl(b+(a-b)W\bigr).
\end{equation}
For \(b=I\), multiplying the marked entries by \(a_e\) gives a Pfaffian
ratio. Squaring it and restricting the updated rows to their endpoints
gives the formula. Factoring out each \(b_e\) gives the general identity
by polynomial continuation. A monomial containing only squares of the chosen presence or absence variables comes from two identical patterns. A disagreement at \(e\) would produce \(a_eb_e\). Comparing these coefficients gives \(q_N^\tau(y)^2=\det W[y]\),
where \(W[y]\) takes the two rows of \(W\) at each present edge and those
of \(I-W\) at each absent edge.

For the all-present event \(I_S\) the signed mass itself is
\[
 q_N^\tau(S)=
 \left(\prod_{(i,j)\in S}A_{ij}\right)
 \operatorname{Pf}\bigl(-(A^{-1})_{S,S}\bigr),
\]
where the restriction uses the ordered endpoints. To see the sign, let \(J_0\)
be the block diagonal skew form with upper entries one on the reference pairs.
Put \(T_0=\operatorname{diag}(A_{ij},1)_{(i,j)\in S}\).
The Pfaffian of
\((1-t)J_0-tT_0(A^{-1})_{S,S}T_0^{\mathsf T}\)
has square \(\det((1-t)I+tW)\), by \(J_0^2=-I\) and cyclic interchange of the
factors in the determinant. This is also the square of the generating polynomial
at \(a_e=1,\ b_e=1-t\). Both polynomials equal one at zero, so they agree
at \(t=1\) as well.

For any interior translate of a fixed list the entries of \(W\) converge to
the corresponding entries formed from \(K,G\). Thus all four signed laws
converge to the same array \(q\). Indeed the squared masses give boundedness,
and any two limiting generating polynomials have the same square and value
one at the all-ones argument. The positive law has the same limit since its
coefficients in the mixture of signed laws are
\(\epsilon_\tau\operatorname{Pf}K_N^\tau/(2Z_N)\), with sum one and total
absolute value at most two. In particular the limit for any given pattern
is the nonnegative square root of the limiting determinant, hence computable. This choice of root uses positivity of the limiting law. No individual normalized Pfaffian sum is assumed positive.

The disjoint external edges crossing the original square bonds suffice to
read every finite decorated test. The diagonal agreements follow by multiplying
the two other spin products around a triangle, and the internal edges are then
forced. The limiting finite laws are consistent and define a period-invariant
law \(\eta\) on perfect matchings. For two fixed lists separating to infinity,
the off-diagonal blocks of the infinite endpoint matrix tend to zero. The
squared generating polynomial then factors, and normalization again fixes
the sign. This proves mixing for cylinder functions, hence for square-integrable
observables by approximation.

\subsection{The common law of spin differences in the gapped case}\label{sub:pl-common}

\begin{lem}[Projection onto matchings]\label{lem:pl-common}
For a gapped square-lattice table every \(\mu\in\mathcal G\) projects to the mixing law \(\eta\). All even cylinder expectations agree. The common values on symmetrized cylinders are uniformly computable from input names. Hence so is the expectation of any even local test given by a computable finite table.
\end{lem}

Mixing of the torus limit alone does not control the projection of an
arbitrary invariant Gibbs law. For this we need a bound uniform in the
number of observed patches.

\noindent\textbf{Separated inclusions.}
Fix a list \(S\), a pattern \(y\), and \(\delta>0\). Write \(p_y=q(y)\)
for its limiting probability and \(I_y\) for its indicator.
There is a \(D\) such that on every sufficiently large torus, for every
family of interior translates at pairwise torus distance at least \(D\)
in cell units, every subset \(B\) of the translates satisfies
\[
 \left|q_N^\tau\left(\bigcap_{x\in B}\{I_y(S+x)=1\}\right)\right|
                    \le (p_y+\delta)^{|B|}.
\]
Here \(q_N^\tau\) denotes the normalized signed law, and the same \(D\)
works for all four twists. Taking \(y\) all ones gives the inclusion bound
for the union of the translated matchings.

First consider the inverse on all the translated endpoints and subtract
the direct sum of the infinite inverse blocks on the separate copies.
The maximum absolute row and column sums of this difference tend to zero
uniformly as \(D,N\) increase. Indeed let \(R\) bound the cell diameter of
the patch. Each within-copy entry costs at most \(Cq^{N-R}\), with the
geometric ratio of Section~\ref{sub:pl-edges}. For a fixed source and a fixed target type
in the patch, take one nearest image of the displacement to each other
copy. The images are distinct lattice points of length at least \(D-R\).
Thus the sum is bounded by
\[
                    C\sum_{|\ell|_1\ge D-R}q^{|\ell|_1}.
\]
There are only finitely many target types. Interchanging source and target
gives the column estimate, so the Euclidean operator norm also tends to
zero by the Schur test. For \(D>R\) all endpoint pairs are disjoint.
Multiplication by the fixed signed edge weights, exchange of partners and
the row replacements for \(y\) preserve the small row error.

Let \(T=W[y]\) now denote the infinite single-patch matrix, so
\(|\det T|=p_y^2\). For every \(a>|\det T|\) there is an invertible real
matrix \(L_0\) with
\begin{equation}\label{eq:pl-left}
  |\det L_0|a>1,\qquad \max_i\sum_j |(L_0T)_{ij}|\le1 .
\end{equation}
For invertible \(T\) take \(T^{-1}\). If \(T\) is singular, make a nonzero left nullvector the last row of a change of basis. The last row of the product is now zero. Scale each nonzero row to absolute sum one, then increase the last row multiplier until the determinant inequality holds. This fixes \(L_0\) using only one copy of the patch. Write the finite pattern matrix
as \(T^{\oplus k}+E\), \(k=|B|\), with maximum absolute row sum of \(E\)
at most \(\gamma\). Multiplication by \(L_0^{\oplus k}\) and the row bound
on the determinant give, with \(d=2|S|\),
\[
 |\det(T^{\oplus k}+E)|
 \le \left[\frac{(1+\gamma\|L_0\|_\infty)^d}{|\det L_0|}\right]^k ,
\]
where \(\|\cdot\|_\infty\) is maximum absolute row sum.
Choose \(a=(p_y+\delta)^2\), then \(\gamma\) small enough that the bracket is below \(a\). The row norm of the repeated multiplier is still \(\|L_0\|_\infty\). Thus a single spacing and a single volume threshold work for every \(k\). The squared
pattern formula proves the assertion, also for \(p_y=0\). For \(B\) empty
both sides are one.

\noindent\textbf{Comparison with a Gibbs law.}
Take a regular grid of \(k\) patches with the required separation, leaving
a margin at the seams. At fixed spacing \(k\) is bounded below by a positive
multiple of \(N^2\) for large \(N\). Expanding the product of
\(1+(e^t-1)I_y(S+x)\) over the grid and using the four signed bounds gives,
for \(t>0\),
\[
 \mathbb E_N\exp\left(t\sum_x I_y(S+x)\right)
 \le 2\left(1+(e^t-1)(p_y+\delta)\right)^k .
\]

Use this estimate for the external edges of any finite list of square bonds.
Their indicators at interior placements read exactly the corresponding spin
agreements. The conditional probability of each spin configuration in the
square, given any exterior, is at most \(e^{CN}\) times its periodic torus
probability. Only \(O(N)\) bounded interactions change, and the same bound
on the logarithmic cost applies to the partition sums. Comparing the four
spin twists changes only seam interactions, again at logarithmic cost
\(O(N)\). Consequently the displayed bound holds under any infinite-volume
Gibbs law with an additional factor \(e^{C'N}\).

For a period-invariant law \(\mu\), Jensen's inequality now gives
\[
 t\mu(I_y)\le \log\bigl(1+(e^t-1)(p_y+\delta)\bigr)
                         +(C'N+\log 2)/k.
\]
Let \(N\) tend to infinity, divide by \(t\), and send \(t\) and then
\(\delta\) down to zero. We get \(\mu(I_y)\le p_y\). All assignments on
the fixed list form a partition, so every inequality is an equality.
This proves that \(\mu\) projects to \(\eta\). It also proves agreement on
every even spin cylinder function, since products of spins in pairs are
read along paths. To evaluate an even local test, translate its support into a cube of whole cells and sum the table against symmetrized pattern probabilities, summing over unspecified spins. Section~\ref{sub:probes} gives the uniform algorithm. \hfill\(\square\)

\subsection{Fourth powers of row correlations}\label{sub:pl-fourth}

The periodic correlation determinant in \cite[Theorem~4.2 of the preprint]{LiC} is a precedent for the following calculation. We use only the magnitude at this stage.

\begin{lem}[Fourth-power identity and effective rate]\label{lem:pl-fourth}
For a gapped square-lattice table, \(\mu\in\mathcal G\) and starting site \(v\), write \(c_n=\mu(\sigma_v\sigma_{v+npe_1})\). There is an exponentially decaying block convolution kernel \(\mathcal R\) with convolution square \(I\) on \(\mathbb Z\), with blocks of size \(2p\), such that, for the projection \(\Pi_n\) onto blocks \(0,\ldots,n-1\),
\begin{equation}\label{eq:pl-fourth}
 c_n^4=\det(\Pi_n\mathcal R\Pi_n)^2
       =\det\bigl(I-\Pi_n\mathcal R(1-\Pi_n)\mathcal R\Pi_n\bigr).
\end{equation}
Both determinants act on the range of \(\Pi_n\). The limit of \(c_n^4\) is computable uniformly on this domain with an effective geometric rate.
\end{lem}

Take the straight horizontal path between the two sites.
This spin product is \((-1)^{np}\) times the product of \((-1)^{I_e}\)
over the crossed external edges, where \(I_e\) is their presence indicator.
Let \(\Delta_n\) have entries \(-2K_{ij}\) on these edges and zero elsewhere.
Equation~\eqref{eq:pl-gen} with \(a_e=-1,\ b_e=1\) and Lemma~\ref{lem:pl-common} give
\begin{equation}\label{eq:pl-row}
                       c_n^2=\det(I+\Delta_n G)
\end{equation}
on the affected endpoints. The patch is held fixed as the torus grows.

Extend the sign change along the entire horizontal line, writing \(\Delta\)
for the change in \(K\). Give vertices below the row sign \(-1\) and those
above it sign \(+1\), in a diagonal matrix \(D\). Only the external edges
crossing this row join different sides. Thus
\(DKD=K+\Delta\), and \(D(I+\Delta G)=KDG\) is an involution.
Every row off the seam endpoints is a signed identity row, so the
principal block on the endpoints is itself an involution.

Group the endpoints in consecutive blocks of \(2p\), starting at \(v\),
and write \(A=(I+\Delta G)|_{\rm seam}\) and \(\mathcal R=DA\) on this
line. The compression of \(A\) is exactly the matrix for the finite path.
The determinant of the compressed \(D\) is a sign. Squaring the determinant removes this sign. Inserting \(I=\Pi_n+(1-\Pi_n)\) between the factors of the involution gives \eqref{eq:pl-fourth} without inverting the finite compression.

\noindent\textbf{The two ends.}
The block from column \(j\) to row \(i\) of \(\mathcal R\) depends only on
\(i-j\) and is \(O(q^{|i-j|})\) entrywise, with effective constants. In particular the block norms are summable. Summing the corresponding translates in operator norm realizes this convolution as a bounded involution on \(\ell^2(\mathbb Z;\mathbb C^{2p})\).
Split the exterior indices in the last formula at the two ends of the
interval. For \(0\le i,j<n\), summation over the negative indices gives
an entry bound \(Cq^{i+j}\). Summation over the indices at least \(n\)
gives \(Cq^{2n-2-i-j}\). Measured from the respective ends these are
restrictions of two fixed matrices. For \(2r\le n\), retain just the first
\(r\) rows and columns of blocks at each corresponding end. The retained
corrections have disjoint supports, and their determinant after addition
to the identity depends only on \(r\). The sum of the absolute entries
discarded is \(O(q^r)\), and the sum before truncation is bounded uniformly
in \(n\).

For clarity, write \(\|X\|_1\) for the trace norm of a finite matrix, the
sum of its singular values. It is bounded by the sum of the absolute
entries, by decomposition into matrix units. For square matrices of the
same size,
\[
 |\det(I+X)-\det(I+Y)|
       \le\|X-Y\|_1\,\exp(1+\|X\|_1+\|Y\|_1).
\]
Indeed \(|\det T|\le\exp(\|T\|_1-d)\) in dimension \(d\) by the scalar
inequality \(s\le e^{s-1}\). Apply this to \(T=I+Y+z(X-Y)\) on the
circle of radius \(1/\|X-Y\|_1\) about each \(t\in[0,1]\), the case
\(X=Y\) being immediate. The trace norm of \(T-I\) there is at most
\(\|X\|_1+\|Y\|_1+1\). Cauchy's derivative estimate for the determinant
polynomial, integrated from zero to one, gives the bound.

Applying this estimate at two lengths \(n,m\ge 2r+1\) with the same
truncation gives \(|c_n^4-c_m^4|\le C' q^r\). All constants can be
bounded by the certificate of Section~\ref{sub:pl-edges} and finite geometric sums.
The fourth power at any fixed length is computable by the endpoint
determinant. It follows that the limit and a geometric error bound are
computable uniformly on the gapped domain, for every starting site. \hfill\(\square\)

\subsection{A pointwise consequence for the bulk maximum}\label{sub:pl-point}

\begin{cor}\label{cor:pl-point}
At every computable gapped square-lattice input, \(M\) is a computable real.
\end{cor}

Suppose first that \(M>0\). Choose an extreme point of the compact convex set of maximizing laws. It is ergodic under the period action. Indeed conditioning on an invariant event of intermediate probability gives two stationary Gibbs laws. To see the Gibbs assertion, approximate the event by cylinders in probability and translate these cylinders off any specified finite volume. Invariance leaves the approximation errors unchanged, so the event is measurable modulo null sets outside that volume. Both conditional laws must still maximize, contradicting extremality.

For the chosen law \(\mu\), the spatial mean over squares of cells based at the origin converges almost surely to \(M\), by the pointwise ergodic theorem for the two commuting translations. Given the edge products, reconstruct the two lifts by pinning a spin in turn to each sign. Almost surely exactly one lift has positive spatial mean. This is a measurable choice, and translating the square by a fixed vector changes a vanishing fraction of its sites. The choice therefore commutes almost surely with period translations. It gives a measure-preserving inverse to the projection onto \(\eta\). In particular \(\mu\) is mixing along each nonzero period direction.

For the row starting at \(i\), mixing gives \(c_{i,n}\to\mu(\sigma_i)^2\), whence
\[
                  \lim_{n\to\infty}c_{i,n}^{\,4}=\mu(\sigma_i)^8 .
\]
Lemma~\ref{lem:pl-fourth} computes the limit, so all absolute means are computable. For each fixed table a finite choice of signs recovers \(M\) by addition. The alternative \(M=0\) also gives a computable number. This pointwise argument supplies no rule for choosing signs from the names. \hfill\(\square\)

Section~\ref{sec:compute} will recover the required average uniformly and prove uniqueness of the maximizer when \(M>0\), even if the admissible laws are only required to be invariant under doubled periods.

\subsection{The strip test and nonnegativity}\label{sub:pl-strips}

We now drop the gap assumption. Allow arbitrary positive weights on all three types of external edges. Positive internal weights reduce to one by the diagonal congruence in Section~\ref{sub:pl-variations}. Write \(z^d=(z^{d_1},z^{d_2})\) for \(d\in\mathbb Z^2\), and multiply phase pairs coordinatewise. For an integral unimodular basis \(d,e\) and an integer \(m\ge1\) consider the strip polynomial
\[
                    f(z)=\prod_{v^m=1}\mathcal D(z^d v^e).
\]
It is real reciprocal, by the skew-transpose identity and inversion of the phases. Its values on the circle are real. Use the basis of the period lattice dual to \(d,e\), and take the cover with periods \(n\) and \(m\) times the respective basis vectors. The two longitudinal twists give real Pfaffians \(F_n^+,F_n^-\) satisfying
\[
                     (F_n^\pm)^2=\prod_{z^n=\pm1} f(z).
\]

\noindent\textbf{The leading coefficient from spin transfer.}
Write \(Z_{ab}\) for the positive matching weight in the sector with transverse and longitudinal spin twists \(a,b\in\{0,1\}\), respectively. Let \(D_0\) be the all-external matching. The symmetric difference with \(D_0\) crosses a transverse primal cycle once modulo two precisely when \(a=1\), since its crossed external edges record disagreements. This is the longitudinal winding of the difference. Reversing the longitudinal matrix twist thus multiplies the relative coefficient by \((-1)^a\). A transverse twist similarly pairs with \(b\).

Normalize each Pfaffian to have positive reference coefficient. The quadratic sign rule \cite[Theorem~5.1]{CR} gives \((-1)^{ab+ra+sb}\) for the first, with \(r,s\) bits. In the second, \(r\) changes to \(r+1\). With \(R=(-1)^r\), \(S=(-1)^s\), the full table is
\[
\begin{array}{c|rrrr}
 & Z_{00}& Z_{01}& Z_{10}& Z_{11}\\ \hline
 + & 1&S&R&-RS\\
 - & 1&S&-R&RS
\end{array}
\]
Half the sum selects \(a=0\) and half the difference selects \(a=1\). Choosing \(a=s\) makes both surviving coefficients equal up to the common sign. In particular for some \(\epsilon_n,\epsilon'_n\in\{\pm1\}\),
\[
 \tfrac12\big|\epsilon_n F_n^++\epsilon'_n F_n^-\big|=Z_{s0}+Z_{s1}.
\]
Here \(s\) is independent of all sufficiently large \(n\). Indeed compare the all-external matching to the one obtained by keeping the spins constant in the representatives and reversing the comparisons across a single longitudinal cut. The latter has \((a,b)=(0,1)\). Only a bounded strip around the cut changes, since the edge displacements in the chosen basis are fixed. Place the longitudinal matrix seam away from the strip. The relative Pfaffian sign is the product of the signs along the alternating cycles in this strip, unchanged on adding columns elsewhere. This fixes \((-1)^s\).

Give an agreeing spin pair weight \(w_e\) and a disagreeing pair weight one. In these units each \(Z_{ab}\) is half a spin sum. Incorporate the transverse twist in a column of \(mp^2\) spins and use a window of successive columns wide enough to include every interaction assigned to its central column. The transfer matrix \(T\) shifts the window by one, with weight the product of these central factors on compatible overlaps. It is primitive, since every window can follow every other after sufficiently many shifts. It commutes with global reversal \(\mathcal F\). The two longitudinal closures give
\[
 Z_{s0}+Z_{s1}=\tfrac12\big(\operatorname{tr}T^n+\operatorname{tr}(\mathcal F T^n)\big)
              =\lambda^n(1+o(1)),
\]
where \(\lambda>0\) is the simple Perron root. The leading coefficient is one because the positive Perron vector is fixed by \(\mathcal F\).

\noindent\textbf{Consequences for unit roots.}
The positive sum excludes \(f\equiv0\). List the unit roots as \(q\) reciprocal pairs \(u_j,\bar u_j\), with multiplicities. Reciprocity gives even multiplicity at \(1,-1\). Factoring the products above gives a common \(C>0\) with
\[
  |F_n^\pm|=C^n(1+o(1))\prod_{j=1}^q |u_j^n\mp 1|.
\]
Indeed each pair off the circle contributes an exponential and a factor \(|1\mp r^n|\) with \(|r|<1\), after taking the square root. If \(q>0\), choose unbounded \(n\) with all \(u_j^n\to1\), by simultaneous recurrence on a compact torus. The absolute half sum divided by \(C^n\) tends to \(2^{q-1}\). Taking \(n\)th roots first gives \(C=\lambda\). The exact Perron coefficient then gives \(2^{q-1}=1\), hence \(q=1\). An exponential growth rate alone would leave the multiplicity undetermined. Shifting these indices by one gives \(u_1^n\to u_1\). For nonreal \(u_1=e^{i\theta}\) neither the sum nor the absolute difference of \(|\sin(\theta/2)|\) and \(|\cos(\theta/2)|\) is one. This contradicts the same transfer formula. Thus a unit root of \(f\) can only be a single double root at one of \(1,-1\).

For \(m=1\), both endpoint values are squares of real Pfaffians. At least one is positive, so \(f\ge0\) on the circle. The union of these circles over primitive \(d\) contains every pair of roots of unity, by writing both as powers of one root and dividing the exponent vector by its greatest common divisor. Continuity gives \(\mathcal D\ge0\) on the torus.

Suppose that a unit zero has a nontrivial integral character of finite order. Completing the primitive character to a basis puts the zero in the form \(z^d v^e\) with \(v^m=1\). The strip test forces \(z=\pm1\). Interchanging the directions and taking width two forces \(v=\pm1\). Thus any such zero is a real corner. For width two the strip product contains both transverse signs. Its double-root bound allows at most one zero among the four corners, and the corresponding factor has strictly positive second angular derivative in the longitudinal direction. Varying the basis and rescaling gives this strict inequality along every nonzero integral direction. Section~\ref{sec:classify} rules out irrational zeros and proves strictness in every real direction.

\section{Classification of spectral zeros}\label{sec:classify}

Theorem~\ref{thm:E} gives the spectral alternative proposed in \cite[Section~1.2]{KSW} for the triangular-lattice Fisher family with arbitrary positive periodic weights. Kenyon, Sun and Wilson treat the three-weight cell in \cite[Proposition~1.1, Fig.~17 and Appendix~A.1]{KSW}. Their broader question for general nonbipartite dimer graphs lies beyond this result.

Li's Theorem~1.1 in \cite{Li} concerns a cylinder. The torus result there, Theorem~1.2, assumes unit internal weights and an even number of incident external weights below one at each triangle. Grimmett and Li \cite[Proposition~10.3 and Example~10.4]{GL} state reality for \(k\times1\) triangular Ising periods and discuss correlations off the spectral locus. For the distinct question of genus-one classification on isoradial graphs, including a frustrated triangular example, see de Tili\`ere and Rey \cite[Section~5.2 and Theorem~65]{TR}. Here both periods may vary, with no genus or Harnack hypothesis. Our classification concerns the intersection with the unit torus.

\noindent\textbf{Proof of Theorem~\ref{thm:E}.}
Section~\ref{sub:pl-strips} gives nonnegativity and controls all rational directions. The remaining steps exclude nonreal zeros by changing internal triangle weights, then establish strict angular curvature in every real direction.

\subsection{Independent variations of the Fisher weights}\label{sub:pl-variations}

The strip argument allows arbitrary positive external weights, including
the diagonal weights, by taking \(j_e=\tfrac12\log w_e\).
If the internal weights on a triangle are \(a_{ij}>0\), multiply the row
and column of vertex \(i\) by
\((a_{jk}/(a_{ij}a_{ik}))^{1/2}\), where \(j,k\) are the other vertices.
Doing this simultaneously normalizes all internal weights to one and
changes the external weights by positive factors. The determinant is
multiplied by a positive constant independent of the character. Thus
nonnegativity and the strip restrictions hold in the full positive
family. In particular we may vary the signed entries on the internal
edges independently through small real increments, keeping their signs
and all external weights fixed. Choose representatives with each
decorating triangle wholly within a cell. The full positive family is essential here. A square-lattice Ising table with fixed decoration need not supply these perturbation directions.

Write \(\chi(\ell)=z^{\ell_1}w^{\ell_2}\). If a nonreal unit character
\(\chi\) is a zero, then \(\chi(\ell)\ne1\) for all nonzero integral
\(\ell\). Indeed a relation makes the value on a primitive vector a root
of unity. Complete that vector to a basis and enlarge its period by the
order of the root. In the enlarged basis one coordinate is now one, so
the other is real by the strip restriction. Returning to the original
basis, that real coordinate forces the first coordinate to be real as
well. Consequently the values \(\chi(\ell)^2\) are all distinct as \(\ell\)
runs through \(\mathbb Z^2\).

\clearpage
\subsection{A phase obstruction for a single nullvector}\label{sub:pl-phase}

We record an elementary property of the three terms of a row equation.
Suppose two triples \(x,y\) satisfy
\[
   a x_1+b x_2+c x_3=0,\qquad a y_1+b y_2+c y_3=0,\qquad c\ne0.
\]
If \(x_1y_2=y_1x_2\), then the analogous identities hold for the pairs
\(1,3\) and \(2,3\), by elimination. Hence for any function \(f\) on the
ratios occurring with \(x_j\ne0\), the triple
\[
  x_j f(y_j/x_j)\quad(x_j\ne0),\qquad 0\quad(x_j=0)
\]
satisfies the same row equation. All nonzero \(x_j\) acquire the same
multiplier. We use this observation with the first two neighbors in a
decorating triangle and the third across its external edge.

At a nonreal zero put \(H=iK(\chi)\), a Hermitian matrix. For an internal
edge \(e=(i,j)\) let \(H_e\) be its derivative in the signed entry
\(k_{ij}\), changing the opposite entry by the negative increment. We claim
that
\begin{equation}\label{eq:pl-obstruction}
     0\ne u\in\ker H\quad\Longrightarrow\quad
        u^*H_e u\ne0\text{ for some internal edge }e.
\end{equation}
Otherwise \(\overline u_i u_j\) is real on each internal edge.
In the row at vertex \(i\), take as first triple the three values
\(x_j=\chi(\ell_{ij})u_j\), with \(\ell_{ij}\) the displacement of the
corresponding neighbor, and as second triple their conjugates. The
coefficients of the row are real, and the two internal neighbors are
adjacent with zero displacement. The preceding observation applies.
In particular the change
\[
        \Phi_m(x)=x(x/\overline x)^m\quad(x\ne0),\qquad
        \Phi_m(0)=0,\qquad m=0,1,\ldots
\]
preserves the equations on these triples. As
\(\Phi_m(\lambda x)=\lambda^{2m+1}\Phi_m(x)\) for \(|\lambda|=1\),
the vector \(\Phi_m(u)\) gives a nonzero solution at \(\chi^{2m+1}\).

Expand \(\mathcal D(\chi)=\sum_\ell a_\ell\chi(\ell)\) on its finite Laurent support.
The equations
\[
        \sum_\ell a_\ell\chi(\ell)\bigl(\chi(\ell)^2\bigr)^m=0
                        \qquad(m\ge0)
\]
have a Vandermonde matrix with distinct nodes by Section~\ref{sub:pl-variations}. They force
every \(a_\ell\) to vanish. This contradicts the strip restriction, for
example at \((i,1)\), and proves \eqref{eq:pl-obstruction}.

\subsection{Rank reduction}\label{sub:pl-reduction}

Fix the putative nonreal character and, among the internal weight tables
singular at this character, choose one of maximal rank, keeping all external weights fixed. Let \(U\) have
columns forming a basis of its kernel. For later use we describe the
reduction to this kernel. Complete \(U\) by a fixed matrix \(V\) to a
basis, with the columns of \(V\) spanning the orthogonal complement.
For a nearby Hermitian matrix \(H'\) set
\[
 Q=U^*H'U-U^*H'V(V^*H'V)^{-1}V^*H'U .
\]
The complementary block stays invertible and
\[
        |\det[U\ V]|^2 \det H'=\det(V^*H'V)\det Q .
\]
At the base matrix \(Q=0\) and
\(\dot Q=U^*\dot H U\). Since \(\det H'=i^{6p^2}\mathcal D\) for the varying
symbol, \(\det Q\) has one weak sign near the base point.

Choose \(e=(i,j)\) as in \eqref{eq:pl-obstruction} for one nonzero nullvector.
Along \(H+tH_e\) the first derivative of \(Q\) is nonzero. Hence for
all sufficiently small \(t\ne0\) the rank increases. A kernel vector
vanishing at \(i,j\) would stay in the kernel throughout this perturbation,
contradicting maximal rank among singular tables. Evaluation at these two
vertices is therefore injective on the kernel. The dimension is at most
two, and it cannot be one since a scalar \(Q\) with nonzero derivative
would change sign. Normalize the two columns of \(U\) to have the
identity as their evaluation matrix at \(i,j\). The compressed derivative
\(U^*H_eU\) has determinant \(-1\).

\subsection{The two-dimensional kernel}\label{sub:pl-kernel}

It follows that \(\det Q\le0\) near the base point, allowing changes of both
weights and angles. Taking derivatives in each weight direction shows that
every matrix in the real span \(\mathcal S\) of the internal derivatives
\(U^*H_eU\) has nonpositive determinant.

Write a Hermitian two-by-two matrix in coordinates
\[
    \begin{pmatrix}t+x_1&x_2-i x_3\\ x_2+i x_3&t-x_1\end{pmatrix}.
\]
Its determinant is \(t^2-|x|^2\). Its quadratic form on a unit vector
\((a,b)\in\mathbb C^2\) is \(t+n\cdot x\), where
\(n=(|a|^2-|b|^2,2\operatorname{Re}(\bar a b),2\operatorname{Im}(\bar a b))\)
ranges over the entire unit sphere. For real symmetric matrices and real
vectors omit the third coordinate, giving the unit circle.

Projection to \(x\) is injective on \(\mathcal S\). Thus \(t=c\cdot x\) on
its image \(W\), with \(c\in W\), \(|c|\le1\). If \(W\) were proper, there
would be a unit \(n\) with projection \(-c\) on \(W\). The corresponding
unit vector would have zero quadratic form for every derivative, violating
\eqref{eq:pl-obstruction} after multiplication by \(U\). Thus the three \(x\) coordinates of
\(Q\) have surjective weight derivative. We shall use the same argument
with two coordinates for real symmetric matrices.

By the implicit function theorem three independent internal weight directions suffice to keep
these coordinates zero as the first angle varies on a small interval.
The weights remain positive. The reduced matrix is scalar, and
\(\det Q\le0\) forces that scalar to be zero. The interval can be chosen
so that all its characters are nonreal, but it contains a first coordinate
that is a root of unity. This contradicts Section~\ref{sub:pl-variations} and proves reality.

At a real zero, the matrix is real skew-symmetric of even size. The
determinant vanishes to order two along the first coordinate by the strip
result. The corank is positive and even, and is at most the vanishing
order by multilinearity, hence equals two. Two different real zeros would
fold to one zero on doubling both periods. The product formula would give
order at least four there on the same slice, which is impossible. These
conclusions hold throughout the positive family.

\subsection{The angular Hessian at a real zero}\label{sub:pl-hessian}

Absorb the corner signs into the external entries. Write \(K\) for the
real skew matrix at the corner and \(\xi\) for small increments of the
signed internal entries, with base point \(\xi=0\). In this section angular
offsets \(\theta\) are in radians. The entry from \(i\) to \(j\) has factor
\(\exp(i\theta\cdot\ell_{ij})\). In direction \(d\in\mathbb R^2\) put
\[
 D_{ij}=d\cdot\ell_{ij},\qquad B_d=\partial_d(iK)(0),\qquad
 (B_d)_{ij}=-k_{ij}D_{ij},\qquad L_d=U^{\mathsf T}B_dU ,
\]
using a real kernel basis \(U\). In particular \(B_d\) is real symmetric
and is independent of the internal increments.

Use the reduction of Section~\ref{sub:pl-reduction} with real \(U,V\). Conjugation at opposite
angles gives
\[
 Q(\xi,\theta)=A(\xi,\theta)+i\,m(\xi,\theta)
                \begin{pmatrix}0&1\\-1&0\end{pmatrix},
\]
where \(A\) is real symmetric and odd in \(\theta\), and the real function
\(m\) is even. The complementary block at the origin is \(i\) times an
invertible real skew matrix of size \(6p^2-2\). Comparing its determinant
sign with \(i^{6p^2}\) gives \(\det Q\le0\) nearby.
At the base point \(\partial_d A=L_d\), so \(\det L_d\le0\) for every \(d\).
For \(e=(1,0)\) the strict order-two result gives \(\det L_e<0\).
The same nonpositivity holds for the angular form on the kernel at
each nearby table singular at the corner.

\noindent\textbf{Variation of the angular form.}
A nonzero \(u\in\ker K\) is in the radical of the angular form if
\(u^{\mathsf T}B_d z=0\) for all \(z\in\ker K\). In that case one can solve
\[
                             Kv=-B_du,
\]
since the range of \(K\) is the orthogonal complement of its kernel.
We need a local consequence. For \(d\ne0\) it is impossible that
\begin{equation}\label{eq:pl-vanish}
          v_i u_j-v_j u_i=0
              \quad\text{on every internal edge }(i,j).
\end{equation}
In fact it is enough that the equation for \(v\) hold in each row having
at least one neighbor with nonzero \(u\).

To prove this, in such a row \(i\) use the two triples
\(x_j=u_j\) and \(y_j=v_j-D_{ij}u_j\). Both have weighted sum zero.
The two internal neighbors have \(D_{ij}=0\) and are joined by an internal
edge, so \eqref{eq:pl-vanish} permits the rescaling in Section~\ref{sub:pl-phase} with \(f(t)=e^{-iat}\).
It follows that
\[
      u_j(a)=u_j\exp(-ia v_j/u_j)\quad(u_j\ne0),\qquad
      u_j(a)=0\quad(u_j=0)
\]
solves the Bloch equations at angular offset \(ad\). Indeed the rescaled
entry in row \(i\) is \(e^{iaD_{ij}}u_j(a)\). Rows with no active neighbor
vanish automatically. This gives a nonzero solution for every real \(a\),
contrary to Section~\ref{sub:pl-kernel}.

For a variation \(\dot K\) supported on the internal edges, define
\[
                   F_u(v)(\dot K)=v^{\mathsf T}\dot K u .
\]
Thus \eqref{eq:pl-vanish} says \(F_u(v)=0\). If \(u(t)\) is a differentiable kernel vector
along a path of tables, with \(u(0)=u\), then \(K\dot u=-\dot K u\).
Since \(u^{\mathsf T}B_d=v^{\mathsf T}K\), we obtain
\begin{equation}\label{eq:pl-variation}
       \left.\frac{d}{dt}\right|_{0} u(t)^{\mathsf T}B_d u(t)
                              =-2F_u(v)(\dot K).
\end{equation}

\noindent\textbf{The case of vanishing mass derivative.}
At zero angle the only possible nonzero part of \(Q\) is the skew term
with coefficient \(m\). In a basis \(U=(u,z)\), the weight derivative
of \(m(\xi,0)\) is \(u^{\mathsf T}\dot K z\). Suppose first that this
functional vanishes. We show directly that this would contradict the
angular determinant inequality.

Normalize \(u,z\) by evaluations at two vertices on which the basis
matrix is invertible, so the two rows there become \((1,0),(0,1)\).
The hypothesis gives \(u_i z_j=z_i u_j\) on every internal edge.
The rescaling of Section~\ref{sub:pl-phase} with the triples of \(u,z\) and \(f(t)=t\)
shows that the vector equal to \(z\) where \(u\ne0\) and zero elsewhere
lies in the kernel. It vanishes at both chosen vertices, hence is zero.
The two supports are disjoint. Furthermore each internal edge meeting
the support of \(u\) has \(z=0\) at both ends. If a row has any neighbor
with nonzero \(u\), one of its two internal neighbors must have nonzero
\(u\), since the external coefficient is nonzero. Both internal neighbors
then have \(z=0\), and the row equation for \(z\) gives the same conclusion
at the external neighbor. In particular, at a vertex where \(u_i\ne0\),
the two other vertices of its triangle have zero \(z\), so the external
neighbor also has zero \(z\). Thus \(u^{\mathsf T}B_d z=0\) for every \(d\).

The matrices \(L_d\) are now diagonal, say
\(\operatorname{diag}(\alpha(d),\gamma(d))\), with linear entries and
\(\alpha(e)\gamma(e)<0\). Choose a nonzero \(d\) annihilating \(\alpha\).
The inequality \(\alpha(d+te)\gamma(d+te)\le0\) for both signs of \(t\)
forces \(\gamma(d)=0\). Take real solutions \(Kv=-B_d u\),
\(Kw=-B_d z\). For every real \(r\), \(v-rw\) still satisfies the equation
for \(v\) on rows having a neighbor with nonzero \(u\), by the preceding
support property. The variation argument implies \(F_u(v)\ne r F_u(w)\) for every
\(r\). We can therefore choose an internal variation with
\[
                F_u(w)(\dot K)=0,\qquad F_u(v)(\dot K)\ne0 .
\]
Discard its entries on edges disjoint from the support of \(u\).
Neither test changes, and now \(\dot K z=0\).

Along \(K+t\dot K\), \(z\) remains a kernel vector. The corank is two by
Section~\ref{sub:pl-kernel}, and we can continue \(u\) differentiably by solving the
complementary equations with the two kernel coordinates fixed. In the
basis \(u(t),z\) the derivative of the angular form in direction \(d\)
is \(\operatorname{diag}(\lambda,0)\) with \(\lambda\ne0\), by \eqref{eq:pl-variation}.
The mixed derivative is \(w^{\mathsf T}K\dot u=-F_u(w)(\dot K)=0\).
Vary also the angular direction to \(d+tr e\). Dividing the determinant
inequality by \(t^2\) and taking the limit gives
\[
                    (\lambda+r\alpha(e))r\gamma(e)\le0
                              \quad\text{for every }r .
\]
This fails for one sign of small \(r\). We have proved that the mass
derivative is nonzero.

\noindent\textbf{Completing the Hessian argument.}
The tables singular at the corner now form the smooth hypersurface
\(\Sigma=\{\xi:m(\xi,0)=0\}\) near the base point. On it the kernel has a
smooth basis obtained from \(U\) by solving the complementary equations.
Explicitly, if \(H'=iK(\xi,0)\), the lifted columns are
\(U-V(V^*H'V)^{-1}V^*H'U\). The angular derivative of \(A\) on this
surface is the form \(B_d\) on these columns. This follows by
differentiating the reduced form, since terms differentiating a lifted
vector pair against a kernel equation.

Suppose \(\det L_d=0\) for some \(d\ne0\). For any nonzero vector \(u\)
in the radical, complete it to a basis \(u,z\), and solve \(Kv=-B_d u\).
The tangent constraint on \(\dot K\) is \(F_u(z)(\dot K)=0\).
The functional \(F_u(v)\) cannot vanish on this tangent space.
Otherwise \(F_u(v-rz)=0\) for some real \(r\), although \(v-rz\) also
solves the equation for \(v\), contrary to the variation argument. Accordingly \eqref{eq:pl-variation}
gives a nonzero first variation of the angular form on \(u\) along some
path in \(\Sigma\). If \(L_d\) has rank one, its determinant in this
basis has nonzero derivative along that path, since the other diagonal
entry is nonzero. This contradicts nonpositivity.

It remains to exclude \(L_d=0\). Write \(L_d(\xi)=\partial_d A(\xi,0)\)
in the fixed reduced coordinates. The real linear space
\[
            \mathcal V=\{\dot L_d+r L_e:
                   \dot \xi\in T_0\Sigma,\ r\in\mathbb R\}
\]
consists of matrices of nonpositive determinant. Indeed take a curve in
\(\Sigma\) with tangent \(\dot \xi\), use directions \(d+tr e\), and again
divide by \(t^2\). By the preceding variation argument every nonzero
real vector has nonzero quadratic form for some member of \(\mathcal V\).
Section~\ref{sub:pl-kernel} in its real version shows that the projection to the two
traceless coordinates is onto.

For a real parameter \(a\) consider the three equations obtained by
setting to zero \(m(\xi,a(d+r e))\) and the two traceless coordinates of
\[
                          a^{-1}A(\xi,a(d+r e)).
\]
The quotient extends smoothly to \(a=0\) with value \(L_{d+r e}(\xi)\),
by integrating the angular derivative along the segment from zero.
The equations hold at \(\xi=r=a=0\). Their derivative in \((\xi,r)\) is
onto, since the mass derivative is nonzero and on its kernel the
remaining derivative has the two coordinates just considered.
The implicit function theorem now supplies solutions for every small
\(a\). At a nonzero such \(a\), \(Q\) is scalar and its determinant is
nonpositive, hence \(Q=0\). The angle \(a(d+r e)\) is small and nonzero,
contradicting reality of the zeros.

We conclude that \(\det L_d<0\) for every nonzero \(d\). The quadratic
coefficient of the full determinant in direction \(d\) is a fixed
positive multiple of \(-\det L_d\), proving positive definiteness. This completes the proof of Theorem~\ref{thm:E}. \hfill\(\square\)

\subsection{The gap locus and exceptional temperatures}\label{sub:pl-exceptions}

\begin{cor}[Independent and tied weights]\label{cor:pl-generic}
Use the square-lattice specialization, with unit internal triangle weights and unit external weights on the added diagonals. For fixed \(p\), gap failure is the zero set of a nonzero integer polynomial in the \(2p^2\) positive external weights of the original square bonds. The same holds in the free variables when some \(j_e\) are fixed to zero and others agree up to specified signs in groups. Gapped choices with computable dimensionless couplings are dense.
\end{cor}

By Theorem~\ref{thm:E} the four corners suffice for all weights of a fixed period. The free-spin value supplies a common nonvanishing point. At \(w_e=1\) each sector on a torus with \(V\) spins has exactly \(2^{V-1}\) matchings. Summing the four sector signs shows that each real twisted Pfaffian has magnitude \(2^V\). In fact
\[
                     \mathcal D(z,w)=2^{2p^2}\qquad (|z|=|w|=1).
\]
For a width-one strip, Section~\ref{sub:pl-strips} excludes nonreal unit roots, and the corner computation excludes the others. A nonconstant reciprocal Laurent polynomial on this strip has a nonempty list of root pairs \(r_i,1/r_i\) with \(0<|r_i|<1\). Factoring the cover product now gives the exact identity
\[
                       2^{np^2}=C^n\prod_i|1-r_i^n|.
\]
Taking \(n\)th roots fixes \(C=2^{p^2}\). Choose unbounded \(n\) such that all \((r_i/|r_i|)^n\to1\). Eventually every factor is strictly less than one, a contradiction. Thus every such strip is constant. Density gives the displayed torus identity.

The product of the four corner determinants is a polynomial in the bond weights with integer coefficients. It is nonzero at the free-spin table and vanishes exactly at gap failure. Substituting \(1,u_i,u_i^{-1}\) for forced zero, equal and opposite couplings and clearing positive monomial denominators gives the same conclusion for grouped variables. The complement is open and dense, so every open neighborhood in the positive weights contains rational gapped choices. Taking half logarithms gives computable dimensionless couplings. For computable starting data and computable \(\beta>0\), this also gives arbitrarily small computable perturbations in the allowed coupling coordinates. \hfill\(\square\)

\begin{cor}[Temperature rays]\label{cor:pl-ray}
For any fixed signed real square-lattice table \(J\), only finitely many \(\beta>0\) fail the gap condition.
\end{cor}

Along a ray \(w_e=\exp(2\beta J_e)\) the polynomial becomes a sum of exponentials. Collect equal exponents and drop zero coefficients. Its value at zero excludes the empty sum. With \(k\) distinct exponents there are at most \(k-1\) distinct real zeros, by dividing by the lowest exponential, differentiating and applying Rolle's theorem inductively. \hfill\(\square\)

\begin{cor}[Algebraic dimensionless couplings]\label{cor:pl-alg}
If every \(j_e=\beta J_e\) is algebraic, the square-lattice table is gapped and \(M\) is computable, even if the factors \(\beta,J_e\) are not separately computable.
\end{cor}

Evaluation of the corner product now gives an integer linear combination of exponentials of distinct algebraic numbers. The sum of its coefficients is the nonzero free-spin value. Lindemann--Weierstrass excludes cancellation (see Eberl's Isabelle formalization \cite{LW}). Algebraic reals admit computable names. Apply Corollary~\ref{cor:pl-point} to the table \(j_e\) at inverse temperature one. The algebraicity hypothesis concerns the exponents, as opposed to the weights \(w_e\). \hfill\(\square\)

\clearpage
\section{Correlation decay at a spectral zero}\label{sec:node}

Return to the square lattice, so every added diagonal has coupling zero. The argument has three steps. First we identify the spin differences under every stationary law, even though the infinite inverse is unbounded. Next we find a rank-two jump in the row symbol. Finally we estimate the resulting finite determinants.

\subsection{The law of spin differences at a node}\label{sub:pl-singular}

\begin{lem}[Stationary laws at a node]\label{lem:pl-node}
Suppose the square-lattice Fisher determinant has a unit-torus zero. Every \(\mu\in\mathcal G\) projects to the same mixing matching law \(\eta\), determined by the external edges crossing original square bonds. For any finite list of distinct such edges, \eqref{eq:pl-gen} holds with the Fourier coefficients of the integrable inverse symbol. We take the infinite-volume limit first, then approach the node along the gapped family constructed below. In particular \eqref{eq:pl-row} holds for each finite row.
\end{lem}

In the normalized angular coordinates of Section~\ref{sub:pl-edges}, Theorem~\ref{thm:E} gives
one zero, at \((z_0,w_0)=(e^{2\pi i\alpha},e^{2\pi i\gamma})\) with
both signs real. Write \(x,y\) for angular offsets from \((\alpha,\gamma)\)
in \([-1/2,1/2]\) and \(r=(x^2+y^2)^{1/2}\). We use the same notation
for a symbol and its expression in angular variables.

The plane matrix no longer has a bounded inverse on \(\ell^2\).
Truncate a nonzero Bloch solution to an \(N\) by \(N\) square of cells.
Its squared norm is proportional to \(N^2\), while the image is supported
in a boundary strip and has squared norm \(O(N)\). Nevertheless the
inverse symbol is integrable. Its adjugate vanishes at the node by
corank two, and its determinant is bounded below by \(cr^2\). Denote
the Fourier coefficients of this inverse again by \(G\).

\noindent\textbf{Approach through gapped tables.}
Multiply every horizontal and vertical weight by \(1-s\), leaving the
diagonal weights one. At \(s=1\) there is a unique matching of nonzero
weight on the one-cell torus. In each decorating triangle the two ports
without a surviving external edge must be paired together, forcing
the diagonal external edge. All four corner Pfaffians are therefore
nonzero at \(s=1\). Being polynomials in \(s\), they stay nonzero
throughout some \(0<s<s_0\). Theorem~\ref{thm:E} gives a gap for every such \(s\).

Put \(\mathcal D_s=\det K_s\) and \(m_s=\mathcal D_s(\alpha,\gamma)\).
Reality of the corner gives \(\mathcal D_s(\alpha+x,\gamma+y)=\mathcal D_s(\alpha-x,\gamma-y)\),
so the angular gradient there is zero for every \(s\). Uniform positivity
of the Hessian near the node gives \(\mathcal D_s\ge m_s+cr^2\) for small \(s,r\).
At the corner every entry of the adjugate is bounded by \(C\sqrt{m_s}\).
Indeed for a real skew matrix the derivative of the determinant in a
skew entry direction is twice a signed cofactor, and differentiation
of the squared Pfaffian gives twice the Pfaffian times a signed
complementary Pfaffian. The latter minors are uniformly bounded.
The diagonal cofactors vanish. Bounded angular derivatives now give
\[
 \|K_s^{-1}\|\le C\frac{\sqrt{m_s}+r}{m_s+cr^2}\le C'/r\qquad(r>0).
\]
Away from the node convergence is uniform. The integral over a disk
of radius \(\delta\) is thus \(O(\delta)\) uniformly for small \(s\),
and \(K_s^{-1}\to K^{-1}\) in \(L^1\).

Every fixed endpoint matrix from Section~\ref{sub:pl-edges} therefore converges.
The squared generating polynomials and their normalization give a
limiting matching law \(\eta\) as before. Its inverse coefficients tend
to zero at infinity by the Riemann--Lebesgue lemma, so the same
factorization proves mixing.

\noindent\textbf{Order of choices.}
Fix a pattern \(y_*\) and a tolerance \(\delta>0\). We will choose a factorization error \(\varepsilon\), then one gapped reference table \(s_*\), then a grid spacing. All three are fixed while \(N\to\infty\) for each sufficiently small \(s>0\). Only then do we send \(s\downarrow0\), followed by the exponential test parameter \(t\downarrow0\) and \(\delta\downarrow0\).
To compare this limit with a Gibbs law at \(s=0\), we need a grid of
positive density chosen \emph{before} \(s\downarrow0\). The exponential
decay constants of the gapped tables need not be uniform. Instead we
use a factorization of the error in the endpoint matrix.

For an error matrix \(E\) consider representations
\[
 E_{ij}=\langle a_i,b_j\rangle,\qquad
             \|a_i\|^2,\ \|b_j\|^2\le\varepsilon
\]
in a real Hilbert space. We can restrict to the span of the vectors.
Such bounds add under sums of errors by orthogonal direct sum, and
persist under restriction of rows and columns and changes of row signs.
They also persist under diagonal repetition, by using disjoint copies
of the space. If the absolute row and column sums are at most
\(\varepsilon\), take coordinates indexed by pairs \((i,j)\).
In that coordinate put \(\sqrt{|E_{ij}|}\) in \(a_i\) and its signed
version in \(b_j\), leaving the other vectors zero there.

A second source of these representations is an integrable matrix
function \(R\) on the torus. For arbitrary placement vectors \(u,v\)
the matrix
\[
 E_{(i,u),(j,v)}
     =\operatorname{Re}\int e^{2\pi i(u-v)\cdot\theta}R_{ij}(\theta)\,d\theta
\]
admits the bound \(\varepsilon=\sum_{ij}\int |R_{ij}|\), independently
of the number of placements. Use one copy of complex \(L^2\) for
each pair \(i,j\) with the real inner product. In that summand put
\(e^{2\pi i u\cdot\theta}\sqrt{|R_{ij}|}\) times the phase of \(R_{ij}\)
in the row vector, and \(e^{2\pi i v\cdot\theta}\sqrt{|R_{ij}|}\) in
the column vector.

Fix a pattern \(y_*\) of agreements and disagreements on a finite list
of square bonds with \(d\) decorated endpoints. Write \(T=W[y_*]\)
for the single-patch matrix at \(s=0\), and \(p_*=\eta(y_*)\).
For the plane matrix \(W\) on translated patches the integrand in the
last display is obtained by using the appropriate entries of \(K_s^{-1}\),
the signed edge weights and the phases for the endpoint offsets.
It converges entrywise in \(L^1\). We apply the display to differences
of these integrands. The row replacements for absence affect errors
only by signs.

Choose \(L_0\) by \eqref{eq:pl-left} for this \(T\) and \(a=(p_*+\delta)^2\). Fix \(\varepsilon>0\) so that
\[
  |\det L_0|^{-2}\exp\bigl(d(1+\|L_0\|_{\rm HS}^2)\varepsilon\bigr)<(p_*+\delta)^4.
\]
This is possible because \(|\det L_0|a>1\). Now fix a gapped reference table at a
sufficiently small \(s_*>0\). The plane matrix for any sufficiently
small \(s>0\) differs from that at \(s_*\) with factorization bound
\(\varepsilon/4\), by the \(L^1\) estimate. The repeated single-patch
matrix at \(s_*\) differs from the repetition of \(T\) with the same
bound. Next fix a grid spacing large enough that the off-diagonal
patch blocks at \(s_*\) have absolute row and column sums at most
\(\varepsilon/4\), by exponential decay. Use this grid inside the
central square of side \(N/3\). Finally, for each fixed small \(s>0\),
take \(N\) large enough for the twisted torus matrices at \(s\) to
differ from the plane matrix there by at most \(\varepsilon/4\) in
absolute row and column sums. Indeed each entry error is exponentially
small in \(N\) by the image estimate, and there are only \(O(N^2)\)
entries per row or column.

Consequently, for every subset of \(k\) grid placements the twisted
pattern matrix has the form
\[
           T^{\oplus k}+UV,\qquad
           \|U\|_{\rm HS}^2,\ \|V\|_{\rm HS}^2\le kd\varepsilon ,
\]
where the rows of \(U\) and columns of \(V\) are the factor vectors.
Let \(\mathcal L=L_0^{\oplus k}\). The block matrix
\[
 B=\begin{pmatrix}\mathcal L T^{\oplus k}&\mathcal L U\\ -V&I\end{pmatrix}
\]
has determinant \((\det L_0)^k\det(T^{\oplus k}+UV)\). Its squared
Hilbert--Schmidt norm exceeds its dimension by at most
\(kd(1+\|L_0\|_{\rm HS}^2)\varepsilon\), since every row of \(L_0T\)
has Euclidean norm at most one. Applying \(s^2\le e^{s^2-1}\) to its
singular values gives
\[
 |\det(T^{\oplus k}+UV)|^2
   \le\left[
      |\det L_0|^{-2}\exp\bigl(d(1+\|L_0\|_{\rm HS}^2)\varepsilon\bigr)
       \right]^k .
\]
By construction the bracket is less than \((p_*+\delta)^4\). The absolute signed pattern
mass is therefore at most \((p_*+\delta)^k\).

The exponential moment argument of Section~\ref{sub:pl-common} now applies.
The change in each dimensionless square coupling is
\(\tfrac12\log(1-s)=O(s)\). Thus comparison with the original Gibbs law
costs \(\exp(O(N)+O(sN^2))\). After Jensen's inequality divide by the
total number of grid placements, bounded below by a fixed positive
multiple \(\rho N^2\), with \(\rho>0\) independent of \(s\). The extra term in the normalized logarithm is at most \(C(\rho^{-1}N^{-1}+\rho^{-1}s)\). No decay rate uniform in the gap is needed. Let \(N\to\infty\) at fixed \(s\), then
\(s\downarrow0\), and finally let the exponential parameter and
\(\delta\) go to zero. As before, the upper bounds on the partition into
patterns imply equality for every pattern. This proves the common
projection to \(\eta\). Taking \(s\downarrow0\) at each fixed \(n\)
also gives the finite-segment identity
\(c_n^2=\det(I+\Delta_n G)\). \hfill\(\square\)

\subsection{The row symbol and its rank-two jump}\label{sub:pl-jump}

Choose the cell origin at \(v\). Changing the cell representatives only
permutes the Bloch coordinates and multiplies them by character values,
hence preserves the determinant. A block of the seam consists of the
two endpoints of each of \(p\) successive crossed edges. The lower
endpoints are in transverse cell \(-1\), the upper in cell zero, with
the same longitudinal index in each pair. Write \(\theta,\psi\) for
the longitudinal and transverse angles. In these representatives
\[
 K(\theta,\psi)=K_0(\theta)+B e^{2\pi i\psi}-B^*e^{-2\pi i\psi}.
\]
The only edges across transverse cell boundaries are the crossed
external edges and their translates. The entries of \(B\) have lower
row and upper column. On the seam let \(C=D\Delta\), with off-diagonal
blocks \(2B,2B^*\) restricted to these endpoints, in lower, upper order.
Let \(E(\psi)\) restrict cell vectors to the endpoints, multiplying
the lower entries by \(e^{-2\pi i\psi}\). Fourier inversion gives
the symbol of the seam matrix of Section~\ref{sub:pl-fourth} as
\[
 \mathcal R(\theta)=D+\int_0^1
             C E(\psi) K(\theta,\psi)^{-1} E(\psi)^*\,d\psi .
\]
With this convention the block at row \(i\), column \(j\) is \(F_{i-j}\),
where \(F_k=\int_0^1 e^{2\pi i k\theta}\mathcal R(\theta)\,d\theta\).

First, \(\mathcal R^2=I\) almost everywhere. To pass the identity from
the gapped case, denote the integrand for the table at \(s\) by \(Z_s\),
including the varying \(C\). In centered coordinates,
\[
          \iint |y|^{1/2}\|Z_s-Z_0\|^2\,dx\,dy\longrightarrow0 .
\]
Indeed the integrand is bounded by a constant times \(r^{-3/2}\) near
zero. Since \(|y|^{-1/2}\) is integrable in the transverse variable,
Cauchy--Schwarz gives convergence of the transverse means in \(L^2\)
in the longitudinal variable. Their symbols with \(D\) added therefore
have squares converging in \(L^1\), proving the identity. We next show
boundedness and compute the one-sided limits.

\noindent\textbf{The singular part of the inverse.}
Let \(U\) have orthonormal columns spanning the kernel at the node.
For \(H=iK\) use normalized angular derivatives at the node and put
\[
 L_x=U^*H_\theta U,\qquad L_y=U^*H_\psi U,\qquad T=L_y^{-1}L_x .
\]
The reduced Hermitian matrix of Section~\ref{sub:pl-hessian} starts with \(xL_x+yL_y\).
The determinant of this pencil is definite by the Hessian conclusion.
Thus \(L_y\) is invertible and \(T\) has distinct conjugate nonreal
eigenvalues \(\lambda_\pm\), with \(\operatorname{Im}\lambda_+>0\).
Write \(P_\pm\) for the projections onto the corresponding eigenlines
along each other, and \(S=P_+-P_-\).

The inverse of the pencil is \(O(r^{-1})\), uniformly by compactness
of the direction circle. Its change under the quadratic remainder
of the reduced matrix is \(O(1)\) by the inverse difference identity.
Since the two off-diagonal blocks in the reduction vanish at the node,
the Schur formula gives
\[
 K^{-1}=i U(yI+xT)^{-1}L_y^{-1}U^*+O(1).
\]
Put \(R=E(\gamma)U\). Freezing \(E\) at the node also costs a bounded
error. Thus for the integrand \(Z_0\) the leading terms are
\[
       \sum_{\pm}\frac{A_\pm}{y+\lambda_\pm x},\qquad
       A_\pm=i C R P_\pm L_y^{-1}R^* .
\]

For integration over a full transverse period replace the denominators by
\[
 \rho_\pm(x,y)=\frac{\exp(2\pi i(y+\lambda_\pm x))-1}{2\pi i}.
\]
On the centered square these vanish only at zero, and the substitution
changes the leading terms by a bounded function. Define the remainder by
\[
          Z_0(\alpha+x,\gamma+y)
                    =\sum_{\pm} A_\pm/\rho_\pm(x,y)+Z_*(x,y).
\]
For \(x\ne0\), the integral of \(1/\rho_\pm\) over the transverse
period is \(-2\pi i\) if \(x\operatorname{Im}\lambda_\pm>0\), and zero
otherwise. This follows by a geometric series in the exponential or
its reciprocal. The integral of \(Z_*\) is continuous in \(x\) even
at zero by bounded convergence, since its integrand is continuous
there for every \(y\ne0\). Hence \(\mathcal R\) is bounded, continuous
off \(\alpha\), and has jump, right limit minus left limit,
\[
           J=-2\pi i(A_+-A_-)=2\pi C R S L_y^{-1} R^* .
\]
Both one-sided limits square to the identity.

Differentiation of \(iK\) in the transverse angle gives
\[
              R^* C R=2U^*(w_0 B+\bar w_0 B^*)U=-L_y/\pi .
\]
Consequently \(X=C R\) and \(Y=-\pi L_y^{-1}R^*\) satisfy \(YX=I_2\).
The half jump \(N=J/2=-XSY\) obeys
\begin{equation}\label{eq:pl-half}
       N^2=Q,\qquad Q=XY,\qquad Q^2=Q,\qquad
                      \operatorname{rank} Q=2 .
\end{equation}
In particular \(J^3=4J\). Orthogonality of \(Q\) is unnecessary.

\noindent\textbf{A quantitative Fourier remainder.}
For the determinant estimate we need control beyond the existence
of one-sided limits. We prove directly that
\[
            F_k=N\,\frac{i z_0^k}{\pi k}+O(|k|^{-2})\qquad(k\ne0).
\]
The local estimates that suffice are
\[
          \|\partial_x^j Z_*(x,y)\|\le C_j r^{-j},
                         \qquad 0\le j\le3,\quad r>0 .
\]
To verify them, write the original integrand entrywise as \(f/d\)
using the adjugate, with \(d=\det K\), and the two model terms as
\(u/v\), with \(v\) a constant times \(\rho_+\rho_-\). Choose the
constant so the quadratic terms of \(d,v\) agree. This is possible
by the reduced pencil. Both \(f,u\) vanish at zero. Since
\(d-v=O(r^3)\), \(u/v=O(1/r)\) and \(f/d-u/v=O(1)\), we have
\(f-u=O(r^2)\). In
\[
             \frac{f}{d}-\frac{u}{v}
                =\frac{(f-u)v-u(d-v)}{dv}
\]
both smooth numerator and denominator vanish to order at least four,
and \(|dv|\ge c r^4\). Taylor's formula bounds their derivatives of
order \(j\le3\) by \(O(r^{4-j})\). Differentiating the product of
the denominator and the remainder proves the estimates successively.
Away from the origin they follow by compactness.

Integrate by parts in \(x\) at each \(y\ne0\) on \([-1/2,1/2]\).
The derivative of \(Z_*\) is integrable on the square. The transverse
mean of the model terms is constant on either side of zero, with
jump \(J\). Its endpoint terms cancel those from \(Z_*\) since the
full integrand is periodic in \(x\). Hence for \(k\ne0\)
\[
  2\pi i k z_0^{-k} F_k
           =-J-\iint e^{2\pi i k x}\partial_x Z_*(x,y)\,dx\,dy .
\]
Let \(h=(2\pi |k|)^{-1}\) and denote the norm of the inner integral
by \(b(y)\). First \(b(y)\le C\) uniformly. On \([-h,h]\) transfer
the derivative to the exponential, using boundedness of \(Z_*\).
On the two tails integrate the exponential once. The endpoint terms
are \(O(h/h)\) and the rest is bounded by
\(C h\int_h^{1/2} x^{-2}\,dx\).
Second, integrating the exponential twice on the whole interval gives
\[
                    b(y)\le C(h+h^2/y^2).
\]
The endpoints are away from the node, and the integral of \(r^{-3}\)
in \(x\) is at most \(2/y^2\). Use the first bound for \(|y|\le h\)
and the second elsewhere. The resulting integral of \(b\) is \(O(h)\),
which proves the Fourier estimate.

\subsection{The determinant estimate and the row bound}\label{sub:pl-decay}

\begin{lem}[Row decay]\label{lem:pl-decay}
Under the hypotheses of Lemma~\ref{lem:pl-node} there is a single constant \(C_0\) for all \(\mu\in\mathcal G\), starting vertices \(v\), and \(n\ge0\) such that
\begin{equation}\label{eq:pl-decay}
 |c_n|=\big|\mu(\sigma_v\sigma_{v+npe_1})\big|\le C_0(n+1)^{-1/\pi^2}.
\end{equation}
All stationary site means vanish, so \(M=0\).
\end{lem}

Use the scalar sawtooth \(g(\alpha+x)=1-2x\) for \(0<x<1\), extended
periodically. It is real, bounded by one and has jump two. Its
coefficients in our convention are
\[
                 g_0=0,\qquad g_k=\frac{i z_0^k}{\pi k}\quad(k\ne0).
\]
Thus \(\mathcal R=N g+\mathcal R_0\), where \(\mathcal R_0\) is continuous
after filling in its value at \(\alpha\), with coefficients
\(O((1+|k|)^{-2})\). Use the same symbols for the corresponding Laurent
operators. They are bounded on \(\ell^2\) by the supremum bounds on the
symbols.

Write \(\Pi=\Pi_n\), and let \(\Pi'_m\) project onto the \(m\) neighboring
indices at each end outside the interval, namely \(-m,\ldots,-1\) and
\(n,\ldots,n+m-1\). The two off-diagonal blocks
\(\Pi\mathcal R_0\Pi'_m\) and \(\Pi'_m\mathcal R_0\Pi\) have uniformly bounded
trace norm. Indeed a row on the inside at distance \(\ell\ge1\) from
the nearest exterior index has Euclidean norm at most
\[
              C\left(\sum_{k\ge\ell} k^{-4}\right)^{1/2}
                            \le C'\ell^{-3/2}
\]
on the outside. Sum the trace norms of the individual rows and use
columns for the other block. The fixed block size only changes the
constant.

Consequently on the compressed space, with the block coordinates
listed first,
\[
 \begin{split}
 I-\Pi\mathcal R \Pi'_m\mathcal R \Pi
        &=I-Q\otimes H_{n,m}+E_{n,m},\\
 H_{n,m}&=\Pi g \Pi'_m g \Pi,\qquad \sup_{n,m}\|E_{n,m}\|_1<\infty .
 \end{split}
\]
Here \(H_{n,m}\) uses the scalar projections. Every error term has one
of the preceding trace norm bounds times a bounded operator norm,
by the trace norm inequality for products. Since \(g\) is real with
\(|g|\le1\), we have \(0\le H_{n,m}\le I\).

Conjugate on the block coordinates by a fixed similarity taking \(Q\)
to an orthogonal projection. This costs a fixed factor in the error
bound. The main term is now positive semidefinite with trace norm equal
to its dimension minus \(2\operatorname{tr}H_{n,m}\). By the triangle
inequality and the determinant bound in Section~\ref{sub:pl-fourth},
\[
     \left|\det(I-\Pi\mathcal R \Pi'_m\mathcal R \Pi)\right|
                 \le\exp\bigl(-2\operatorname{tr}H_{n,m}+O(1)\bigr).
\]
At fixed \(n\), let \(m\) tend to infinity. The compressed products
converge entrywise, and \(\mathcal R^2=I\) gives
\[
          \det(I-\Pi\mathcal R(1-\Pi)\mathcal R \Pi)
                      =\det(\Pi\mathcal R \Pi)^2=c_n^4 .
\]
For a displacement \(k\) there are \(\min(n,|k|)\) pairs with the row
inside and the column outside. Hence
\[
 \lim_{m\to\infty}\operatorname{tr}H_{n,m}
      =\sum_k\min(n,|k|)|g_k|^2
      =\frac{2}{\pi^2}\left(\sum_{k=1}^n\frac1k+
                                      n\sum_{k>n}\frac1{k^2}\right)
      =\frac{2}{\pi^2}\log n+O(1).
\]
The factor two from the ends of the interval multiplies the rank two in \eqref{eq:pl-half}. Hence for \(n\ge1\),
\[
 |c_n|^4\le C n^{-4/\pi^2},\qquad |c_n|=O(n^{-1/\pi^2}).
\]
Taking the maximum over the finitely many starting sites modulo the period and increasing the constant to include \(n=0\) gives \eqref{eq:pl-decay}. This is a row upper bound. We make no assertion of sharpness or of an equivalence between a spectral node and other notions of criticality.

Finally, for every period-invariant Gibbs law,
\[
 \mu(\sigma_v)^2\le
 \mu\left[\left(\frac1n\sum_{j=0}^{n-1}\sigma_{v+jpe_1}\right)^2\right]
      =\frac1n+\frac{2}{n^2}\sum_{j=1}^{n-1}(n-j)c_j\longrightarrow0 .
\]
Every site mean vanishes, so the bulk maximum is zero. \hfill\(\square\)

\section{Computing spontaneous magnetization}\label{sec:compute}

\subsection{The symmetric lift}\label{sub:pl-symmetric}

Let \(H,V\) denote translations by the two original periods. The mixing matching law \(\eta\) has a canonical spin lift \(\widehat\mu\) that gives equal probability to each sign. This lift is Gibbs, since it is the symmetrization of any stationary Gibbs law. For any Gibbs law invariant under \(H^2,V^2\), average its four translates over the two parity classes in each direction. The average projects to \(\eta\), and each summand projects to a law invariant under doubled translations. Mixing makes \(\eta\) extreme among these laws, so each projection is \(\eta\). All doubled-period laws therefore agree on even spin observables. This applies in both spectral cases.

For each site \(i\) of a doubled cell \(D\), put
\[
 c_{i,n}=\int\sigma_i\,(\sigma_i\circ H^n)\,d\widehat\mu,\qquad
 L_i=\lim_{n\to\infty}c_{i,n}^4,\qquad u_i=L_i^{1/8}.
\]
On the gapped domain these limits and their nonnegative roots are uniformly computable by Lemma~\ref{lem:pl-fourth}. At a node all the limits are zero by Lemma~\ref{lem:pl-decay}.

\subsection{Measurable orientation and relative signs}\label{sub:pl-orientation}

On the real space \(L^2(\widehat\mu)\) let \(U\) be composition with \(H\) and \(Q\) the orthogonal projection onto the fixed space of \(U^2\). We claim that
\[
                       \|Q\sigma_i\|_2^2=u_i^2 .
\]
Here it matters that the limit is known only after taking fourth powers. Write \(x=\sigma_i\) and \(a=u_i^2\). Then \(|\langle U^nx,x\rangle|\to a\). Take a weak subsequential limit \(g\) of \(U^{2n}x\). For each fixed \(k\ge0\), stationarity gives \(|\langle g,U^kx\rangle|=a\). Taking \(k\) along the same even subsequence gives \(\|g\|^2=a\). Also \(|\langle U^{2n}x,Ug\rangle|=|\langle U^{2n-1}x,g\rangle|=a\) for \(n\ge1\), so \(|\langle g,Ug\rangle|=a\). Equality in Cauchy--Schwarz gives \(Ug=\pm g\), including the trivial case \(g=0\). For every \(U^2\)-fixed vector \(y\) we have \(\langle g,y\rangle=\langle x,y\rangle\). Thus \(g=Qx\), proving the claim.

Spin reversal commutes with \(Q\), so \(g_i=Q\sigma_i\) is odd. Every even \(U^2\)-fixed function is constant, since it descends to the mixing matching law. A nonzero odd fixed function therefore has constant absolute value, and after normalization is a sign \(f\). Any other odd fixed function multiplied by \(f\) is even and fixed, hence constant. The odd fixed space has dimension at most one. Whenever one \(L_i>0\) it is exactly this line.

Suppose some \(L_i>0\). Every period translation preserves this line and acts on it by a sign. These signs form a character of \(\mathbb Z^2\), trivial on doubled translations. Choosing a common full-measure set for the countably many identities, condition \(\widehat\mu\) on \(f=1\) and \(f=-1\). The two events have equal mass by oddness. As in Section~\ref{sub:pl-point}, invariance under doubled periods makes the events exterior-measurable modulo null sets for each finite volume. The resulting laws \(\mu_+,\mu_-\) are Gibbs, and reversal exchanges them. Each projects to \(\eta\) and selects exactly one lift almost surely. Pinning a spin and choosing the lift with the prescribed sign gives a measurable inverse commuting with doubled translations. Thus each law is mixing along every nonzero doubled direction.

Any doubled-period Gibbs law is dominated by \(2\widehat\mu\), by symmetrization. Its conditional probabilities of \(f=1\) and \(f=-1\) given a matching are invariant under doubled translations and therefore constant. It is a mixture of \(\mu_+\) and \(\mu_-\). The endpoint means satisfy
\[
          x_i=\mu_+(\sigma_i)=\langle\sigma_i,f\rangle,\qquad
          g_i=x_i f,\qquad |x_i|=u_i .
\]
If all \(L_i=0\), the averages \(N^{-1}\sum_{k<N}U^{2k}\sigma_i\) converge in \(L^2(\widehat\mu)\) to zero. Domination and invariance then give zero means for every doubled-period law. We set all \(x_i=0\) in this case. Vanishing of site means alone does not imply uniqueness.

\subsection{Computing the signed cell average}\label{sub:pl-gram}

Averaging over the four cosets restores the original period without changing the doubled-cell mean. By \eqref{eq:support} we maximize over doubled-period laws and take the larger of the two endpoint means. Thus
\begin{equation}\label{eq:pl-gram}
 M=\left|\frac1{|D|}\sum_{i\in D}x_i\right|,\qquad
 M^2=\frac1{|D|^2}\sum_{i,j\in D}G_{ij},\qquad
 G_{ij}=\langle g_i,g_j\rangle=x_ix_j .
\end{equation}
These formulas include the all-zero case. When \(M>0\) the maximizing endpoint is unique among doubled-period laws, so it is preserved by the original period translations. Mixing along a doubled direction implies mixing also along the original direction by considering even and odd iterates separately.

Assume a gap has been certified. To compute the Gram entries, put
\[
 A_{i,N}=\frac1N\sum_{k=0}^{N-1}U^{2k}\sigma_i,\qquad
 E_{i,N}=\|A_{i,N}\|^2-u_i^2=\|A_{i,N}-g_i\|^2 .
\]
The last equality uses \(QA_{i,N}=g_i\). Every inner product of the averages is a finite sum of even correlations. Each spin pair is a product of bond variables along any joining path, hence computable from the finite matching laws of Section~\ref{sub:pl-edges}. The mean ergodic theorem gives \(E_{i,N}\to0\). Orthogonality yields the error certificate
\[
 \big|\langle A_{i,N},A_{j,N}\rangle-G_{ij}\big|
   \le \sqrt{E_{i,N}E_{j,N}}\le E_{i,N}+E_{j,N}.
\]
\noindent\textbf{Stopping rule.} Given \(\varepsilon=2^{-n}\), search over \(N\) and rational precision until \(E_{i,N}<\varepsilon^2/8\) is certified for every \(i\). The strict tests eventually succeed. Each Gram entry then has error below \(\varepsilon^2/4\). Approximate the average of the finite inner products to \(\varepsilon^2/4\) and clip the result to \([0,1]\). Its distance from \(M^2\) is at most \(\varepsilon^2/2\). Taking square roots costs at most \(\varepsilon/\sqrt2\), since \(|\sqrt a-\sqrt b|\le\sqrt{|a-b|}\) for \(a,b\ge0\). Round the root to within \(\varepsilon/4\) to obtain a rational with total error less than \(\varepsilon\). This needs no positive lower bound on \(M\).

\noindent\textbf{A finite sign test.} Among the \(2^{4p^2}\) vectors \(y_i=\pm u_i\), retain those satisfying \(y_iy_j=G_{ij}\) for every pair. If one coordinate is nonzero, its sign determines all the others by these equations. In the zero case every vector agrees. Thus the retained vectors are precisely the realizable ones with these magnitudes. At finite precision discard a candidate only when a pair equality fails by a certified positive amount. Enclose the absolute averages of all survivors by rational intervals of decreasing error. Their hull contains \(M\) from the first stage. Each false candidate is eventually discarded, and the surviving exact candidates all have the same absolute average. The hull eventually has any prescribed positive width. The direct Gram computation avoids this enumeration.

\subsection{Removing the gap promise}\label{sub:pl-search}

\noindent\textbf{Completion of Theorem~\ref{thm:B}.} Run two searches in parallel. First, approximate the four corner determinants until all four are certified nonzero. By Theorem~\ref{thm:E} this succeeds exactly on the gapped domain. Obtain the inverse certificate of Section~\ref{sub:pl-edges} there and start the Gram computation with tolerance \(2^{-n}\). Second, search for a positive rational \(h\) with
\[
                          \frac{P(h)-P(0)}h<2^{-n}.
\]
The pressure is computable by \eqref{eq:tiling}. Convexity and spin reversal place \(M\) between zero and the tested slope. A successful second search certifies zero as an approximation at the requested tolerance, without deciding equality. At a node this search succeeds by Lemma~\ref{lem:pl-decay}. At every other table the first search succeeds. Returning the first available answer proves Theorem~\ref{thm:B}. \hfill\(\square\)

\startpart{II}{Noncomputability in three dimensions}{Simple cubic lattice}

\section{From block fluctuations to a halting deadline}\label{sec:deadline}

Consider the midpoint of each interval in Theorem~\ref{thm:C} at \(\beta=1\). This gives a simple cubic example with rational couplings. Its magnetization exceeds \(0.9\), so the presence of order is already assured. The obstruction concerns the value of the response to a field on every spin.

Recall the notation of Section~\ref{sub:tiling}, now with \(V=p^3\). In this part we also use brackets for spatial averages, so
\[
 X_l=[Y]_l=l^{-3}\sum_{z\in[0,l)^3} Y\circ\tau_z,
\]
where \(\tau_z\) translates by \(z\) cells. In particular \(X_l\) averages \emph{all} \(Vl^3\) microscopic spins. Cubes always mean their integer points.

For computable parameters the pressure is computable at every computable field, by Section~\ref{sub:tiling}. Convexity gives one direction of Theorem~\ref{thm:C} through
\[
 M=\inf_{h\in\mathbb Q,\ h>0}\frac{P(h)-P(0)}h .
\]
For the converse we arrange that a halt at a late stage forces a definite density of large cubes of each sign. Suppose the law of the spins is an invariant equilibrium maximizing the mean. Its mean is \(M\), and the mean square deviation of \(X_l\) from \(M\) tends to zero. With access to \(M\) we can certify a side beyond which the deviation is too small to permit this halt. We obtain a deadline for each computation, with no assignment of digits of \(M\) to individual programs. For an arbitrary ergodic equilibrium we can use the law's own block moments and the two signs in place of the maximizing property.

\subsection{Two estimates on physical blocks}\label{sub:ccold}

Fix a machine on unary inputs \(e=0,1,\ldots\) with halting degree \(\Halt\). A schedule emits \(e\) at rank \(j=2^e(2t+1)\) if this machine first halts on \(e\) at step \(t\), remaining silent at all other ranks. In particular rank zero is silent. Factoring \(j\) and doing one bounded simulation computes this schedule. Suppose that
\[
    B_0=1,\qquad B_{j+1}=b_jB_j,\qquad b_j\ge2
\]
for fixed integer scale factors. Our construction in Sections~\ref{sec:hierarchy}--\ref{sec:degree} will give the following two estimates for every cell-stationary zero-field Gibbs law \(\nu\).

\begin{equation}\label{eq:cold}
 \begin{aligned}
 \nu\{|X_{B_d}|>0.91\}&\ge 1/200000000 &&(d\ge1),\\
 \nu\{X_{B_j}<-1/2\},\quad\nu\{X_{B_j}>1/2\}
             &\ge 2^{-e-42} &&(e\text{ emitted at }j).
 \end{aligned}
\end{equation}
Here \(d\) denotes the depth of the hierarchy, and the lattice dimension remains three. The second line bounds each probability separately. The inequalities will hold for every real \(J\) in one fixed box and every real \(\beta\in[1,2]\), without a computability condition.

\subsection{A deadline from second moments}\label{sub:cdeadline}

For \(\nu\in\mathcal G_0\) let \(F\) be the orthogonal projection of \(Y\) onto the invariant functions in \(L^2(\nu)\). It has a measurable representative invariant almost surely under all cell translations. Cube averaging converges to this projection in \(L^2\). Indeed the orthogonal complement of the invariant space is the closed span of differences \(g-g\circ\tau_a\). Averages of each difference tend to zero by cancellation except on the translated boundary, and the averaging operators are contractions. Since the projection of \(X_l\) is \(F\), we have
\[
 a_l=\nu(X_l^2),\qquad a_\infty=\nu(F^2)=\lim_l a_l,\qquad
                \Delta_l=a_l-a_\infty=\nu\big((X_l-F)^2\big).
\]
For a maximizing law \(F=M\) almost surely. Otherwise, since \(\nu F=M\), conditioning on \(F>M\) gives a Gibbs law of mean strictly above \(M\) by the projection identity.

\begin{lem}[Halting deadline]\label{lem:deadline}
Assume \eqref{eq:cold}. Fix \(e\), put \(\rho=2^{-e-44}\), and let \(\nu\in\mathcal G_0\). An emission of \(e\) at rank \(j\) implies
\[
                  \Delta_{B_j}=a_{B_j}-a_\infty\ge\rho .
\]
If a positive integer side \(l\) satisfies \(\Delta_l<\rho/2\), all emissions of \(e\) must satisfy \(B_j<24l/\rho\). In particular, simulating the schedule through rank \(\lceil 24l/\rho\rceil\) decides whether \(e\) halts.
\end{lem}
\begin{proof}
On the invariant event \(F\ge0\) apply the negative bound in \eqref{eq:cold} to the conditional law. On \(F<0\) use its positive counterpart, omitting null events. In either case \(|X_{B_j}-F|>1/2\) with conditional probability at least \(2^{-e-42}\). This proves the claim by the second-moment identity.

Tiling a cube of side \(b\ge l\) by \(l\)-cubes leaves at most a fraction \(3l/b\) uncovered. Apply Jensen to the averages of \(Y-F\), using invariance of \(F\) and \(|Y-F|\le2\) almost surely, the latter also following from \(L^2\) convergence. Thus
\[
 a_b-a_\infty\le a_l-a_\infty+12l/b .
\]
In particular \(a_{2l}\le a_l\) by exact tiling. If \(b\ge24l/\rho\) then \(\Delta_b\le\Delta_l+\rho/2<\rho\). The strict test at \(l\) also rules out equality at the deadline. Now use \(B_j\ge j+1\).
\end{proof}

\subsection{Certifying a side from the magnetization}\label{sub:variance}

Suppose the table and inverse temperature are computable. We can compute a rational bound \(C\) as in Section~\ref{sub:tiling}.

We give a direct upper bound for the fluctuation in all maximizing laws. If \(t>0\) and \(s(t)=(P(t)-P(0))/t\), the conditional and pressure estimates imply
\[
      \nu\exp(t Vl^3 X_l)\le
             \exp\big(t Vl^3s(t)+18Cl^2\big).
\]
For any maximizer, \(\nu X_l=M\), so
\(\nu((X_l-M)^2)\le 2\nu|X_l-M|=4\nu(X_l-M)_+\).
Using \(e^{u_+}\le1+e^u\), Jensen's inequality and \(s(t)\ge M\), we obtain
\[
 \tfrac14\nu((X_l-M)^2)
       \le s(t)-M+\frac{18Cl^2+\log 2}{tVl^3}.
\]
First decrease \(t\), then increase \(l\). This proves convergence to zero uniformly over all maximizing laws, with a strict upper test computable from \(M\). With \(\rho=2^{-e-44}\) as above, dovetail rational approximation of the bound over positive dyadic \(t\) and sides \(l=2^k\) until it certifies \(\nu((X_l-M)^2)<\rho/2\) uniformly. The search terminates with every name of \(M\).

\subsection{Why a hierarchy is needed}\label{sub:cwhy}

Exact insulation between terminal spins would be a severe requirement of a finite device. In a finite zero-field graph with independently variable couplings, fix two spins and sum over the others. After the factors \(\cosh(\beta J)\) and powers of two are removed, the coefficient of the product of the terminals is a polynomial in the edge variables \(\tanh(\beta J)\). It sums the monomials of edge sets with precisely the two terminals of odd degree. Any simple path between them supplies a monomial. Thus for \(\beta>0\) the coefficient cannot vanish throughout an open box if the terminals communicate.

Our local rules admit many representations of one logical configuration. Uniform averaging over representations conceals the logical data from a bounded number of observations, each invariant under reversal on its own window. These windows can be arbitrarily far apart. This identity will apply to the actual positive weights of small defects. Larger defects and the small corrections that cannot be averaged independently are passed to the next scale. The leading sign survives because a large chamber in each block displays it directly. At selected levels a smaller chamber displays the other sign.

Section~\ref{sec:hierarchy} constructs the local rules and their many representations. Section~\ref{sec:thermal} controls the total weight of changes to these representations. Section~\ref{sec:physical} realizes the first rule by pair interactions and tracks the mean over the physical spins. Sections~\ref{sec:degree} and~\ref{sec:states} then apply the deadline to the pressure derivative and to individual laws.

\section{Hierarchical construction}\label{sec:hierarchy}

\subsection{The scale model}\label{sub:scalemodel}

Distances are in the sup metric. Connectedness uses steps of sup norm one. A rank \(j\) label in \(A_j\) has a sign and additional data. Reversal flips only the sign. Write \(F_j(a;x)\) for a zero-one test of the label at \(x\) and the six face neighbors. A perfect field passes every test. In a finite region allow changes of the labels from a fixed perfect reference and allow a set \(U\) of marked sites there. The connected components \(S\) of \(U\) are called footprints. With \(S^+\) the enlargement by one, the weight is
\begin{equation}\label{eq:cmodel}
 \prod_{x\notin U}F_j(a;x)\ \prod_{S\in\Comp(U)}w_{j,S}(a|_{S^+}).
\end{equation}
All centers outside the region are tested as well. One may keep the summands of a local weight as additional variables. We require
\begin{equation}\label{eq:ccost}
 0\le w_{j,S}\le \exp[-K_j u(S)],\qquad
 u(S)=1+|S|/R,\qquad K_j=2^j K_0 .
\end{equation}
The weights are invariant under simultaneous sign reversal on their arguments and covariant under translation of a footprint and its data. For finite comparisons we only need this covariance for the translates used at that rank. We use the same weights for the two regions compared in Section~\ref{sub:pairsum}. There is no assumption of consistency between constructions for different outer boxes.

\medskip\noindent\textbf{Blocks and lists.}

Put \(t_j=(q_0+j)^B,\ b_j=Wt_j,\ B_0=1,\ B_j=\prod_{i<j}b_i\). At a single step write \(b=b_j\), \(Q_z=bz+[0,b)^3\). Each label carries an address modulo \(b\) in three coordinates. In a perfect field the address is \(x-u\bmod b\) for a constant phase \(u\). We will construct the tests and lists with the following properties.

\begin{itemize}
\tightlist
\item At phase zero a perfect field determines a perfect parent and a list at every parent site. There are \(N_j\) choices of each list. Conversely any such lists and perfect parent generate the field. The contents of \(Q_z\) use just the parent star and lists there. There is a local inverse, including the parent test, with two neighboring layers of blocks available. Generation commutes with overall reversal, using list coordinates relative to the sign. We may fix compatible perfect references for any finite number of levels by lifting a perfect top field with fixed lists.
\item With independent uniform lists, the joint expectation of a product of at most \(D\) functions on child windows of radius \(r\), each even on its own window, is independent of the parent data. This holds on the fixed grid with just the required local parent tests. It follows from a permutation of lists giving a common sign change on each individual window.
\item At rank \(j=2^e(2t+1)\) emit \(e\) if the fixed machine of Section~\ref{sec:deadline} first halts on \(e\) at time \(t\). All other ranks, including zero, are silent. The schedule is computable and emits precisely the halting inputs of this machine, without repetitions. Write \(\alpha_j=2^{-e-10}\) at an emission and \(0\) otherwise. A primary chamber copies the parent sign, missing a fraction at most \(4g/t_j+\alpha_j\) of the block. At an emission a secondary chamber of the opposite sign occupies at least \(2^{-e-11}b^3\) sites. The primary chamber is at least as large.
\end{itemize}

\medskip\noindent\textbf{Order of choices.}

Use joining distance \(Lb\) and padding distance \(Hb\), where
\[
 L=10^5,\quad H=10^{10},\quad C_H=(2H+5)^3,\quad R=100C_H,\quad D=100R .
\]
Put \(s=D(2D+1)+D,\ E=D(2s+1)^3,\ r=10^5(D+1)^3\).
Choose the share parameter \(g\ge19\cdot27D\), atomic side \(W\ge r\) and exponents \(9<A,\ 2A+3<B\) as in Sections~\ref{sub:cspec}--\ref{sub:cself}. We can increase \(q_0\) so \(b_j>\max\{2E,100R\}\), \(q_0\ge256(4g+4E)\) and all fixed local margins hold. At emissions require also
\[
 t_j\ge16(g+1)2^{e+10},\qquad E/b_j^3\le2^{-e-12},\qquad
 3E/b_j\le 2^{-e-13}.
\]
These follow uniformly from \(2^e\le j\).

Choose \(K_0\) last. At every rank write \(K=K_j\), \(M=|A_j|\) and \(\xi=b^3\log M+\log N_j\). Require
\[
 \begin{aligned}
 &K\ge64,\qquad K/8\ge C_H,\qquad R e^{-K/20}\le10K,\qquad
   \log(2M)<K/(4R),\\
 &C_H\xi\le K/32,\qquad 75b^3\log(2M)\le K/(2C_H).
 \end{aligned}
\]
The last inequality pays for the two slots in \eqref{eq:ccode}. We impose it separately from the bound on \(\xi\) used for the records in Section~\ref{sub:coststep}. Include also the rooted counting bound of Section~\ref{sub:gas}. These choices are simultaneous at all ranks. The alphabet size is a fixed multiple of \(b^3\), and the list length is polynomially bounded in \(q_0+j\). Each required counting charge divided by \(2^j\) is therefore bounded, so a single \(K_0\) suffices. The fixed integers may be built into the reduction.

In the rest of this section \(n\) denotes the number of atoms along a block, \(T\) the number of computation steps and \(N\) the number of stations in one equation. These local counts will be replaced by box sizes in Section~\ref{sec:thermal}.

\subsection{Specification and parameters}\label{sub:cspec}

A parent label has to be readable from a block of children. At the same time, even very distant local measurements on those children must reveal nothing about the parent, provided that each measurement is invariant under reversal on its own window. The two requirements are compatible because decoding uses a large collection of separated bits. We give the construction, including the local implementation of the test on those bits.

Fix a deletion budget \(D\ge1\) and a radius \(r\ge1\), in child sites. We also allow up to \(D\) observation windows. Choose integers
\[
 g\ge 19\cdot27D,\qquad H_{\rm s}=g+1,\qquad
 W\ge\max\{r,64(D+1)\},\qquad 9<A,\qquad 2A+3<B .
\]
Here \(H_{\rm s}\) counts shares of a bit. The padding parameter \(H\) is independent of it. At rank \(j\) put
\[
 q=q_0+j,\qquad n=t_j=q^B,\qquad b=Wn,\qquad T=q^A.
\]
The integer \(q_0\) can exceed any prescribed lower bound. Section~\ref{sub:cself} gives the order of the remaining choices.

The alphabet consists of a three-coordinate address modulo \(b\), one sign and a record in a fixed finite set \(\mathcal E_g\) of even fields. Its cardinality is \(2|\mathcal E_g|b^3\). Complementing the sign preserves the even fields. We write \(F_j\) for the translation-invariant test on the center and its six face neighbors. The test uses signs only through differences of their bit values in \(\mathbb F_2\). It requires address increments by the coordinate unit vectors. Thus the address in any perfect field is \(x-u\bmod b\), with a unique phase \(u\bmod b\). After translating to phase zero, each block \(bz+[0,b)^3\) consists of \(n^3\) atoms, cubes of side \(W\). The nonaddress record, including the sign, is constant on each atom.

We shall prove that reading the blocks maps perfect fields of phase zero onto the perfect fields of rank \(j+1\). Above each such field the fiber is exactly the product of one binary list of length \(s_j\) per parent site. A block can be generated from the parent labels and lists on its nearest-neighbor star. With independent uniform lists, the expectation of a product of at most \(D\) separately even functions on radius-\(r\) windows is independent of the parent field. This includes the decoded addresses. The addresses of the child grid are public. Two remote signs multiplied together need not be private, since each factor alone is odd. We shall also need the local versions of these assertions when the regular grid ends at a cut.

\subsection{Chamber geometry and sign variables}\label{sub:cchamber}

Use the machine of Section~\ref{sec:deadline}. If it first halts at step \(t\) on input \(e\), emit \(e\) at rank
\[
                         j=2^e(2t+1).
\]
Rank zero is silent. The factorization of a positive rank gives a unique candidate \((e,t)\). A simulation for \(t\) steps, including a check for an earlier halt, decides whether to emit. This gives precisely the required set without repetitions and with \(j\ge 2^e\). In particular \(e+t\le j\). For the chamber calculation the controller need only return \(2^e\) at an emission and zero otherwise.

In atomic coordinates put \(m=n-g\). At a silent rank the primary chamber is \([0,m)^3\). At an emission put \(L_{\rm c}=\lfloor m/2^{e+10}\rfloor\) and use, respectively, the primary and secondary chambers
\[
 [0,m-L_{\rm c}-g)\times[0,m)^2,\qquad [m-L_{\rm c},m)\times[0,m)^2.
\]
We take \(n\ge16(g+1)\) and, whenever there is an emission, \(n\ge16(g+1)2^{e+10}\). These inequalities hold uniformly for large \(q_0\) since \(2^e\le j\). The primary chamber contains the middle third in each coordinate. At an emission \(L_{\rm c}\ge10(g+1)\), and \(4L_{\rm c}2^{e+10}\ge3n\). Consequently
\[
 \frac{L_{\rm c}m^2}{n^3}\ge 2^{-e-11},\qquad
 0\le 2^{-e-10}-\frac{L_{\rm c}m^2}{n^3}\le\frac{3g+1}{n}.
\]
Indeed \(m/n\ge7/8\), the floor costs at most \(1/n\) in volume fraction, and \(1-(m/n)^3\le3g/n\). At most \(4g/n\) lies outside the chambers, including the internal gap. This error is summable over the ranks and its sum tends to zero with increasing \(q_0\).

Figure~\ref{fig:cchamber} shows the geometry of an emission. Equalities on adjacent atoms make each chamber monochromatic. Its primary sign is the parent sign. We describe the local test forcing the secondary sign to be opposite, and the means of transmitting the differences between adjacent primary signs.

In each positive coordinate direction take the \(g\) layers indexed by \(m,\ldots,n-1\), restricted in both transverse coordinates to the middle third \([n/3,2n/3)\). Require equality of signs across each such rectangle, leaving different layers independent. This bridge starts at the chamber on its inner side and ends at the next primary chamber. In direction one, at an emission, its inner endpoint is in the secondary chamber. At that rank also put a bridge across the \(g\) layers of the internal gap, with the same transverse convention. The rectangles lie in disjoint regions. Each remaining atom outside the chambers has its own independent sign.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[sea] (0,0) rectangle (5.4,2.6);
\filldraw[fill=sea!16,draw=sea] (0,0) rectangle (3.66,2.17);
\filldraw[fill=sea!45,draw=sea] (4.06,0) rectangle (4.96,2.17);
\filldraw[fill=sea!8,draw=sea] (5.4,0) rectangle (7.5,2.17);
\foreach \x in {3.66,4.96}{
  \foreach \a in {0.07,0.15,0.23,0.31}{
    \draw[sea,thick] (\x+\a,.88) -- (\x+\a,1.70);
  }
}
\node[align=center] at (1.83,1.1) {primary chamber\\\(\sigma\)};
\node at (4.51,1.1) {\(-\sigma\)};
\node[align=center] at (6.45,1.1) {next block\\\(\sigma'\)};
\draw[sea] (3.86,1.75) -- (3.86,2.92) -- (2.43,2.92);
\node[anchor=east,font=\footnotesize] at (2.43,2.92) {internal bridge};
\draw[sea] (5.16,1.75) -- (5.16,2.92) -- (5.42,2.92);
\node[anchor=west,font=\footnotesize] at (5.42,2.92) {outgoing bridge};
\draw[sea] (7.96,.05) -- (7.96,2.56);
\node[anchor=west,align=left] at (8.12,1.35) {rank \(j+1\) sign \(\sigma\)\\[2pt] \(b_j^3\) children\\[2pt] \(B_{j+1}^3\) cells};
\end{tikzpicture}
\caption{An emitting block in a central cross-section, with the thin gaps and the secondary chamber enlarged. The stripes illustrate the intermediate sign layers. In the ideal hierarchy a child at rank \(j\) represents \(B_j^3\) cells. Either value of the parent sign produces a negative chamber.}\label{fig:cchamber}
\end{figure}

Represent signs by bits. On a bridge with signs \(s_0,\ldots,s_{H_{\rm s}}\), including the two endpoints, sample
\[
                       d_k=s_{k-1}+s_k,\qquad 1\le k\le H_{\rm s} ,
\]
at \(H_{\rm s}\) distinct transverse positions, each on its designated face. These differences are obtained by adjacent comparisons. For fixed endpoints, the intermediate signs and the \(H_{\rm s}\)-tuples of prescribed sum \(s_0+s_{H_{\rm s}}\) are in bijection by successive addition. Require sum one on the internal bridge by the private parity test of Section~\ref{sub:cshadow}. This forces exactly the desired opposition. On the outer first-axis bridge at an emission add one to the first sampled bit. The adjusted sum now gives the primary-to-primary difference in every direction. The two checkers use a common first-row bank for this difference, as described in Section~\ref{sub:clayout}.

Write \(m_+=m,\ m_-=0\) in the silent case and \(m_+=m-L_{\rm c}-g,\ m_-=L_{\rm c}\) otherwise. Given a parent sign \(\sigma\in\{-1,1\}\), the uniform lift of Section~\ref{sub:cprivacy} has conditional mean child sign, averaged over the block,
\[
                        \sigma\,\frac{(m_+-m_-)m^2}{n^3}.
\]
Every nonchamber sign has zero mean, even with the neighboring lists fixed. In fact each free sign can be selected by a fair bit relative to the primary sign. All the subsequent choices have constant multiplicity for each selection. In a deterministic estimate the entire contribution of nonchamber sites is bounded in absolute value by \(4g/n\).

\subsection{Boolean circuits with separately hidden operands}\label{sub:cshadow}

An ordinary logical wire of value \(v\) has a bank of \(H_{\rm s}\) bits with sum \(v\) in \(\mathbb F_2\). Copying to several consumers copies the individual shares. Each bridge supplies an already shared sign difference. There is no site where the full bank is assembled.

For a NAND gate with input banks \(x,y\) and output bank \(z\), the required equation is
\[
                    1+\sum_k z_k+\sum_{i,l}x_i y_l=0 .
\]
COPY and fixed-value equations have the analogous linear form. Pad each equation with zero terms to exactly \(N=H_{\rm s}^2+H_{\rm s}+1\) summands. A summand is a product of two operands, each a share or a public bit. The internal bridge test uses the \(H_{\rm s}\) measured differences and a constant one, with the same padding.

For an equation with summands \(u_i\), assign one station to each vertex of the complete graph on \(N\) vertices. Put a fresh bit \(w_{il}=w_{li}\), called a shadow, on each undirected edge. At station \(i\) impose
\[
                            \sum_{l\ne i} w_{il}=u_i .
\]
The equation follows by summing the rows. Conversely choose the shadows on the edges off a fixed spanning tree arbitrarily. Successively solving at leaves determines the tree edges, and the last row follows from the equation. Hence there are exactly \(2^{\binom N2+1-N}\) completions of each valid equation. In particular the internal bridge test does not restrict the intermediate signs once the endpoints are opposite.

We record a counting fact used in the privacy proof. If all incident shadows at a proper subset of stations are exposed, every symmetric assignment satisfying just those rows has the same number of completions. Indeed subtract the exposed entries in the remaining rows. The residual right sides have sum zero, because internal exposed edges cancel in pairs and the full equation holds. The remaining graph is complete on, say, \(v\ge1\) vertices. The count is \(2^{\binom v2+1-v}\), also for \(v=1\). Thus the exposed distribution depends on the operands only through the at most two particular entries at each exposed station. Repeated occurrences of an operand use the same entry throughout.

\subsection{A local test for the circuit layout}\label{sub:clayout}

\noindent\textbf{The finite circuit at one rank.}
The machine used below has a fixed, finite cell alphabet and a deterministic next-cell rule on three consecutive cells. Run it on a cyclic tape of length \(4T+1\) for exactly \(T\) ticks. The active interval has marked endpoints. The head returns to the first cell and stays there on halting. Use one fixed NAND and COPY circuit for the local rule, with one copy for each position and tick. The inputs of the first row are either prescribed, free bits of specified data fields, or measured by the sign links. A free bit can have a tautological copy check. The final test requires acceptance at the first position. Every first row determines the entire unshared tableau. A deterministic convention on malformed triples suffices since every subsequent row follows from the specified initialization.

There are seven even input words, one per location of the parent star. Each has four unsigned fields, three addresses and a code in \(\mathcal E_g\). The input also includes the six relative signs, with one bit per direction and sense. Face transfers equate the shares of a neighboring word to its owner's shares and equate the two copies of a sign difference. Receipt of a share creates no choice. For a measured difference its bank supplies the operands of a COPY equation for the initial wire. The ordinary bank of that wire supplies both facing checkers. Thus the distinction between the measured bits and an independently shared wire of the same value is immaterial for soundness but is retained in counting the choices.

\noindent\textbf{Stations and wires.}
Lay out the circuit in atomic units. There is one station for a source share, or one for a row of an equation with its two operands and its incident shadows. Use fixed public padding. The number of ports per station is bounded in terms of \(H_{\rm s}\) and the fixed three-cell rule. In particular a tape bit is used by only three adjacent updates and a central input word is sent to only six neighbors. The quadratic expansion of a NAND increases this bound by a fixed factor. There are at most \(C_0(T+1)^2\) stations and ports for a fixed \(C_0\), because the tableau and its local gates have that bound. All locations are computed by arithmetic on indices, as detailed below.

Give each station \(i\) a strip at a positive row \(y_i\) on the floor \(z=0\), using coordinates relative to a common origin. The first coordinate at port \(k\) is \(i(P+1)+k\) for a fixed port bound \(P\) and \(0\le k\le P\). Repeat the station record along the strip by equality. Give each internal edge an exclusive positive height. From each port rise vertically to that height, move to row zero and join the resulting points along the first axis. A single routing bit is propagated by equality along this path. The vertical columns have distinct first coordinates and positive rows. The horizontal parts of different edges lie at different heights, and the parts in row zero cannot meet any vertical column. Thus the routing bit at an atom refers to at most one edge.

For a transfer in direction \(i\), enumerate the individual bits in both senses by \(l\). Reserve a pair of ports for each \(l\) at
\[
            (x_*+2l+1,l+1,0),\qquad (x_*+2l,l+1,0),
\]
beyond the original columns. For each axis use a dedicated bit to connect these ports to the indicated first-row share stations by the preceding routing. The source columns are distinct since each message and sense selects its own port for this axis. Use a second bit for the path across the face. From the first port run to the positive face in direction \(i\), move there to the transverse coordinates of the second port, cross the face and run to that port in the next block. For the first direction the two portions in one block are separated in the normal coordinate. In the other two directions their transverse first coordinates differ. Different \(l\)'s have disjoint transverse intervals in at least one coordinate. Separate bit fields permit the three directions to cross. Face contact imposes equality, so the same geometry carries messages either way. A bridge pickup uses a straight axial segment from a station to the designated comparison face. For a common axis choose distinct transverse positions by varying the station row for the first axis and the first coordinate for the other two.

The ordinary station array has origin \((\lfloor n/2\rfloor,\lfloor n/2\rfloor,\lfloor n/2\rfloor)\). The internal parity array, used only at an emission, starts at \((\lceil n/3\rceil,\lceil n/3\rceil,\lceil n/3\rceil)\). Choose \(q_0\) so that the spans of these arrays and their internal paths are at most \(n/12\) each. Then both fit in the middle third and they can share a station field and a routing bit by using disjoint levels. Only transfer and pickup paths leave the arrays. In addition to the common station field and routing bit, use three ordinary pickup bits, two transfer bits per axis for the in-cell connections and the face paths, and one internal pickup bit. All unused entries are zero. This defines a fixed finite record \(\mathcal E_g\), independent of the number of stations. The machine's finite transition table affects the port count and the number of strips. The record at a source still stores only a share, and a row always has the size fixed by \(H_{\rm s}\).

\noindent\textbf{Local evaluation.}
Number a tableau wire by time, position and a fixed bit or gate index. Number the equations and their rows by the corresponding product indices. Put the different kinds of source and message in consecutive intervals. The inverse operations are interval tests, quotient and remainder. Within a template the operand of a gate is read from a finite table. Between templates one adds a fixed offset to the position modulo \(4T+1\), or changes the time by one. To number a route one can reserve a height for a specified endpoint and port, leaving unused heights in the array. At a given address the first coordinate gives the only possible column, and the height gives the only possible horizontal route. Each candidate is checked by its two endpoint formulas and interval tests. Transfer and pickup paths are located by their transverse indices. At initialization the lane and bit position give one input bit or a public constant. Thus no test needs a search through the tableau.

All these conditions are site and face conditions. Within an atom, compare the nonaddress records by equality. Across a positive face, check the specified contacts of the two atoms at every pair of adjacent sites there. If a site sees only some positive faces of its atom, one may existentially supply records for the missing faces in the atomic test. This is a finite test, with the three actual neighbor records imposed simultaneously at the positive corner. In a perfect block it is therefore equivalent to the atomic conditions. In particular the checker can be evaluated on a seven-site star. The construction uses unary and separate face relations for copying, parity rows with their operands at one station, and adjacent sign comparisons.

\medskip\noindent\textbf{One local lookup.}
For example, order the stations of each NAND equation by listing the \(H_{\rm s}^2\) products in row-major order, then the \(H_{\rm s}\) output shares, then the constant one. Use zero-based station numbers and one-based share numbers. The following operations describe the check on a station strip. In the first line \(X\) is the first atomic coordinate relative to the array origin, and \(P\) is the fixed port bound.
\begin{quote}\small
\(\displaystyle (i,k)\gets\operatorname{divmod}(X,P+1)\).
Check row \(y_i\), height zero and the range of \(i\). Decode its interval and product indices to get the station type, gate and row \(r'\).\\
For \(0\le r'<H_{\rm s}^2\), set
\((a,c)\gets\operatorname{divmod}(r',H_{\rm s})\).
Use the gate template to identify input banks \(x,y\). Require operands \(x_{a+1},y_{c+1}\) at the two input ports, by equality to the incident routes. For an output or constant row use \((z_{r'-H_{\rm s}^2+1},1)\) or \((1,1)\), respectively.\\
In an initialization equation specifying program bit \(k'\), the public bit is the indexed digit of the supplied text number \(p_{\rm txt}\), zero beyond its encoding. Insert this bit into the shared-wire equation with zero padding.\\
Check the sum of the incident shadow bits modulo two against the operand product, the copies along the strip and all contacts at this site.
\end{quote}
Thus row \(r'=H_{\rm s}+2\) of a NAND checks the term \(x_2y_3\). All reads in this description concern local records or public arithmetic. Even a wire from another block is checked at its endpoint, with equality propagated down the route. No station reads a remote bank directly.

\subsection{The self-reference and its resource bound}\label{sub:cself}

A circularity would arise if the list of gates for rank \(j+1\) were part of the program at rank \(j\). We adapt the self-simulation and variable-scale methods of \cite[Sections~2 and~5]{DRS}. Here the number of lifts and the weights after summing them also matter. The apparatus has two distinct descriptions. A fixed transition rule is unrolled to make the finite circuit at each rank. The program run by that rule is a finite arithmetic expression which recognizes the local geometry of such a circuit, including its initialization. It has access to its own text as an input.

\noindent\textbf{The recognition problem.}
Fix \(g,W,A,B\) and an integer \(d\ge W+B+|\mathcal E_g|+1\). For parameter \(v\ge1\) use \(dv\) bits per input field. Both \(Wv^B\) and \(|\mathcal E_g|\) are at most \(2^{dv}\), by \(W\le2^W\) and \(v\le2^v\). The public inputs are a text number \(p_{\rm txt}\), the initial parameter \(q_0\), the current parameter \(v\), and the denominator information computed by the emission controller at \(v-q_0\). The other inputs are the seven unsigned words and six relative sign bits. The following test uses \(p_{\rm txt}\) as a variable.

\begin{enumerate}
\tightlist
\item Require all seven words to be in range at side \(Wv^B\) and check the six modular address increments. Put the central sign bit equal to zero and recover the other signs relatively.
\item Divide the address by \(W\) to obtain the atomic coordinates and use the remainders for the face tests. Check equality inside atoms and the chamber, station, copying and comparison tests of Sections~\ref{sub:cchamber}--\ref{sub:clayout} for the apparatus of parameter \(v\). Its circuit has \(v^A\) ticks. Its chamber rule uses the current emission.
\item In checking a site of that apparatus which specifies the initialization of its own computation, use the public parameters \(q_0,v+1\), a fresh emission controller initialized at \(v+1-q_0\), and the bit of \(p_{\rm txt}\) at the required position. The other initial inputs are supplied by the banks and comparisons. Only the role and local constraint of the current station are checked.
\end{enumerate}

In particular the last step uses no result of the computation being initialized. The checker inside a block with parameter \(q\) is run on \(v=q+1\). Its accept bit will certify the parent star, including the correct initialization rules for that parent's apparatus.

\noindent\textbf{A single finite script.}
Use expressions in unsigned integers with constants zero and one, addition, truncated subtraction, multiplication, quotient, remainder and indexed bit access. Boolean tests use zero and nonzero. With division by zero assigned quotient zero and remainder the numerator, all operations are total. Equalities, comparisons, fixed powers, finite tables, and selection between expressions are expressible. Signed geometric comparisons can equivalently be performed after moving negative terms to the opposite side. The finite ranges of station contents and the missing-face witnesses are fixed before the expression is chosen.

To see that the expression length is bounded independently of \(v\), first fix the transition table and its finite gate template. The station type is an interval test, and each of the gate, time, cell and row indices takes a fixed number of quotients and remainders. The lookup above then uses only a fixed number of table entries. A candidate route is identified by a column or height, and a face bit by its transverse slot. Test each candidate by its endpoint formulas. There are a bounded number of such candidates per field, regardless of the route lengths. A digit of \(2^{(v+1)^2}\) in the initialization is tested by equality of its index with \((v+1)^2\). Expand the finite choices of gate template, face type and missing-face witnesses into Boolean cases. This gives a fixed finite expression, without a loop over the time, the stations or the digits of its own text. In particular an instruction to read a digit of \(p_{\rm txt}\) has fixed length before the value of \(p_{\rm txt}\) is chosen.

Choose such an expression \(P\) and encode it in postfix order over a fixed finite instruction alphabet. Start the interpreter with the text number of \(P\) in a read-only input register and also in the instruction cursor. Its evaluation is precisely the test above with \(p_{\rm txt}\) equal to that number. This is the only self-reference. In particular the transition rule, its finite table of local NAND gates, and the number of input and work lanes are independent of the expression and of \(q_0\).

\noindent\textbf{Space and time.}
Let \(s\) be the number of leaves of \(P\), and take \(q_0\) large enough that \(ds\le q_0\) and the text number is at most \(q_0\). A subexpression with \(u\) leaves on inputs below \(2^{dv}\) has value below \(2^{dvu}\). For addition and multiplication this follows from the product of the two input bounds, each at least two. The other operations satisfy the same inequality. A stack of radix \(2^{v^2}\) therefore holds each value in one digit, with at most \(s\le v\) digits in use. A binary lane of \(v^3+2\) positions suffices for the stack with room for a carry.

For completeness, the interpreter uses a sweeping head on parallel binary lanes, low digits first. A forward pass can copy, shift by one, add or subtract with carry or borrow, and test for zero. A right shift uses the next digit. The return pass brings the finite state to the starting end. Multiplication by successive shifts and additions, binary long division, and extraction of a digit by shifting each use \(O(w)\) passes on \(w\)-bit lanes. For indexed access a position at least \(w\) gives zero. One can also stop shifting as soon as the shifted argument is zero. Stack operations use multiplication or division by the radix. The cursor dispatches over a fixed instruction table. The number of passes for a fixed expression is consequently \(O_P(w)\). The emission controller takes \(O(v+1)\) further passes. It removes factors of two from the rank, loads the unary input, and simulates the indicated number of steps, keeping the preceding halt bit. The two sides of the simulated tape are stacks with a bit lane per tape symbol. Each step uses a bounded number of shifts and finite-control updates. The bound \(e+t\le v-q_0\) controls their occupied lengths.

The sweeping motion is a three-cell rule. The current cell writes its new digit, and the arriving head is determined from the neighbor moving toward it. A forward step from the left reads only the left and current digits, and a return step reads no digit beyond its own site. At marked ends the head reverses or stays halted. Hence for \(v=q+1\), \(w=v^3+2\le10q^3\), the total number of ticks is at most \(C_Pq^6\) for a constant including the fixed emission machine. Taking \(q_0\) larger gives \(C_Pq^6<q^A\), with enough room on the cyclic tape to mark the active interval. The arrays of Section~\ref{sub:clayout} have linear spans \(O((q^A+1)^2)\), bounded by \(q^B/12\) for large \(q_0\). All these enlargements are made after the expression is fixed. Only the numerical inputs and the size of the unrolled circuit change.

\subsection{Canonical bounded-hole decoding}\label{sub:cmajority}

There are two distinct uses of repair. The following majority rule recovers a field when the deletion locations are unknown, as in decoding from a partially damaged realization. Compare the treatment of islands of errors in \cite[Section~9]{DRS}. For the weighted sum in Section~\ref{sub:coststep}, the marks are known. There the smaller task of identifying the correct records off the \(s\)-balls suffices. Imposing success of an extra decoding test on all fillings could change their multiplicities.

We give the local correction rule before counting lifts. Delete an arbitrary set of sites with at most \(D\) deletions in each cube of a preliminary tiling by \(W\)-cubes. Suppose the undeleted data obey the surviving site and nearest-neighbor tests. When a missing star removes checks centered at a neighbor as well, charge those affected sites to the deletion budget first. The correction map has no deletion set as an input.

In a cube with at most \(d'\) deletions, call a coordinate plane clean if it contains no deletion. The union of the clean planes is connected for face steps when \(d'<W\). Planes of different directions intersect and each direction has a clean plane. At most \((d')^3\) points are outside this union, because all three coordinate indices of such a point are contaminated. In neighboring cubes with at most \(d'\) deletions each and \(2d'<W\), choose a transverse index clean on both sides. This supplies adjacent points in the two unions across the face.

Apply this argument first to the preliminary cubes and the values \(x-\operatorname{address}(x)\bmod b\). They are constant on all the clean planes, with a common value \(u\) by propagation across faces. Realign the atoms to \(u\). An aligned atom meets at most eight preliminary cubes, hence contains at most \(8D\) deletions. Its clean planes have a common phase, equal to \(u\) because
\[
                       (8D)^3+8D^3<W^3 .
\]
On these planes the nonaddress records now agree throughout the atom. Each site test is witnessed there, and each face test is witnessed at adjacent surviving points as above with \(d'=8D\). Witnesses for different directions may be combined since the contacts of Section~\ref{sub:clayout} separate by direction once the central record is fixed. Thus the resulting ideal records pass all tests.

For the actual decoder put \(R_*=32D+4\). First take the strict majority phase on the radius-\(R_*\) sup-ball. Then take the strict majority nonaddress record in the intersection of that ball with the aligned atom of its center. Return failure if either majority is absent. The ball has side at most \(W\) and meets at most eight preliminary cubes, contributing at most \(8D^3\) incorrect phase votes. The intersection contains at least \((R_*+1)^3>2(8D)^3\) sites, so the second vote recovers the ideal record. This proves uniqueness of the decoded output even if erased entries are filled arbitrarily. The rule, including failure, commutes with reversal. A site at distance greater than \(8D\) from all deletions already agrees with the output. Indeed it can reach a clean plane within its aligned atom along a coordinate segment of length at most \(8D\), with every step intact. Propagate the phase back along this segment and then the record.

Only the cubes used in these comparisons need be controlled. In a regular region one performs the construction on each connected family of preliminary cubes and retains aligned atoms whose preliminary cubes and required neighbors are available. The offsets in different regions can be kept separately. The majority rule itself requires only radius \(R_*\), independent of the eventual apparatus size.

\noindent\textbf{Summing changes.}
Given an ideal field and a proposed set of edits, one needs to check the decoder only within \(R_*\) of the edits, reading the two fields within \(2R_*\). Include the range of all affected local tests and the prescribed footprint and clock data. For disjoint inspection regions the summations factor, conditional on the ideal field. Simultaneously reversing ideal and altered signs in an inspection region gives a bijection of its alternatives preserving each even weight. Thus the sum is even as a function of the inspected ideal data. Fixed exterior signs, if present, must be retained among its arguments. This explains the order of parameter choices. First bound the deleted sites and the inspection radius of a connected collection of edits, then choose \(r\) to contain each such inspection region and \(D\) also to cover their number. Only then choose \(g,W\) and the computation parameters. For the application of Section~\ref{sub:scalemodel}, even the enlarged individual inspection radii are at most quadratic in the deletion budget \(D\). A connected union uses at most \(D\) such balls, so the cubic allowance there suffices.

\subsection{Lifting and privacy for separately even observations}\label{sub:cprivacy}

\noindent\textbf{Projection and inverse.}
Read a parent sign from the primary chamber and its four unsigned fields by summing the central input shares modulo two at their source stations. Contact imposes equality of every transmitted share, so each checker uses the actual adjacent words. The bridge parity and the measured sign equations give exactly the adjacent primary differences. Summing the shadow equations and reading the deterministic tableau now gives acceptance of the actual parent star. In particular the words are in range, by Section~\ref{sub:cself}.

Conversely, take an admissible parent field and the aligned child grid. Use the following independent binary list at each parent site.
\begin{enumerate}
\tightlist
\item Choose one bit relative to the primary sign for each free atom and each independent intermediate rectangle, including those of the outgoing bridges.
\item For each ordinary wire owned here choose its \(H_{\rm s}-1\) shares other than the distinguished first one. This includes the wires of the computation and owned initial wires. Incoming copies of other words and of the negative-direction sign inputs are borrowed from their owners.
\item For each equation choose the non-tree shadows. Include the internal parity equation exactly at emitting ranks.
\end{enumerate}
Let \(c_j,u_j,h_j\) count respectively these free signs, owned ordinary wires and equations, including any padding in the fixed templates. The list length and multiplicity are
\[
       s_j=c_j+g u_j+\bigl(\tbinom N2+1-N\bigr)h_j,\qquad N_j=2^{s_j}.
\]
Generate the chamber signs and measurements, compute the unshared tableau, complete the banks by their sums, and solve the tree rows at every equation. All checks hold since the parent star is legal. Every copy and every inactive field is forced. The lists are read back from the same block, using one representative of each free sign, share or edge. Hence generation and reading are inverse. Incoming bits depend only on the supplying neighbor and, for a shared sign difference, its two endpoints. The whole block is a function of the labels and lists in one parent star.

This yields an exact bijection with the product of list spaces in infinite volume. For any legal parent periodic with cubic period \(l\), restricting to periodic lists gives exactly \(N_j^{l^3}\) lifts of period \(bl\) on the fixed grid. The periodic assertion is conditional on such a parent. The construction of an infinite reference in Section~\ref{sub:ctower} uses no periodicity.

\noindent\textbf{Privacy.}
The target is invariance under reversal on each window separately, on one fixed grid. For instance, the product of signs inside two distant primary chambers is globally even but reads the product of the parent signs. Each single factor is odd on its own window, so the privacy claim does not apply.

Fix the windows and the grid phase. In atomic coordinates a radius-\(r\) window lies in a three-by-three-by-three cube since \(r\le W\). Let \(X\) be the union of these atomic cubes, so \(|X|\le27D\). Include all their even records and the sign differences on adjacent pairs within each cube. These data determine every separately even observation because each cube is face-connected. We compare the joint laws under two choices of admissible parent data.

Count a queried entry of an ordinary bank or a queried neighboring sign difference as one operand. A station row, including all incident shadows, costs at most two operands by Section~\ref{sub:cshadow}. Charge a shadow on a route to an endpoint row, exposing the complete row if needed. A source costs at most one operand. At each atom the main station and routing bit together cost at most four operands. The three pickup and six transfer entries cost at most nine. The internal parity array has at most two queried rows per atom, one from a station and one from a route, each with at most one nonconstant measured input. Add its pickup and the three positive neighbor differences. The total cost is at most
\[
                           (4+9+3+3)|X|\le19\cdot27D\le g.
\]
In any equation fewer than \(N\) rows are queried, and in any ordinary bank fewer than \(H_{\rm s}\) entries are queried. In this accounting a copied entry can always be traced to its owner, irrespective of the distance to the observation.

To see the joint law of the sign operands, contract each primary chamber and its secondary to a vertex, recording the known offset on the secondary. Contract each intermediate rectangle to a vertex and make each remaining atom a vertex. Chamber vertices are fixed by the parents. All other vertices have independent uniform signs. Each sign operand gives an edge joining vertices of adjacent atoms, up to a public offset. For an atom with block index \(z\) and slot \(a\in[0,n)^3\) define a vector height by
\[
                   h_i=(g+1)z_i+\max(0,a_i+1-m).
\]
This is constant on each contracted vertex. Along an edge every coordinate changes by at most one, including at a block boundary. Different chamber vertices differ by at least \(g+1\) in some coordinate. Thus a graph of at most \(g\) queried edges cannot connect two distinct chamber vertices. To change the fixed signs, complement the free signs in a component by the same amount as its one fixed sign, using zero in components without a fixed sign. This permutation preserves all queried differences and also the measured bridge bits used in the queries.

For each ordinary wire preserve its queried shares and adjust one unqueried share to correct its total when the unshared value changes. This is a bijection of the sharing fibers, applied just once at each owner. With the queried operands fixed, retain the queried shadow rows. The counting fact of Section~\ref{sub:cshadow} gives equally many completions on either side and hence a bijection on the remaining shadows, independently for each equation. These successive maps give a bijection of full lists, including all deterministic copies and unused choices. On each window all even data agree and the signs differ by at most a common reversal. Consequently the expectations of the products agree for arbitrary separately even real functions, with coincident, overlapping or arbitrarily distant windows. Neither independence of the observations nor independence of the logical wire values was used.

\subsection{Free boundaries and a constant-width parent collar}\label{sub:ccollar}

Fix the phase and let \(I\subset\mathbb Z^3\) be any finite set of parent blocks. Put \(\rho(x)=\dist_\infty(x,I^c)\) and \(I_k=\{x\in I:\rho(x)\ge k\}\). Thus \(I_k\) consists of the blocks whose closed radius-\((k-1)\) neighborhood lies in \(I\). Impose the atomic tests with all actual contacts in \(I\). At a missing contact allow a witness to the local test. Such witnesses impose a condition of existence and are never counted. Keep any prescribed exterior data as additional arguments if the boundary is weighted.

For parent labels \(\xi\) on \(I_2\), let \(\mathcal F_I(\xi)\) be the set of these fillings whose central readouts on \(I_2\) give \(\xi\). Layer one remains raw. Its strings may be out of range. Every checker on \(I_2\) has all its incident messages present and checks the ranges of the actual input strings. In particular a checker in layer two receives the actual layer-one strings. No arbitrary default word is substituted into a test.

At \(x\in I_3\) the checkers on the whole star of \(x\) have these complete inputs. Projection gives the parent test at \(x\), and generation from the extracted labels and lists on that star gives back the entire block at \(x\). To see the local assertion, trace the central inputs of the checker at \(x\) to their sources at \(x\) and the neighboring checkers. Their agreement uses the intervening contacts. The measurements use the endpoint signs and the signs on the bridge of the owner. All the other banks and shadows at \(x\) are determined by the local unshared history and the extracted list. Thus two layers of surrounding blocks suffice.

Consequently \(\mathcal F_I(\xi)\) is empty if a required parent test fails on \(I_3\). Otherwise it can be summed by keeping the first two layers raw, extracting the lists on layer two, and generating \(I_3\) from the labels and lists on \(I_2\). Test the actual raw constraints and the remaining contacts with the generated blocks. If a list on layer two is explicitly summed, equate it to the representatives in the raw block, giving multiplicity one. This procedure is invertible by extraction. No extension of the boundary data across the cut has been assumed.

Here is the precise count. For any \(\xi,\xi'\) passing the tests on \(I_3\) and agreeing on \(I_2\setminus I_5\), let \(\mathcal C_I(\xi')\) denote the subfamily of \(\mathcal F_I(\xi')\) having zero lists on \(I_5\). There is a bijection
\[
     \mathcal F_I(\xi)\ \simeq\
       \bigl(\{0,1\}^{s_j}\bigr)^{I_5}\times\mathcal C_I(\xi').
\]
Extract the lists on \(I_5\), replace them by zero, change the parent data to \(\xi'\), and regenerate \(I_3\). Layers one and two were kept raw, and layer three depends only on unchanged inputs through layer four. Thus the old contacts across the raw cut persist. Every other generated contact follows from the common sources and the new parent tests. The inverse reinstates the saved lists and the old labels and regenerates again. In particular a weight \(w\) depending only on the raw data through layer three satisfies
\[
       \sum_{f\in\mathcal F_I(\xi)} w(f)
          =2^{s_j|I_5|}\sum_{f\in\mathcal C_I(\xi')}w(f).
\]
The assertion includes arbitrary shapes, holes and thin regions with \(I_5=\varnothing\).

For nonconstant weights in the bulk retain the independent lists as variables. A factor on children in a set of generated blocks uses lists in its one-block enlargement, so disjoint enlargements have independent sums conditional on the parents. A factor crossing a cut requires the corresponding raw collar. If changes are allowed, index the regular part first by its canonical correction as in Section~\ref{sub:cmajority} and retain every inspection stencil reaching the uncontrolled part. The free-cut identity is a statement about multiplicity before any arbitrary reweighting of the bulk.

\subsection{Existence and local use of the construction}\label{sub:ctower}

In fact one may prescribe the binary lists in advance at every block of every rank. We explain how to realize such a tower with phase zero throughout. The generator has a local property on arbitrary inputs. If the parent star at \(z\) passes, the child tests centered in its block pass, and the readout there recovers the input label and list. To apply this statement at the edge of a tested region, define the generator on all inputs by the same formulas, evaluating the deterministic history even on rejection and completing shadow trees even when the last row may fail. The copies at a common face agree because they use the same sources. Only the accepting equation in the center under consideration needs to follow from the parent test there.

At a distant top rank put the address \(x+(1,1,1)\bmod b\) at \(x\) and set every other bit to zero. The tests centered on \(\{-1,0\}^3\) pass. These low addressed sites are in the primary chamber away from all apparatus and transfer tracks. Apply the generator downward using the prescribed lists. After \(l\) steps all tests centered in \([-l-1,l]^3\) pass, by induction. Indeed integer division by the next side \(b\ge2\) takes the next enlarged interval into the preceding one. The generated levels all have phase zero. Letting the top rank tend to infinity and taking a diagonal subsequence on the countably many sites and levels gives a compatible perfect tower. Each star test, generation equality and readout passes to the limit since it uses finitely many coordinates.

The privacy proof is also finite. It uses the parent tests for the checkers read by the windows, the associated source blocks and unrestricted lists at the needed owners. These conditions suffice on a regular patch even when the parent words have no legal global extension. In a free-cut sum it suffices that the lists consulted are among the free lists of Section~\ref{sub:ccollar}. The phases of different regular components are retained separately when the cut prevents propagation between them.

\section{Thermal stability and the comparison of weights}\label{sec:thermal}

A wall can change the grid phase throughout a very large enclosed region. We change coordinates so that a regular block in that region is represented by an ordinary grid cube. The change of coordinates is determined by local records on the walls, with pairwise compatibility conditions. This makes the cost depend on a thickening of each wall and leaves its enclosed volume available for the ordinary summation.

\subsection{The phase near a defect}\label{sub:cframes}

All distances are in the sup metric. We use
\[
 L=10^5,\quad H=10^5 L,\quad a=Lb,\quad s_{\rm w}=a-2b,\quad
 C_H=(2H+5)^3,\quad R\ge100 C_H,\quad b\ge100R .
\]
A parent \(z\) has child cube \(Q_z=bz+[0,b)^3\). A child record includes an address \(q(x)\in(\mathbb Z/b\mathbb Z)^3\). Write \(f(x)=x-q(x)\bmod b\) for the phase. All translations of records preserve their contents.

Extend the finite box by its prescribed perfect exterior of phase zero. Let the finite active set be the union of its maximal sup-connected unit components \(S\), called footprints. The phase is constant on face edges with both endpoints inactive. The factors of Section~\ref{sub:scalemodel} have supremum at most \(\exp[-K w(S)]\) after summing any alternatives on a given footprint, where
\[
                             w(S)=1+|S|/R .
\]
Join active sites at distance at most \(a\), and write \(S_\gamma\) for a resulting cluster, \(w_\gamma\) for its summed footprint costs. A small cluster has \(w_\gamma<100\). It contains fewer than 100 footprints and fewer than \(100R\) sites. All other clusters are large. Within one cluster the active sites need only be connected by steps of length at most \(a\). A single footprint, by contrast, has diameter at most its cardinality minus one.

\subsection{Phase differences and the pairwise chart}\label{sub:cwall}

\noindent\textbf{Wall data.}
Record the oriented differences \(f(y)-f(x)\) on the six face edges at each active site. For one cluster keep the differences on its incident edges and set the rest to zero. The circulation around every elementary square vanishes. Indeed all its active corners, if any, belong to a single footprint, and the discarded edges of that square already had zero difference. Interchanging coordinate steps and cancelling immediate reversals reduces every finite loop to elementary squares. We obtain by integration a unique primitive modulo \(b\) vanishing in the unbounded exterior. The sum of the primitives is \(f\). A primitive is constant across each face edge missing its support, and vanishes outside the rectangular hull of that support, since there a coordinate ray goes to infinity without meeting it.

The same construction applies to individual footprints. Thus the primitive of a small cluster can be nonzero only in the union of the rectangular hulls of its footprints, within \(100R\) of the active sites. We retain genuine addresses even at active sites. If the chart is used with missing phases, one canonical convention on a component lacking phases is to copy the phase at the positive first-axis neighbor of its lexicographically largest vertex. That neighbor is inactive by maximality and unit connectivity. The choice commutes with translations and adding a common phase.

For an abstract cluster record require the jump on a doubly recorded edge to have the two opposite orientations, and require the zero-extended differences to admit the exterior-zero primitive just described. Equivalently check the elementary squares and integrate. With the support finite this uses only its recorded jumps. Choose integer representatives \(u_\gamma\) of the primitive, coordinatewise in \([0,b)\). Representatives in \([-b/2,b/2)\) work as well. The argument uses a common convention taking zero to zero and \(\|u_\gamma\|_\infty\le b\). A sum of displacements below is always an integer sum, without a further reduction modulo \(b\).

Translate \(S_\gamma\), its jumps and its primitive by \(-t_\gamma\), where
\[
                t_\gamma=\sum_{\eta\ne\gamma}u_\eta(S_\gamma).
\]
The summands are constant on \(S_\gamma\). Indeed two points of a step of length at most \(a\) can be joined by coordinate paths through a common point within \(s_{\rm w}\) of each endpoint, since \(a\le2s_{\rm w}\). Each path stays in the radius-\(s_{\rm w}\) box of its endpoint and misses all other supports. The same argument works for any family separated by distances greater than \(s_{\rm w}\). Small clusters contribute zero to the sum by their hull bound.

Denote the translated data by hats. An intrinsic family consists of individual \(a\)-connected cluster records satisfying, for every \(\gamma\ne\eta\),
\begin{equation}\label{eq:cpairs}
\begin{aligned}
 \dist(\widehat S_\gamma,\widehat S_\eta)&>s_{\rm w},\\
 \dist\bigl(\widehat S_\gamma+\widehat u_\eta(\widehat S_\gamma),
             \widehat S_\eta+\widehat u_\gamma(\widehat S_\eta)\bigr)&>a .
\end{aligned}
\end{equation}
The first test makes the two evaluations in the second well defined. Rejection requires distance at most \(a+2b\). For two small clusters that pass the first test the mutual evaluations are zero, so their compatibility is just separation by more than \(a\).

\noindent\textbf{Control of displacement.}
Here is a bound uniform in the number of enclosing walls. Start in either coordinate system with supports \(S_i\) separated by more than \(s_{\rm w}\). Write \(v_i\) for the signed primitive used for passage to the other system, \(-u_i\) in the forward direction or \(+\widehat u_i\) in the reverse. Put
\[
              d(x)=\sum_i v_i(x),\qquad d_i=\sum_{k\ne i}v_k(S_i).
\]
On \(S_i\), \(d_i=d(x)-v_i(x)\). A rectangle of diameter at most \(s_{\rm w}\) meets at most one support. Thus \(d\) changes by at most \(2b\) on it. Subdividing a coordinatewise interpolation into \(m\) such rectangles gives
\[
             \|d(x)-d(y)\|_\infty\le2bm
                \quad\text{if }\|x-y\|_\infty\le ms_{\rm w} .
\]
This holds also for a sum over any subset of the supports.

If \(p,q'\) are within \(b\) of \(d(x),d(y)\), respectively, and \(x+p,y+q'\) are at distance at most \(r'\le3s_{\rm w}/2\), then
\[
                          \|x-y\|_\infty\le r'+6b .
\]
Indeed put \(m=\lceil\|x-y\|_\infty/s_{\rm w}\rceil\). The right side of the triangle estimate is \(r'+2b+2bm\). For \(m\ge3\) this is at most \((m-1)s_{\rm w}\), a contradiction. The same reasoning applies if a support point \(y\in S_i\) lies in the rectangle from \(x\) to \(x+p-d_i\). Then
\(\|x-y\|_\infty\le\|p-d_i\|_\infty\le2b+2bm\), whence \(\|x-y\|_\infty\le6b\). Consequently if \(x\) is farther than \(6b\) from \(S_i\), then
\[
                             v_i(x+p-d_i)=v_i(x).
\]
Indeed a change of \(v_i\) would force the intervening rectangle to meet \(S_i\).

\noindent\textbf{Exactness of the chart.}
For \(x\in S_i,y\in S_k\), \(i\ne k\), the preceding bound shows that a distance at most \(a\) after the full shifts \(d_i,d_k\) is possible only if the original distance is at most \(2s_{\rm w}\). The same implication for the shifts \(v_k(x),v_i(y)\) follows from the bound \(b\) on each. At original distance at most \(2s_{\rm w}\), the two radius-\(s_{\rm w}\) boxes intersect, and every third primitive has the same value at \(x\) and \(y\). Thus
\[
                    d_i-d_k=v_k(x)-v_i(y)
\]
whenever either proximity test can hold. The full-shift and mutual-shift tests agree for any cutoff at most \(a\).

For the forward passage the physical separation exceeds \(a\), hence the translated separation exceeds \(s_{\rm w}\). Moreover all mutual primitive evaluations are preserved, by the \(6b\) estimate applied to \(x\in S_k\) with \(p=d_k\). This shows that the inverse shift is
\[
                      t_\gamma=\sum_{\eta\ne\gamma}
                                  \widehat u_\eta(\widehat S_\gamma).
\]
Applying the mutual-shift criterion to the inverse gives the second test in \eqref{eq:cpairs}. Conversely \eqref{eq:cpairs} ensures that the inverse placements are separated by more than \(a\). The same preservation of evaluations recovers the original intrinsic data on translating forward. Summing the relocated primitives modulo \(b\) restores the unique phase, including the jumps incident to the active sites. This proves bijectivity without a choice of nesting order.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[sea,line width=4pt] (0.1,.25) rectangle (5.1,3.75);
\draw[sea!45,line width=4pt] (1.18,.85) rectangle (4.16,2.32);
\node[anchor=north west,text=sea] at (.20,3.68) {\(\gamma\)};
\node[anchor=north west,text=sea] at (1.26,2.25) {\(\eta\)};
\node at (2.65,2.97) {shift \(u\)};
\node at (2.72,1.48) {shift \(u+v\)};
\draw[->,sea] (4.2,1.5) -- (5.97,1.5);
\node[align=center,anchor=south,text=sea,font=\footnotesize] at (5.55,1.58) {cut};
\fill[sea!25] (6,.46) rectangle (6.72,3.56);
\fill[sea!13] (6.72,.46) rectangle (7.44,3.56);
\fill[sea!7] (7.44,.46) rectangle (8.16,3.56);
\draw[sea] (6,.46) rectangle (8.16,3.56);
\draw[sea] (6.72,.46) -- (6.72,3.56);
\draw[sea] (7.44,.46) -- (7.44,3.56);
\foreach \xx/\txt in {6/30,6.72/32,7.44/34,8.16/36}{
  \node[anchor=south,font=\footnotesize] at (\xx,3.57) {\(\txt\)};
}
\foreach \yy/\xx/\txt in {3.04/6.35/free labels,2.37/7.05/read labels,1.68/7.34/raw lists,.97/7.82/stored lists}{
 \fill[sea] (\xx,\yy) circle (1.45pt);
 \draw[sea] (\xx,\yy) -- (8.54,\yy);
 \node[anchor=west] at (8.56,\yy) {\txt};
}
\draw[sea,thick] (6,.31) -- (7.44,.31);
\node[font=\footnotesize,anchor=north west] at (5.88,.29) {No parent tests through \(P_{34}\)};
\end{tikzpicture}
\caption{A section through nested walls and a magnified outer contact of the inner wall. In the left panel the displayed displacements are integer vectors. In the right panel the ticks indicate boundaries of \(P_t\) in block units. Labels are free through \(P_{32}\). Contact labels are read on \(P_{34}\setminus P_{32}\), lists come from the raw blocks through \(P_{34}\), and the next ring stores lists separately. The much wider merging pad is omitted.}\label{fig:cwall}
\end{figure}

For the nested configuration of Figure~\ref{fig:cwall}, suppose the outer primitive is \(u\) on the inner wall and its interior, and the inner primitive is \(v\) in the inner cavity. The shifts of the outer and inner supports are \(0\) and \(u\), respectively. A clean site \(x\) of the inner cavity moves to \(x-u-v\), even if a coordinate of \(u+v\) exceeds \(b-1\). Only the address \(x-u-v\bmod b\) uses reduction modulo \(b\). In particular replacing the sum by a representative could shift the block index by a whole period.

\subsection{Canonical clean cube embedding}\label{sub:cembed}

Use only the large clusters in the maps
\[
   F(x)=x-\sum_{\gamma\ {\rm large}}u_\gamma(x),\qquad
   G(y)=y+\sum_{\gamma\ {\rm large}}\widehat u_\gamma(y).
\]
For each large cluster define
\[
 \begin{aligned}
   C_\gamma&=\{x:\dist(x,S_\gamma)\le10b\},\\
   P_\gamma&=\{y:\dist(y+\widehat u_\gamma(y),\widehat S_\gamma)\le10b\}.
 \end{aligned}
\]
Let \(U\) be the complement of the \(C_\gamma\) and \(V\) the complement of the \(P_\gamma\). The maps \(F:U\longrightarrow V\) and \(G:V\longrightarrow U\) are inverse bijections. The distinction between the two excisions matters near a wall. A missing physical site is filled by a raw slot. It carries no second freely chosen label on the regular grid. Extra readings of an already stored site are constrained to agree.

Indeed the shift of any large support is unchanged on dropping the small primitives. At \(x\in U\) the \(6b\) estimate for the large family shows that \(\widehat u_\gamma(F(x))=u_\gamma(x)\) for every large \(\gamma\). Hence \(G(F(x))=x\). A point \(y\in V\) has distance greater than \(9b\) from each intrinsic large support, so the same argument gives the inverse identity. To check the domains, if \(F(x)\in P_\gamma\) then \(F(x)\) is within \(11b\) of \(\widehat S_\gamma\). The displacement estimate with \(r'=11b\) puts \(x\) within \(17b\) of \(S_\gamma\). Every other large primitive is constant there at its value on \(S_\gamma\), so
\[
                   F(x)+\widehat u_\gamma(F(x))=x-t_\gamma .
\]
This would put \(x\) in \(C_\gamma\). Conversely if \(G(y)\in C_\gamma\), then \(y\) is within \(16b\) of the intrinsic support. Now \(G(y)-t_\gamma=y+\widehat u_\gamma(y)\), again a contradiction.

On any set of diameter at most \(4b\) farther than \(11b\) from the large supports, the corresponding map is a common translation, by constancy of each primitive on the intervening rectangles. In particular every intrinsic \(Q_z\) satisfying this clearance embeds as an entire translated cube. Distinct such cubes have disjoint images and neighboring ones share a translation. This includes enclosed components.

A small cluster and each of its footprint hulls lie in the region of common translation by that cluster's shift. In detail, each point within \(b\) of its support has all large primitives fixed at their values on the support. This applies on both sides of the change of coordinates and covers every possible nonzero value of the small primitive. Hence those primitives also agree at corresponding points. Cancellation of the large primitives yields the address identity
\begin{equation}\label{eq:caddress}
          q(G(y))=y-\sum_{\eta\ {\rm small}}\widehat u_\eta(y)
                       \pmod b,\qquad y\in V.
\end{equation}
Thus a clock error in the retained region lies in a small footprint hull.

A useful diameter estimate includes the short linked families in Section~\ref{sub:gas}. Project each footprint \(S\) onto any coordinate axis and extend its interval to the right by \(a\). This costs at most \(a+|S|\) unit intervals. When the union of the sites is \(a\)-connected, these extended intervals cover every cut between the least and greatest projected sites. Indeed some step of length at most \(a\) crosses each cut. The span is at most
\[
                         \sum_S (a+|S|)\le a\sum_S w(S).
\]
This gives diameter at most \(100a\) for a small cluster and for a family of total cost below 100 linked by small-small exclusions.

\subsection{Exact patch replacement and support cost}\label{sub:cslots}

For each intrinsic large cluster write \(T_\gamma(h)\) for the parents \(z\) whose cube \(Q_z\) is within \(hb\) of \(\widehat S_\gamma\). The support used for merging is \(T_\gamma=T_\gamma(H)\). It is sup-connected. The parents above an individual active site form a rectangular box of radius \(H\) about its parent, and the boxes for a step of length at most \(a\) intersect. Merge intersecting and sup-adjacent supports. Write \(T\) for one resulting component and \(P(T)=\bigcup_{z\in T}Q_z\).

\noindent\textbf{The two kinds of slots.}
Keep the ordinary intrinsic records on \(V\), including those in \(P(T)\cap V\). Store the physical collar records on \(C_\gamma\) in a separate set of slots indexed by \(x'=x-t_\gamma\). These indices are within \(10b\) of the intrinsic support. They need not coincide with \(P_\gamma\). A block cut for the hierarchy can retain, in the same physical frame, the records indexed by
\[
       x'=y+\widehat u_\gamma(y),\qquad
                  y\in\bigcup_{z\in T_\gamma(34)} Q_z .
\]
The extra indices are within \(36b\) of the support, since a block has diameter less than \(b\). If a record is requested twice the entries must coincide. Unused slots may be fixed canonically or summed with total weight one. The physical windows of distinct large clusters are disjoint, even though their much larger supports \(T_\gamma\) can overlap.

Keep all jump records and apply \eqref{eq:cpairs} to the large clusters in a component. A large-large conflict would put the two supports in one component. Keep also the pair tests against the ordinary small clusters. A rejected small cluster has a point within \(a+2b\) of the large support and diameter at most \(100a\), so all its sites lie in \(P(T)\). A compatible small object retains its entire footprint and its original cutoff, even if it straddles the edge of \(P(T)\).

In the physical window of one wall, all other large shifts are constant and no small primitive meets it. The correct address at \(x'\) in that frame is \(x'-\widehat u_\gamma(x')\bmod b\). Verify the recorded jumps against the corresponding addresses. For a retained neighbor the physical index is \(x'=y+\widehat u_\gamma(y)\), as in Section~\ref{sub:cembed}. Use these indices for every original star touching the collar and for the factors on its active footprints, including their actual neighboring labels. A rigid star is required exactly when its physical center is inactive. Outside the affected region the ordinary stars and footprint factors apply unchanged by the common translation. Equivalently omit the affected stars and supply their required values in the local sum. This convention never divides by a possibly zero star. In the subsequent passage to parent records only the inner cut omits parent stars. No star is inserted merely because its center belongs to \(T_\gamma\), which could cover the inner cut of another wall.

To invert the construction, place the retained records by \(G\), the collar records by \(x'+t_\gamma\), and the supports by the inverse of \eqref{eq:cpairs}. These fill disjoint physical regions and exhaust the child sites. Equation~\eqref{eq:caddress} and the moving-frame address test agree on every contact. The pair tests recover the original clustering, and the jump integrals recover the phases uniquely. Reading the two sets of records back is inverse to this placement. Thus summing the changed tests and records gives an exact nonnegative local replacement for the star and footprint model of Section~\ref{sub:scalemodel}. When passing to parent variables one retains the additional contacts and lists of Section~\ref{sub:ccollar}. The interaction left by summing the small objects is treated separately in Section~\ref{sub:gas}.

\medskip\noindent\textbf{Cost with a fixed support.}

Put \(p=|T|\) and \(W_T=\sum_{\gamma}w_\gamma\), summing over the large clusters forming \(T\). We prove
\begin{equation}\label{eq:csize}
 \begin{aligned}
 p &\le C_H\sum_{S}(1+|S|/b)\le C_H W_T,\\
 W_T&\ge\max\{100,p/C_H\}\ge 50(1+p/R).
 \end{aligned}
\end{equation}
Here \(S\) runs through the unit footprints in these clusters. In a footprint with at least \(b\) sites take a maximal set of points at mutual distances greater than \(2(b-1)\). The radius-\((b-1)\) balls in the footprint are disjoint and each contains at least \(b\) sites. Indeed by unit connectivity the intersection with a growing ball gains at least one site at each step until it fills the footprint. The chosen centers therefore number at most \(|S|/b\) and cover the footprint at radius \(2b\). For a smaller footprint one center suffices. A radius-\((H+2)b\) ball meets at most \((2H+5)^3\) parent blocks, giving the first line. The second follows from the cutoff and \(R\ge100C_H\). This argument also bounds the support of a connected family of small objects using its total cost, with the cutoff applied to the family when appropriate.

For the child alphabet \(\mathcal A\) of size \(M\ge b\), the number of descriptions consisting of compatible cluster jump records and the two slots of child labels on prescribed \(T\) is bounded by
\begin{equation}\label{eq:ccode}
                       \exp\{75 b^3p\log(2M)\}.
\end{equation}
To count them, mark the occupied sites among the \(b^3p\) possible indices. At each occupied site store six directed jumps, at most \(b^{18}\) choices, and a pointer of length at most \(a\) toward a root along a spanning tree of the cluster. Fix the trees by a deterministic tie rule and let the root point to itself. The pointers record the split into clusters even when intrinsic supports are slightly closer than \(a\). Unit connectivity recovers the footprint partition. The pointer count is at most \((2a+1)^3\le(2M)^{54}\), since \(2Lb+1\le(2M)^{18}\). An occupancy bit and the two labels per index give the claimed exponent. The locations of the physical slots are determined by the jumps and supports. No index for an enclosing wall or depth of nesting is needed.

For this two-slot count put \(M_0=75b^3\log(2M)\). Section~\ref{sub:scalemodel} gives \(M_0\le K/(2C_H)\), so \(M_0p\le KW_T/2\) by \eqref{eq:csize}. With the residual data fixed, the remaining tests cost at most one apart from the footprint penalties. Taking the least \(W_T\) among the presentations, we obtain the auxiliary bound
\begin{equation}\label{eq:cwt}
           \exp(-K W_T+M_0p)\le e^{-K W_T/2}
           \le \exp[-25K(1+p/R)].
\end{equation}
An empty set of presentations contributes zero. The iteration below counts the actual records of each species in Section~\ref{sub:coststep}, then sums over species at a root in Section~\ref{sub:gas}. It does not charge the two slots a second time. Symmetric reversal of the odd labels, including all inspected boundary arguments, preserves the clocks and permutes the alternatives. The resulting rule is even whenever the input factors are even.

\subsection{Finite boxes without a shift of the boundary}\label{sub:ccontain}

Fix an axis-aligned rectangular box of child sites, possibly an inset of the physical volume. Containment of all supports in it is equivalent in the two charts. Indeed all primitives vanish outside by the hull property. Suppose a point \(x\in S_i\) is shifted to \(y=x+d_i\) outside the box. The displacement estimate of Section~\ref{sub:cwall} with \(r'=0\), \(p=d_i\) and \(q'=0=d(y)\) gives \(\|x-y\|_\infty\le6b\). Every other primitive is constant between \(x\) and \(y\), so \(d_i=0\), a contradiction. The inverse argument is identical. Both maps using just the large family fix the exterior, and any cluster meeting the \(20b\) boundary strip has zero shift, by joining a point of it directly to the exterior.

One may therefore take the whole box with fixed exterior labels, testing every affected exterior star on the actual reconstructed neighbors. If physical slots reach the exterior, those entries are prescribed and cost no multiplicity. In particular a wall within \(36b\) of the exterior has zero shift by the same argument, since \(36b<s_{\rm w}\). For a box made of whole parent blocks, the parent supports may also be clipped to the box. Each rectangular neighborhood contributing to a support contains its central parent inside the box. Coordinatewise projection onto the box preserves membership in such a neighborhood and does not increase a step. Thus clipping preserves connectivity and catches each possible conflict. All free slot indices are still covered and the estimates \eqref{eq:csize}--\eqref{eq:cwt} apply with the clipped sizes. The resulting boundary weights can depend on position. The nested finite-volume comparisons of Section~\ref{sub:pairsum} keep the prescribed exterior and the common grid origin fixed.

\subsection{Weights for changes of grid and local records}\label{sub:coststep}

We describe one step of the comparison. For counting purposes take a rectangular parent region \(T\), and write \(bT=\bigcup_{z\in T}Q_z\). We shall first work with all placements in this region. The smaller regions where reconstruction is required, and the precise two inequalities, are specified in Section~\ref{sub:pairsum}.

\medskip\noindent\textbf{The grid at a defect.}

Join footprints at distance at most \(Lb\). A connected group has mass \(m=\sum_S u(S)\) and is small if \(m<100\), large otherwise. The phase \(x-\operatorname{address}(x)\bmod b\) has jumps only on edges incident to a mark. Record the oriented jumps separately for each group. Each record integrates to a phase with zero exterior, since all contributions to an elementary square come from one group if any. Use coordinate representatives in \([0,b)\). The other groups' contributions are constant on a group. Subtract their sum from its position. An embedded group of marks and jumps in these intrinsic coordinates is a \emph{species} \(\gamma\). Write \(\Gamma_\gamma\) for its marked set and \(u_\gamma(x)\) for its own displacement.

Sections~\ref{sub:cwall}--\ref{sub:ccontain} give a bijection with sets of distinct species obeying pairwise compatibility, including when the phase regions nest. We use the full pair test of that part. Compatible supports are at distance greater than \((L-2)b\), and incompatibility requires distance at most \((L+2)b\). For small species the primitive vanishes off the \(D\)-neighborhood of the marks, and two small species conflict exactly at distance at most \(Lb\). Indeed a small group has fewer than \(D\) marks, and the primitive of each connected footprint is zero outside its coordinate box. The sum of the other displacements is fixed by the family. It is never a free translation in the count.

For a species with \(\Gamma_\gamma\subset bT\) put
\[
 P_t(\gamma)=\{z\in T:\dist(Q_z,\Gamma_\gamma)\le tb\},\qquad
 T_\gamma=P_H(\gamma).
\]
The set \(T_\gamma\) is a pad for merging. In recording an actual change, allow at most one child label per site of \(bT_\gamma\) and one list per site of \(T_\gamma\), with unused positions fixed. Thus there are at most \(\exp(\xi|T_\gamma|)\) records. An admitted record receives the product of the old footprint weights, read with their true collars in the species frame. We require the addresses on stored child sites \(y\) to be \(y-u_\gamma(y)\bmod b\) and impose all unmarked child tests whose stars meet the stored sites. The following rules specify the entries used for these tests.

\medskip\noindent\textbf{Small changes.}

Off the cuts of large species, Section~\ref{sub:cembed} transports the regular grid by a translation locally. In this grid keep the actual child labels in the radius-\(s\) balls about the marks of a small species. Use the generated labels elsewhere. There is a direct reason this includes every actual possibility. The phase has already returned to zero outside the \(D\)-balls. In each aligned atom there are at most \(D\) nearby marks, all in one species if present. Avoid their \(D\)-balls by planes with clean indices in the three directions. Each direction has at most \(D(2D+1)\) excluded indices. The union of clean planes is connected and carries one nonaddress record, by equality along edges of the atom. The site tests hold there. On a shared face choose a transverse index clean for both atoms and use the surviving contacts. This witnesses all face tests, which separate by direction given the central record, as in Section~\ref{sec:hierarchy}. A point farther than \(s\) from all marks can reach a clean plane in its atom within \(D(2D+1)\) steps without entering a \(D\)-ball. It already has the ideal record. This proof applies on any portion of the regular grid with the required neighboring atoms available.

Conversely, even after arbitrary admitted changes in the \(s\)-balls, the ideal record in each such atom is uniquely readable given the marked set. There remains a point outside all these balls since \(W>D(2s+1)\). Thus the upper comparison can include every change without restricting to a special choice of repair. In the lower comparison the altered field and marks recover the original ideal records. This distinction allows the tests in the sum over changes to be entirely local.

Average the sum over these records against uniform lists for the reference perfect parent. Call the answer \(z_\gamma\). Set it to zero if the \(36b\)-neighborhood of the marks fails to lie in \(bT\). All species used in the actual repairs have this margin. The same average is obtained with any parent passing the required local tests. To see this, group intersecting balls of radius \(s+2\) about the marks. Each footprint with its collar lies in a single group, and each inspection of a changed site, including a star centered just outside, reads only this enlarged region. Conditional on the ideal field the sum factors over these groups. Reversing all ideal and altered signs in one group permutes its alternatives and preserves all its factors. Consequently each group contributes one even function, supported in a ball of radius at most \(2D(s+2)\le r\). There are at most \(D\) groups. Section~\ref{sub:cprivacy} gives the asserted equality of averages. Compatible small species have disjoint sets of list coordinates in these tests. This independence is conditional on the parent. The observations within one species can be dependent. We have
\begin{equation}\label{eq:csmall}
 0\le z_\gamma\le\exp(-Km_\gamma+\xi |T_\gamma|).
\end{equation}

\medskip\noindent\textbf{Large changes and the two contact layers.}

For a large species write \(P_t=P_t(\gamma)\). Keep raw child labels on the following set in its own exterior frame,
\[
 \{y:\dist(y,\Gamma_\gamma)\le10b\}
 \ \cup\ \{x+u_\gamma(x):x\in bP_{34}\}.
\]
These sites lie within \(36b\) of the support. We can omit large placements whose full pads would extend outside \(T\), since none occurs in a retained presentation in Section~\ref{sub:pairsum}. The first set covers the irregular part of the coordinate change. At its outer contacts the change is already a translation locally. In particular an exterior entry needed for a test touching the raw set is generated at \(y-u_\gamma(y)\) in the regular grid. For a block in the contact layers the raw reading at grid point \(x\) uses the stored entry at \(x+u_\gamma(x)\), which can belong to another block of storage.

Omit precisely the parent tests centered on \(P_{34}\). On \(P_{34}\setminus P_{32}\) read the parent labels and lists from the raw blocks and require the parent labels to agree with these projections. Store the actual lists on \(P_{36}\setminus P_{34}\) separately. To generate outside \(P_{34}\), use the lists from these two rings and the ordinary lists beyond \(P_{36}\). The list supplied to this generation rule on \(P_{32}\) may be any fixed filler. The raw child entries there remain in the local sum, with all their required child tests and footprint factors.

To check the contacts, consider an exterior child entry read by a test touching the raw set. It is at most two child steps from the raw set. In the regular grid its block lies in \(P_{35}\setminus P_{34}\), so its parent star lies in \(P_{36}\setminus P_{32}\). Indeed the grid change is a translation at this contact, and two child steps cross at most one block boundary in each coordinate. A retained parent test also has center outside \(P_{34}\) and cannot read \(P_{32}\). Thus no decoding in the damaged core is needed.

Conversely the grid outside the union of the \(P_{30}(\gamma)\) over large species is locally regular after the small repairs. Even the first block beyond \(P_{32}\) has two undamaged layers towards the wall, so Section~\ref{sub:ccollar} supplies the local inverse throughout the inner contact ring. All parent tests outside the union of the \(P_{34}(\gamma)\) hold in the projection of an actual field. These tests suffice for all generated stars away from the raw contacts. At the contacts we impose the child tests directly. Figure~\ref{fig:cwall} shows the cuts. The full pad \(P_H\) merges supports, and parent tests in the pad outside all \(P_{34}\)'s are still required.

Extract \(N_j^{|T|}\) and use normalized lists everywhere. The ordinary list variables on \emph{all} of \(P_{36}\) are unused, including those on the two rings where the actual lists have other sources. The parent labels on \(P_{32}\) are also free to vary. Divide the sum over raw records by
\[
 d_\gamma=|A_{j+1}|^{|P_{32}|}N_j^{|P_{36}|}.
\]
Once the factor \(N_j^{|T|}\) is put back, the product of the two hidden multiplicities with the denominator is exactly
\[
   \frac{\displaystyle
    \prod_{z\in P_{32}} |A_{j+1}|
    \prod_{z\in P_{36}} N_j}
    {d_\gamma}=1 .
\]
The ignored list variables in this cancellation differ from the actual lists stored in the outer ring. The latter are read back from the generated blocks and the contact labels from the raw blocks. The resulting local function \(v_\gamma\) of the parent labels satisfies
\begin{equation}\label{eq:craw}
 0\le v_\gamma\le\exp(-Km_\gamma+\xi |T_\gamma|).
\end{equation}
It is even by reversing all actual and generated signs and the visible parent signs together. Reversal acts on used entries only, leaving fixed fillers fixed. The inner cuts of compatible large species are disjoint, and no compatible small repair uses their lists. No parent tests on the rest of a pad are included in \(v_\gamma\), since the pad can cover another cut.

\medskip\noindent\textbf{Size of a pad.}

The pad is connected, also when intersected with the rectangular region \(T\). Each individual mark gives a clipped box of parent blocks and marks within \(Lb\) have intersecting boxes. Moreover
\begin{equation}\label{eq:cpad}
                         |T_\gamma|\le C_H m_\gamma .
\end{equation}
For each footprint \(S\) take a maximal subset of points at mutual distances greater than \(2(b-1)\). The disjoint radius-\((b-1)\) balls about them each contain at least \(\min(b,|S|)\) sites of \(S\) by connectedness. Thus the number of selected points is at most \(1+|S|/b\). Enlarging from the resulting cover of \(S\) to \(P_H\) costs at most \((2H+5)^3\) parent blocks per point. Summing and using \(b\ge R\) proves \eqref{eq:cpad}.

\subsection{The residual gas and its positive expansion}\label{sub:gas}

Fix the large species and the regular parent. After averaging, the remaining small species form a scalar hard-core gas. Its partition sum depends on which large species are present. Even a small uncompensated error per site in this dependence could dominate all the weights at a later rank. We keep an exact expansion indexed by finite sets of distinct species.

For the connected coefficients and weighted summability compare Koteck\'y and Preiss \cite[Section~2, equations (2)--(4)]{KP}. We give the finite-subset argument here because the sign of the remaining factors is essential. The positive expansion below charges short exclusions to existing large components and carries selected long terms to the next rank.

\medskip\noindent\textbf{Counting at a root.}

Call a parent site \(z\) a root of \(\gamma\) if \(z\in T_\gamma\). There is a polynomial \(A(b)\), for fixed \(H,L\), such that at most \(A(b)^n\) species with \(n\) marked sites have a given root. Indeed the start lies within \((H+1)b\) of \(bz\). A doubled tree walk uses \(2(n-1)\) steps of size at most \(Lb\), and at most six oriented increments in \((\mathbb Z/b)^3\) per site specify the jumps. The footprint decomposition is forced by the marks. Require \(R\log(2A(b))\le K/16\) in choosing \(K_0\).

Write \(p_\gamma\) for an upper bound on the activity or its sup norm. Even taking \(p_\gamma=\exp(-Km_\gamma+Km_\gamma/16)\), which by \eqref{eq:csmall}--\eqref{eq:cpad} allows doubling, we have
\[
 \sum_{\gamma:z\in T_\gamma} p_\gamma e^{3Km_\gamma/4}\le e^{-K/8}.
\]
Indeed \(n\le Rm_\gamma,\ m_\gamma\ge1\), so each summand is at most \((2A(b))^{-n}e^{-K/8}\). These estimates apply also to full, unclipped pads.

\medskip\noindent\textbf{The scalar logarithm.}

Let \(\mathcal A\) be any finite list without duplicates of small species. For \(D'\subseteq\mathcal A\) put
\[
 Z(D')=\sum_{\substack{U\subseteq D'\\ U\ \mathrm{compatible}}}
                   \prod_{\gamma\in U} z_\gamma,\qquad \mathcal L(D')=\log Z(D').
\]
The empty family contributes one. Write \(\mathcal A(\mathcal C)\) for the species compatible with every large species in \(\mathcal C\), and \(I_X(\mathcal C)=\mathbf1_{\{X\subseteq\mathcal A(\mathcal C)\}}\). Möbius inversion on subsets gives
\begin{equation}\label{eq:cmobius}
 \begin{aligned}
 a_X&=\sum_{D'\subseteq X}(-1)^{|X\setminus D'|}\mathcal L(D'),\\
 \log Z(\mathcal A(\mathcal C))&=\sum_{X\subseteq\mathcal A}a_X I_X(\mathcal C).
 \end{aligned}
\end{equation}
These are coefficients of the logarithm evaluated at the given activities. For instance \(a_{\{\gamma\}}=\log(1+z_\gamma)\). The empty coefficient vanishes. A disconnected incompatibility graph on \(X\) gives \(a_X=0\), by factorization of \(Z\) across a separation and cancellation in the alternating sum. For connected \(X\) put \(m_X=\sum_{\gamma\in X}m_\gamma,\ T_X=\bigcup_{\gamma\in X}T_\gamma\). Incompatible species have intersecting pads, so \(T_X\) is connected and \(|T_X|\le C_H m_X\).

For every parent site \(z\) we claim
\begin{equation}\label{eq:croot}
                  \sum_{X:z\in T_X}|a_X|e^{K m_X/2}\le e^{-K/8}.
\end{equation}
Here and below we omit zero coefficients when referring to connected supports. On functions of \(D'\subseteq\mathcal A\) take the basis \(e_X(D')=\mathbf1_{\{X\subseteq D'\}}\) and norm
\[
 \left\|\sum_X c_X e_X\right\|=\sum_X |c_X|e^{K m_X/2}.
\]
It is submultiplicative since \(e_X e_Y=e_{X\cup Y}\). Deleting species from the argument erases all coefficients touching them. The usual power series give \(\|\exp f\|\le e^{\|f\|}\) and \(\|\log(1+f)\|\le2\|f\|\) for the latter when \(\|f\|\le1/2\).

Induct on list size to bound the norm of \(\mathcal L(D')-\mathcal L(D'\setminus\{i\})\) by \(b_i'=z_i e^{3Km_i/4}\) for every \(i\) in the list. Write \(U=D'\setminus\{i\}\), and let \(N_i\) be the other species incompatible with \(i\). Separating configurations containing \(i\) gives the exact difference
\[
        \log\left(1+z_i e_{\{i\}}\exp\big(\mathcal L(U\setminus N_i)-\mathcal L(U)\big)\right).
\]
By the induction hypothesis on the shorter list, the norm of the exponent is at most \(\sum_{k\in N_i}b_k'\). This is bounded by \(|T_i|e^{-K/8}\le Km_i/8\), by summing at sites of \(T_i\). Thus the norm of the term added to one is at most \(b_i'e^{-Km_i/8}\le b_i'/2\), and \(b_i'\le1\) by the rooted estimate. The logarithm bound proves the induction, starting from the empty list. Its left side counts exactly the absolute weighted coefficients containing \(i\). Summing over \(i\) rooted at \(z\) proves \eqref{eq:croot}.

The same result holds on the entire lattice for any fixed activities satisfying the bounds, also with the original activities doubled. Each coefficient uses only its own finite set in \eqref{eq:cmobius}. Any finite subsum of \eqref{eq:croot} is covered by the argument on the union of these sets. This proves absolute local summability. For a connected \(X\) the marked sites have span at most \(Lb m_X\) in every coordinate. In fact inside footprints one uses at most \(\sum |S|\) unit steps and the joining steps between footprints cost at most \(Lb\) each, including the incompatibility links. Consequently
\[
 \operatorname{diam}T_X\le [L+2(H+1)]m_X,\qquad
 \sum_{X:z\in T_X}|a_X|(1+\operatorname{diam}T_X)
 \le [1+L+2(H+1)]e^{-K/8}.
\]

\medskip\noindent\textbf{A positive expansion.}

Call \(X\) short for \(m_X<100\) and long otherwise. Extract the scalar with logarithm
\[
 \lambda(\mathcal A)=
       \sum_{X\ \mathrm{short}}a_X-\sum_{X\ \mathrm{long}}|a_X|
 \qquad (X\subseteq\mathcal A).
\]
For the short terms the remaining factor is \(\exp(-\sum_{X\ \mathrm{short},\,I_X=0}a_X)\). Group the large species by touching or overlapping pads, with transitive closure. Each excluded short term is charged to just one such group. Indeed its span is at most \(100Lb\), and each excluding large species has marks within \((L+2)b\) of its marks. All these large pads intersect one another. By \eqref{eq:croot} the factor charged to a group is at most \(\exp(e^{-K/8}\sum_{\gamma\ \mathrm{in\ group}}|T_\gamma|)\).

For each long term use
\begin{equation}\label{eq:clong}
 e^{a_X I_X}=e^{-|a_X|}(1+v_X),\qquad
 v_X=e^{|a_X|+a_X I_X}-1,\qquad 0\le v_X\le 3|a_X| .
\end{equation}
Indeed \(0\le |a_X|+a_X I_X\le2|a_X|\) and \eqref{eq:croot} gives \(|a_X|\le1/6\). Expand the finite product of the factors \(1+v_X\) over all selections of long sets. Each selected \(X\) supplies a support \(T_X\). Its value is determined by the large species with pads meeting that support, using \(I_X=0\) in \eqref{eq:clong} in case of exclusion. Selected sets are auxiliary indices. They may overlap each other and the large species.

Form the connected components \(S'\) of the union of the large and selected pads, including connections at distance one. Within each component multiply the large weights, their short factors and the selected factors, checking all large pair rules. Multiply also by
\[
 \prod_{z\in S'\setminus\bigcup_{\gamma\ \mathrm{large\ in}\ S'}P_{34}(\gamma)}
                      F_{j+1}(a';z)
\]
for the parent labels \(a'\). The tests at all other uncut sites are the exterior product in \eqref{eq:cmodel}. Every interaction needed to determine the weight occurs within one component. Sum over the presentations of \(S'\) to give \(w_{j+1,S'}\). It depends only on \((S')^+\) and is even.

If \(s'=|S'|\) and \(m_*\) is the summed mass of the large and selected objects, then
\[
 m_*\ge100,\qquad s'\le C_Hm_*,\qquad m_*\ge50(1+s'/R).
\]
Take out \(\exp(-Km_*/4)\) from each presentation. The residual upper bounds at a root sum to at most \(4e^{-K/8}\le e^{-K/20}\). For the large objects this follows from the rooted estimate with the short charge included, since \(e^{-K/8}|T_\gamma|\le Km_\gamma/8\). For selected sets use \eqref{eq:croot}--\eqref{eq:clong}. Now ignore the constraints on the remaining summation except that an index is used at most once and meets \(S'\). The product of one plus each residual bound is at most \(\exp(s'e^{-K/20})\). It follows that
\[
 \|w_{j+1,S'}\|_\infty\le
 \exp[-12K(1+s'/R)+s'e^{-K/20}]\le e^{-2K(1+s'/R)} .
\]
This proves the required doubling in \eqref{eq:ccost}.

\medskip\noindent\textbf{Exact cancellation before boundary restrictions.}
Fix the parent labels, a compatible large family \(\mathcal C\) and one finite list \(\mathcal A\). Suppress the parent tests and large weights, which are common to the following identity. Combining \eqref{eq:cmobius} with \eqref{eq:clong} gives
\begin{equation}\label{eq:crestore}
 Z(\mathcal A(\mathcal C)) =
 e^{\lambda(\mathcal A)}
 \exp\!\left(-\!\sum_{\substack{X\ {\rm short}\\ I_X(\mathcal C)=0}}a_X\right)
 \prod_{X\ {\rm long}}(1+v_X).
\end{equation}
For a short \(X\), the scalar contributes \(a_X\) to the logarithm and exclusion cancels it. For a long \(X\), the combination \(-|a_X|+\log(1+v_X)\) leaves \(a_X I_X\). Every summand after expanding the product is nonnegative.

To reconstruct, resolve each component into its positive summands. Conditional on the large family, sample a compatible small family \(U\subseteq\mathcal A(\mathcal C)\), independently of the auxiliary long selection, with probability
\[
             \frac{\prod_{\gamma\in U} z_\gamma}{Z(\mathcal A(\mathcal C))}.
\]
Resolve the small records with the normalized positive weights of \eqref{eq:csmall}, using the actual parent. The local parent tests hold off the large cuts. Disjoint list coordinates permit uniform sampling of all remaining lists. Resolve the raw records in \eqref{eq:craw} in the same way. Zero terms need no conditional distribution. At fixed labels and large family the test of the reconstructed child is independent of the long selection. Summing over \emph{all} long selections with the two prefactors in \eqref{eq:crestore} now pays for the denominator of the small-family probability. With restricted selections we will only use this identity after specifying the direction of comparison.

\subsection{Comparison of two finite sums}\label{sub:pairsum}

The argument needs two finite sums with a common leading factor. We specify the geometry, the scalar and the effect on arbitrary nonnegative tests. We never have to compare the entropies of hard constraints with unrelated prescribed exteriors.

\medskip\noindent\textbf{Regions for a fixed depth.}

Fix \(d\ge1\). Take \(N\) large and set \(L'=N+2Hd,\ n=L' B_d\). For \(0\le i\le d\) write
\[
 f_i=B_d/B_i,\qquad
 \Pi_i(k)=[Hk f_i,(L'-Hk) f_i)^3,\qquad T_i=\Pi_i(i).
\]
Then \(T_0\) has side \(n\), \(T_d\) has side \(N\), and \(b_i\Pi_{i+1}(k)=\Pi_i(k)\) in the block notation of Section~\ref{sub:scalemodel}. Use the two effective regions
\[
 X_i^+=\Pi_i(6d-3i),\qquad X_i^-=\Pi_i(6d+3i).
\]
They agree at rank zero, with an inset \(r_0=6Hd B_d\). Let \(\mu_i^\pm\) denote unnormalized summation by \eqref{eq:cmodel} with marks and deviations from the reference confined to \(X_i^\pm\). All these sums use the same sequence of perfect lifts. The ambient regions \(T_i\) leave room to define weights before imposing these restrictions.

At step \(i\) write \(T=T_{i+1}\), \(b=b_i\). Use the full list \(\mathcal A\) of small species in \(bT\) and the large placements there to define the next weights by Section~\ref{sub:gas}. For the two reconstructions restrict the actual markings respectively to \(bD^\pm\), with
\[
 D^+=\Pi_{i+1}(6d-3i),\qquad D^-=\Pi_{i+1}(6d+3i+2).
\]
Thus \(bD^+=X_i^+\). In the upper direction the new effective region contains the pads of all placements in \(bD^+\). In the lower direction \(X_{i+1}^-\) lies inside \(D^-\), and even the \(36b\)-neighborhood of \(bD^-\) is inside \(X_i^-\). By Section~\ref{sub:ccontain}, confinement of the marked set to a rectangle in physical coordinates is equivalent to confinement in intrinsic coordinates. The grid change is the identity outside the rectangle.

The new weights used on \(X_{i+1}^+\) have the required translation covariance. For completeness, if a component and its translate fit there, translate each local presentation, shifting the child marks by a multiple of \(b\). The pads in such a presentation are uncut, since even the outer effective region is at distance at least \(2H\) from the ambient boundary. All contacts and all small species from any short excluded term still have their full inspection margins. The latter assertion uses the span \(100Lb\) and exclusion range \((L+2)b\). The rooted coefficients in a selection only use species in the selection. For the small weights use privacy to change the translated reference back to the prescribed one. For the raw weights use translation of the actual collar and contact readings. These operations and their inverses preserve every factor, including all tests on the pads. Where a weight on an additional translate is needed in forming a list, one can extend by translation from the effective region and put zero on shapes with no representative there. This procedure preserves \eqref{eq:ccost} and treats both signs of the comparison alike.

\medskip\noindent\textbf{One comparison.}

For a nonnegative test \(G\) on the child states there are positive kernels \(Q_i^\pm\) from parents to children such that
\begin{equation}\label{eq:ccomparison}
 \begin{aligned}
 \mu_i^+(G)&\le e^{A_i+2\delta_i^+}\,\mu_{i+1}^+(Q_i^+G),\\
 \mu_i^-(G)&\ge e^{A_i-2\delta_i^- -c_i}\,\mu_{i+1}^-(Q_i^-G),\\
 A_i&=|T|\log N_i+\lambda(\mathcal A),\qquad
 \delta_i^\pm=|T\setminus D^\pm|e^{-K_i/8},\\
 c_i&=|T\setminus X_{i+1}^-|\log N_i .
 \end{aligned}
\end{equation}
The upper kernel has mass at most one and the lower has mass one on every positive parent. Every child of positive kernel weight there has a reconstruction as in Sections~\ref{sub:coststep}--\ref{sub:gas}.

First compare the scalar factors. Let \(\mathcal A^\pm\) be the sublist with marks in \(bD^\pm\). Every removed species has a pad meeting \(T\setminus D^\pm\), at a block containing one of its marks. Hence \eqref{eq:croot} bounds the change of \(\lambda\) by \(\delta_i^\pm\). The change of the logarithm of the short exclusion factor, for any large family, has the same bound. For any selection contained in the sublist, every selected \(v_X\) is unchanged, since \(a_X\) and the compatibility of \(X\) with the large family are unchanged.

Here is the kernel construction in detail. Split each positive parent mass into its summands on the full list, retaining the large placements and selected sets. On the upper side discard summands whose large species or selected sets do not fit the sublist region. On the lower side no such deletion occurs, since the pads are in \(X_{i+1}^-\). Restore the small gas on the corresponding \emph{sublist}, conditional on the large family, with its own normalizer. Resolve the raw changes and the lists as in Section~\ref{sub:gas}. In the upper direction discard outcomes failing the prescribed child restrictions, including agreement with the lifted reference on the exterior. In the lower direction overwrite the exterior lists as specified below \emph{before} generating the child and evaluating \(G\). Divide the resulting masses by the original parent mass, with no renormalization for discarded terms. These operations give the asserted kernel masses. Replace the full scalar and short factor on each summand by their sublist values. The pointwise factor error in either direction is at most \(e^{2\delta_i^\pm}\).

For fixed parent labels and large family the reconstructed child and its test are independent of the auxiliary selection. On the upper side every selection on the sublist fits in \(X_{i+1}^+\). On the lower side some long selections on the sublist can have pads extending outside \(X_{i+1}^-\). To bound the retained sum from above, drop this restriction on the auxiliary pads and sum over all sublist selections, keeping the labels and large family fixed. Positivity permits this enlargement. Only now does summation over the selections in \eqref{eq:crestore} restore the full small-gas normalizer of that sublist. In the lower comparison the enlargement bounds the sum and leaves the original reconstruction kernel unchanged.

\noindent\textbf{Upper comparison.} Start from any child of positive weight in \eqref{eq:cmodel}. Recover its marked species and grid. Read the intact records after the small repairs, and at the large cuts store the raw values and contact lists. The local inverse recovers the parent labels and lists wherever required, agreeing with the reference beyond the enlarged region by locality. All the large placements and the members of any auxiliary selection on the sublist have marks in \(bD^+\). A pad extends at most \(H+1\) parent sites beyond this region in any direction, whereas the inset decreases by \(3Hf_{i+1}\ge3H\). Thus every needed pad fits \(X_{i+1}^+\). The ignored labels and lists on the cuts range over all \(\prod_\gamma d_\gamma\) choices, exactly paying their denominators. Every child weight is included.

\noindent\textbf{Lower comparison.} Take any retained parent summand and all its reconstructions. Overwrite precisely the lists of \(T\setminus\Pi_{i+1}(6d+3i+1)\) by the prescribed exterior lists. This keeps every coordinate needed for changes in \(bD^-\), including the contact lists and the lists for small species. Every block depending on a remaining free list lies in \(X_i^-\). The generated exterior is therefore the specified lift, and the checks at the outer boundary hold. Inside, the child tests follow from generation or the explicit tests touching a stored region. Given the child and marks, the coordinate change and all stored labels are recovered. The remaining atom records are uniquely determined as in Section~\ref{sub:coststep}, and reading the lists and the contacts recovers the nonerased choices. After summing out the auxiliary selection, the only possible multiplicities are the ignored choices \(\prod_\gamma d_\gamma\) and the original exterior lists. The overwritten set lies in \(T\setminus X_{i+1}^-\), so its old lists have at most \(N_i^{|T\setminus X_{i+1}^-|}=e^{c_i}\) possibilities. The overwrite pushes the entire sampled mass onto valid children, even when several outcomes give the same child. This proves the second inequality, with all restrictions valid also for \(G\) supported on any chosen set of outcomes.

Positivity allows successive applications of \eqref{eq:ccomparison} by composition. At fixed depth the entire difference between upper and lower exponents is bounded by a constant times \(n^2\). For example each removed strip has at most \(6(9Hd B_d)n^2\) sites by counting its six faces. Thus the difference is at most
\[
      d(9Hd B_d)\big(24+6\max_{i<d}\log N_i\big)n^2 .
\]
This is the estimate used below. In particular the common exponents \(A_i\) can depend on the finite construction.

\medskip\noindent\textbf{Scalar density for consistent activities.}

There is also a volume density when the list is obtained by restricting one translation-covariant gas on the whole lattice. Set \(c_X=a_X\) for short sets and \(c_X=-|a_X|\) for long sets. Anchor each nonempty \(X\) at the lexicographically first parent block containing a mark of \(X\). The sum \(\lambda_\infty\) of \(c_X\) anchored at zero converges absolutely by \eqref{eq:croot}. If \(\mathcal A_l\) retains all species with marks in a cube of \(l^3\) parent blocks, then
\[
       |\lambda(\mathcal A_l)-l^3\lambda_\infty|
         \le 600000 e^{-K/8} l^2 .
\]
Indeed all translations with anchor in the cube contribute except those reaching out. For a given anchored set there are at most \(6l^2\lceil Lm_X\rceil\) missed placements by the span bound. Since \(\lceil Lm_X\rceil\le L e^{Km_X/2}\), \eqref{eq:croot} gives the error. The paired finite argument in \eqref{eq:ccomparison} needs no infinite-volume extension consistent across different boxes.

\section{Realization on the simple cubic lattice}\label{sec:physical}

\subsection{A finite realization with a display bound}\label{sub:crealization}

For a general theory of finite spin simulation see \cite{DC}. Here the simulation must control a thermal average of every physical spin and tolerate simultaneous independent changes of all bond coefficients. The identity we use retains the joint weight of the microscopic configuration and the decoded data.

Let \(\mathcal A=\{-1,1\}\times\mathcal D\) with \(\mathcal D\) finite and nonempty. Let \(F\) be a Boolean predicate on the center and six face neighbors, invariant under simultaneous reversal of their signs. Write \(F_z\) for its translate and \(A_z\) for the sign of the label \(a_z\). Fix \(\eta>0\).

There is a cubic period of side \(p\), with \(V=p^3\) microscopic spins, and a rational table of nominal nearest-neighbor pair coefficients. The geometry is fixed before choosing \(K>0\). For each \(K\) we scale the table by a positive integer \(\lambda\) and choose a nonempty rational open box of independent edge variations avoiding zero in every coordinate. For every table in this box, every \(\beta\in[1,2]\) and every cubic torus of cells \(\Lambda=(\mathbb Z/l\mathbb Z)^3\), \(l\ge1\), the physical zero-field partition sum times a positive spin-independent factor equals
\begin{equation}\label{eq:ctorus}
 \sum_{a\in\mathcal A^\Lambda}\ \sum_{H\subseteq\Lambda}
   \prod_{z\notin H}\mathbf1_{F_z(a)}
   \prod_{S\in\Comp(H)}\psi_S(a).
\end{equation}
Components use sup-adjacency on the torus. The activities use only labels on the union of the stars centered in \(S\), are even under simultaneous reversal there, and obey
\begin{equation}\label{eq:cbounds}
                       e^{-4\lambda |S|}\le\psi_S(a)\le e^{-K|S|}.
\end{equation}
They are covariant under translations by period cells. The identity, locality, symmetry and bounds hold also for individually perturbed edges in each cell within the tolerance of Section~\ref{sub:cbox}. In that case translation of an activity includes translation of its environment.

There is a nonnegative joint weight with the two sides of \eqref{eq:ctorus} as marginals, retaining the physical spins on one side and the labels and marks on the other. At every point of its support,
\begin{equation}\label{eq:cdisplay}
 \left|\frac1V\sum_{v\in\text{physical cell }z}\sigma_v-A_z\right|
                    \le 2\eta+2\mathbf1_{z\in H}.
\end{equation}
In particular the field used to measure the magnetization gives the same weight to every microscopic spin. No pinning field is part of the interaction.

\subsection{The finite scalar energy}\label{sub:cselector}

\noindent\textbf{Terminals and copies.}
At a cell retain a sign \(A\) and one further terminal \(t_i\) for each \(i\in\mathcal D\). The raw data are the bits \((1-A t_i)/2\). A valid word has exactly one bit equal to one, at the encoded letter. Decode an invalid word to a fixed default letter, keeping \(A\). All raw assignments remain in the partition sum. The predicate on raw star inputs requires validity of all seven words and acceptance of the decoded star.

Make individual copies of each terminal for the star tests that use it. A line of equality edges from a root to successive copies has cost the number of mismatches. One distinct copy serves each occurrence. Give the retained sign a further line of \(m\) copies to allow enlargement of the cell. This distribution network will be called the bus. A mismatch costs \((1-st)/2\) for signs \(s,t\). At fixed terminal values the bus has exactly one zero-cost assignment, and every nonzero cost is at least one.

\noindent\textbf{A quadratic predicate.}
A star test takes one copy for each of the required terminals of its seven cells. Use the copy of the central sign as reference \(R\). Represent each input sign \(s\) by \(x_s=(1-Rs)/2\). By symmetry this vector \(x\) determines the raw predicate. Let \(f(w)\) be the acceptance bit of the raw array with bits \(w\), interpreting bits as signs in the same convention. For each possible input pattern \(w\) introduce one private selector bit \(y_w\), and introduce one more bit \(u\), all represented by signs relative to \(R\). Use the penalty
\[
      1+u+\sum_w y_w\bigl(2d_{\rm H}(x,w)+2(1-f(w))-1\bigr),
\]
where \(d_{\rm H}\) is Hamming distance. Every coefficient except possibly that of \(y_x\) is at least one. The latter is \(-1\) exactly at an accepted input. Hence zero cost occurs precisely on acceptance, with \(y_x=1\), every other selector zero and \(u=0\). All other costs are at least one. At every input the choice \(y_w=0\) for all \(w\), \(u=1\) has cost exactly two.

For fixed \(w\), the distance is affine in \(x\). The identities
\[
   x_s=\frac{1-Rs}{2},\qquad
   x_sx_t=\frac{1-Rs-Rt+st}{4}
\]
therefore express the penalty as a rational constant minus a finite sum of rational pair terms. This step uses finiteness of the one predicate installed at rank zero. It requires no uniform evaluation of the higher-rank programs by individual physical spins.

\noindent\textbf{Separate occurrences.}
For an expression \(c-\sum_e J_e s_e t_e\), extend each original sign into a line with a distinct position for each pair endpoint it supplies. Use the indicated positions in the pair expression. Charge
\[
                           1+|c|+\sum_e|J_e|
\]
per broken equality on these private lines. If any equality fails, even the most adverse signs in the pair expression leave cost at least one. Otherwise one recovers the original expression and the copies are unique. This degree reduction gives each interior copy at most a predecessor, a successor and one pair edge. Each bus tap serves only one test line. The retained sign has a spare downward incidence.

To route a pair, carry its endpoints along separate private arms by equality edges and place the original coefficient on the final bond between arm tips. For each group of terms, bus or test, the new mismatch cost can be taken as one plus the sum of absolute pair coefficients in the group after degree reduction. The constant of each group is nonnegative. For the selector expression this follows also by averaging its nonnegative value on independently uniform signs, after incorporating any constant pairs into the constant. The same estimate proves a gap of one if any arm fails. With correct arms the previous energies are recovered. Thus the test has a unique zero filling on a true input, none on a false input, and a specified cost-two filling at every input. All these assertions include the private copies and subdivisions.

\subsection{Routing and display}\label{sub:cwire}

We give an integer placement to control the number of spins that need not display the retained sign. Enumerate the vertices and edges of the degree-reduced graph in one period, with \(v_0,e_0\) their counts. Edges are internal or go to a face neighbor. Orient each cross-cell edge in the positive direction, and number incidences separately. Set
\[
                      M_*=64(v_0+e_0+1),\qquad p=64M_* .
\]
Indices start at zero. We describe both halves of every edge in local cell coordinates, using a final unit bond across the corresponding face for a cross-cell edge.

Place vertex \(i\) at \((24i+10,10,10)\). Assign its incidences to distinct coordinate directions, reserving the downward one at the sign to be displayed. In the following local coordinates omit the \(24i\) in the first component. From the vertex run the two first-axis exits along that axis to \(x=12,8\), respectively. Run the second-axis exits to \(y=12,8\) and then to \(x=14,6\), respectively. Run the vertical exits to \(z=12,8\), then to \(y=14,6\), then to \(x=16,4\), respectively. Finish each exit by going vertically to height 20. These six paths meet only at the vertex. All terminal columns have distinct even first coordinates, also between vertices.

For edge \(e\) let \(a_e=M_*+4e\). Index its two arms by \(t=0,1\), taking \(t=1\) at the positive face of the home cell for a crossing. Use
\[
 \begin{aligned}
    L_t&=2M_*+2e+t,\qquad T_e=3M_*+2e,\\
    G_t&=a_e+2t\,\mathbf1_{\text{first-axis crossing}},\\
    J_t&=a_e+2t\,\mathbf1_{\text{second-axis crossing}} .
 \end{aligned}
\]
From the column \((x,y,20)\) rise to height \(L_t\), move to row \(h_t\ge4M_*\), run along the first axis to \(G_t\), and return in the second coordinate to \(J_t\). The following final segments give neighboring tips.
\begin{itemize}
\tightlist
\item For an internal edge stop there. The two endpoints have equal first and second coordinates and consecutive heights.
\item For a first- or second-axis crossing go vertically to \(T_e\), then along the crossing axis to coordinate \(0\) or \(p-1\) according as \(t=0\) or \(1\).
\item For a third-axis crossing go vertically to height \(0\) or \(p-1\) according to \(t\).
\end{itemize}
All runs at the \(L_t\)'s are in distinct planes. Their first segments are on the distinct columns below \(M_*\) in the first coordinate, their first-axis segments have second coordinate at least \(4M_*\), and the return segments are on the designated gate columns. The exit shafts have both horizontal coordinates in \([M_*,2M_*)\), in separate four-coordinate intervals for different edges. For a first-axis crossing the two shafts have distinct first coordinates. For a second-axis crossing the returning segment on the higher level stops two rows before it could meet the lower shaft. For a third-axis crossing the shafts go in opposite directions from consecutive heights. The final horizontal segments lie above the working levels. Different edges have separate exit heights and avoid each other's shafts by the fixed transverse coordinate. These observations prove disjointness except at the intended vertices. They also cover coincident neighboring cells on a small torus, since the incidence slots are distinct.

One can make all arm lengths exactly \(96M_*-t\). At \(h_t=4M_*\) the length is at most this bound. Indeed the initial exit takes at most 24 steps, the rise at most \(3M_*-20\), the three horizontal segments at most \(10M_*\), and the final segments at most \(68M_*\). The parity of the length is \(t\bmod2\), by the endpoint coordinates. Increasing \(h_t\) by one adds two steps, so the required adjustment stays below \(p\). In particular the set \(\mathcal S\) of routed sites in a physical cell has
\[
                   |\mathcal S|\le v_0+192 M_* e_0\le p^2 .
\]

\noindent\textbf{Filling the cell.}
Each connected component of the unused sites inside the cell touches a routed site. Select one such site as its anchor, giving priority to the retained sign. Require equality on adjacent unused sites and at their contacts with the chosen anchor. These edges have unit mismatch cost and belong to the distribution penalty. For prescribed routed spins the filling of zero additional cost is unique.

We show that all but at most \(17p^2\) sites are in the component attached to the retained sign or carry that sign when the distribution penalty vanishes. Exclude the strip \(y<15\), the sites of \(\mathcal S\), and the immediate first-axis predecessors of sites of \(\mathcal S\) in the cell. This excludes at most \(15p^2+2|\mathcal S|\) sites. From any remaining point with even first coordinate one can step to the next odd first coordinate, since \(p\) is even. At odd \(x\), fixed \(z\), the line \(15\le y<p\) meets at most one routed site. The initial exits have \(y\le14\), the columns and shafts have even \(x\), and a first-axis run at this height has a single row, either \(h_t\) or \(a_e\). Thus one can walk to row 15 or \(p-1\) without meeting a routed site. At odd \(x\) either row is free down to height zero. On the bottom face only the low third-axis exits are occupied, at first coordinates at least \(M_*\) and rows \(a_e\). Walk in the chosen row to the first coordinate of the retained sign, then to row 10, and rise to just below that sign. The reserved downward incidence makes this last path free. This proves the asserted display bound. The extra \(m\) taps in Section~\ref{sub:cselector} ensure \(p\ge m\), so \(17\le\eta p\) can be attained before the choice of suppression.

\noindent\textbf{Ownership.}
Group the spins by the cell whose bus or test uses the corresponding private variable. A test arm can lie in the adjacent cell supplying an input. Give all sites of an unused component the owner of its anchor. At each fixed offset in a physical cell the map between physical and owner cell indices is a fixed translation. Hence regrouping is a permutation, with exactly \(V\) signs per owner. An owner lies at most one face step from its physical site in cell units. The part of the display just exhibited is owned by the sign's own cell.

For example, follow \(t_i\) from cell \(z\) along its bus to the copy used by the test at \(z+e_1\). The bus copy belongs to \(z\). The private continuation from this tap towards that test belongs to \(z+e_1\), even on the segment placed inside \(z\). The routing uses disjoint sites for different occurrences. If a perturbed bond starts in \(z\), its endpoints lie in \(z\) and either \(z\) or a face neighbor. Each endpoint's owner is at most one further face step away. This is the source of the radius two below.

Write \(E^U_z\) for the distribution penalty of owner \(z\), including unused-site equalities, and \(E^T_z\) for its private test penalty. The first is a function of this owner's state. It is zero exactly when the bus is correct and the unused sites follow their anchors. Some anchors can be test spins, so this last condition is imposed at their actual values. The ports of a zero-cost bus are fixed by the raw terminals alone. The test sees the owner state and only the bus ports of its star. Thus, given the raw terminals and clean incident buses, a true test fixes the entire remaining zero-cost owner state uniquely. All energies are invariant under reversal. Summing them gives a constant \(c_\Lambda\) minus the nominal pair sum \(\sum_e J^0_e\sigma_{e^-}\sigma_{e^+}\), with rational \(J^0_e\) and unused edges allowed to have coefficient zero.

\subsection{A positive expansion of microscopic weights}\label{sub:cflags}

Take \(J_e=\lambda J^0_e+\delta_e\), with \(|\delta_e|\le\epsilon\) on every edge, including the unused ones. Let \(P_z\) be the \(3V\) positively directed physical edges starting in cell \(z\). Multiplying the physical weight by
\(\exp\{\beta(\sum_e|\delta_e|-\lambda c_\Lambda)\}\)
gives exactly the product over \(z\) of the three factors
\[
 \begin{aligned}
 e^{-\beta\lambda E^U_z}&=\mathbf1_{E^U_z=0}+R^U_z,\\
 e^{-\beta\lambda E^T_z}&=\mathbf1_{E^T_z=0}+R^T_z,\\
 \exp\!\left[\beta\sum_{e\in P_z}
     (|\delta_e|+\delta_e\sigma_{e^-}\sigma_{e^+})\right]&=1+R^P_z .
 \end{aligned}
\]
The first two remainders vanish on zero cost and otherwise are at most \(e^{-\beta\lambda}\). The third is nonnegative and at most \(e^{6\beta V\epsilon}-1\). Put \(\rho=\max\{e^{-\beta\lambda},e^{6\beta V\epsilon}-1\}\).

Expand the product by three binary choices per owner. Denote the sets of centers choosing remainders by \(U,T,P\), respectively, and write \(D^{+k}\) for the closed sup-neighborhood of radius \(k\). Mark precisely
\begin{equation}\label{eq:chalo}
                           H=U^{+1}\cup T\cup P^{+2}.
\end{equation}
A failed bus can affect the tests of its star. The two ends of a perturbed edge in \(P_z\) have owners within distance two of \(z\). Thus the mark in \eqref{eq:chalo} covers every owner read by an active perturbation and every test which could receive an incorrect bus value. Each individual contribution to \(H\) is connected and contains at most \(5^3\) cells. These statements hold for every \(l\ge1\) since repeated residues in a torus ball are counted once.

\noindent\textbf{Local summation.}
Decode the terminal words to a label field \(a\). In a nonzero summand, any unmarked center has zero test cost and all buses in its star are clean. Hence all seven words there are valid, \(F_z(a)\) holds, and that owner has the unique clean assignment. A raw word at a marked site can be invalid only if its entire star is marked. By connectivity this star then lies in one marked component.

For a fixed component \(S\), define \(\psi_S(a)\) by summing over its owner states and flags with the following restrictions. Their decoded labels must be \(a|_S\), their flag footprints must have union exactly \(S\), and a raw word must be valid unless its star is contained in \(S\). Multiply the selected local factors at centers of \(S\), supplying the clean ports of \(a\) outside \(S\). This uses only the union of the stars of \(S\). No active perturbation reads an owner outside it. A bus of a marked site touching an unmarked test has no bus flag and must have the correct ports in every nonzero summand. Thus when the unmarked tests of \(a\) hold, filling the outside owners canonically gives exactly the omitted factors, all equal to one. Invalid words that project to the same letter are counted by the sum over owner states. No restriction has been imposed on the physical partition sum before this expansion.

A single flag footprint cannot join distinct marked components. Different components share no summed variables, though they may read common exterior labels. These observations prove both directions of the decomposition \eqref{eq:ctorus}. Reversal acts bijectively on the physical states, preserving the choices of flags and reversing the labels. This gives evenness, and translating the same assignment proves covariance for a periodic table.

By \eqref{eq:chalo}, a flag covers at most \(5^3=125\) cells, so at least \(|S|/125\) active flags are necessary. Suppose \(\rho<1\). The \(V\) signs and three binary flags per owner include all raw preimages and all other choices. Consequently
\begin{equation}\label{eq:csuppression}
                         \psi_S(a)\le
                  \left(2^{V+3}\rho^{1/125}\right)^{|S|}.
\end{equation}
For the lower bound use the valid words of \(a\), clean buses, and just the test flag at every site of \(S\). Use the cost-two filling of each such test, with all private copies and unused-site equalities satisfied. The contribution is \(e^{-2\beta\lambda |S|}\), at least \(e^{-4\lambda |S|}\) on the stated interval. This bound holds for the local weight itself even if the unmarked part of \(a\) fails an exterior test.

Keeping each physical state and its flag choices with their product weight gives the joint representation. Summing over the flags restores the original spin weight with the stated constant, and summing at fixed \(a,H\) gives the corresponding summand of \eqref{eq:ctorus}. At \(z\notin H\) the distribution penalty vanishes, so all but at most \(17p^2\) spins of the geometric cell equal \(A_z\). At a marked cell the discrepancy is at most two. This proves \eqref{eq:cdisplay} on the support of the joint weight, including all spins used for the apparatus.

\subsection{An open box of independent couplings}\label{sub:cbox}

The following choices avoid a search for transcendental inequalities. For rational positive \(\eta,K\) in lowest terms take the number of extra taps \(m=18\operatorname{den}(\eta)\), so \(17<\eta p\). After constructing the nominal table, set
\[
 \begin{aligned}
  \lambda&=125\bigl(\operatorname{num}(K)+V+4\bigr),\\
  \mu_*&=\min\bigl(\{1\}\cup\{|J^0_e|:J^0_e\ne0\}\bigr),\\
  \epsilon&=\min\left\{\mu_*/8,\ \frac{1}{100(V+1)4^\lambda}\right\}.
 \end{aligned}
\]
Indeed \(\lambda>125(K+(V+3)\log 2)\). For \(x=12V\epsilon\) we have \(0\le x\le1/2\) and \(e^x-1\le2x<4^{-\lambda}\le e^{-\lambda}\). Thus \eqref{eq:csuppression} gives the upper bound in \eqref{eq:cbounds} for every real \(\beta\in[1,2]\). Arbitrary real targets follow by decreasing \(\eta\) and increasing \(K\) to rational targets. In this order the geometry depends only on the alphabet, the predicate and the chosen display tolerance. These formulas specify the numerical margins once the finite table and its placement are fixed. No uniform coding of arbitrary presentations of a predicate is assumed.

For a nonvanishing table use centers \(\lambda J^0_e\) on nominally occupied edges and \(\epsilon/2\) on nominally zero edges. Take open intervals of radius \(\epsilon/4\) about these centers, independently in each of the \(3V\) edge coordinates. Their product is contained in the allowed tolerance and avoids zero. This radius can be extremely small. Each of the \(3p^3\) signs is fixed, and all magnitudes vary independently within one period, then repeat. The degree statement requires this periodicity. It implies no such conclusion for arbitrary aperiodic perturbations or for the homogeneous ferromagnet.

In particular a rational witness exists by taking all midpoints and \(\beta=1\). The finite choices above specify how to realize a given predicate once the constants and its truth table are fixed. The proof needs only the existence of a suitable period and box. We have neither enumerated the resulting microscopic table nor extracted an executable compiler from the formal proof. No practical upper bound on the cost of producing this example is intended.

In fact a single box with rational endpoints works on any prescribed inverse-temperature interval \([a,b]\) with \(0<a\le b<\infty\). Choose positive integers \(q,d\) with \(aq>1\) and \(d>\max(q,bq)\). Starting with the preceding admissible \((\lambda,\epsilon)\), use
\[
       \lambda_j=j\lambda,\qquad \epsilon_j=j\epsilon/d
       \qquad (1\le j\le d).
\]
The two quantities \(e^{-\lambda_j}\) and \(e^{12V\epsilon_j}-1\) are each at most \(e^{-\lambda}\), where the right side uses the original penalty. Thus the upper bound in \eqref{eq:csuppression} still works. The lower weight bound can use \(e^{-4d\lambda |S|}\) throughout. Denote the box for the index \(j\) by \(\mathcal B^{(j)}\). Use \(\mathcal B^{(q)}\) as the physical box for the entire interval. For \(\beta\in[a,b]\) take \(k=\lfloor q\beta\rfloor\). Then \(1\le k\le d\) and \(1\le q\beta/k<2\). Multiplication by \(k/q\) maps \(\mathcal B^{(q)}\) onto \(\mathcal B^{(k)}\), including the centers and radii on nominally empty bonds. Thus the exponents for \((J,\beta)\) and \(((k/q)J,q\beta/k)\) agree at every additive field. The layout and emission schedule are common to these boxes. In the estimates below using \(\beta\le2\), work with the rescaled pair and its corresponding penalty and tolerance. The real estimates transfer first, and the algorithms use the original parameter names. They never have to evaluate the floor of a named real.

For Section~\ref{sub:scalemodel} take \(K\ge2K_0\). For every nonempty support and \(R\ge1\), \(1+|S|/R\le2|S|\), which gives the starting scale bound. Taking \(\eta\le10^{-3}\) bounds the cell error on unmarked sites by \(2\cdot10^{-3}\).

\subsection{Finite boxes and boundary changes}\label{sub:cownerbox}

\noindent\textbf{An exact owner box.}
Realize the cube \([0,n)^3\) inside a cubic torus of side \(n+9\). Keep all the states of the owners in the cube. Outside it prescribe arbitrary labels with valid raw codes and supply their clean ports to the interior. Every interior bus and test is retained, including the tests centered on the faces, edges and corners. Keep a perturbation factor precisely when the radius-two neighborhood of its tail cell lies inside the cube. For the field observable, complete exterior owners by their canonical states, so every physical position has a specified spin.

Here a canonical exterior state is defined even at a rejected star. First extend the exterior labels to an arbitrary fixed reference array on the torus, reversing this array as well when reversing the boundary condition. Encode the labels, copy the terminals along clean buses and use the resulting port values of this array to form the private input \(x\) at each exterior test. Set \(y_x=1\), every other selector zero and \(u=0\). This costs zero on acceptance and two on rejection for these reference inputs. Complete all private copies and arms by equality and all fillers from their anchors. Freeze only the exterior owners of this array. A subsequent change of the interior need not preserve any exterior test. Those tests are omitted, and the retained tests see only the clean exterior ports. The perfect collar used below has the stronger, separate requirement of actual legal tests.

Use \eqref{eq:chalo} with the sup-neighborhoods clipped to the cube. These neighborhoods are connected. Validity is required at a marked site unless all its neighbors \emph{in the cube} are marked. Repeating the summation above gives \eqref{eq:ctorus}--\eqref{eq:csuppression}, both marginals and the display estimate with these conventions. At the boundary the symmetry reverses the exterior labels too. If every site of \(S\) has its radius-two neighborhood inside the cube, its activity is exactly the unrestricted activity with the same labels there. Indeed the admissible flags and their footprints, the owner variables and the ports in the sum are then unchanged. This is a local identity and places no legality condition on the prescribed exterior.

\noindent\textbf{Pressure.}
Take a periodic table in the open box. Include at each physical cell \(z\) the field contribution \(h\sum_{v\in z}\sigma_v\) in the exponent. Its absolute value is at most \(|h|V\), and it depends only on the radius-two owner neighborhood. On the full torus their sum is exactly the uniform field on all microscopic spins by the ownership permutation. Let \(L_n(h)\) be the logarithm of the owner-box sum with this field, subtracting the log of the spin-independent factor of Section~\ref{sub:cflags} for the ambient torus. Using the ambient convention for that constant avoids an additional surface term.

For \(|h|\le h_0\), let \(C_0\) bound the absolute value of a complete local exponent on the full torus, including the field. Such a uniform bound exists by the finite state space and the bounded table. Put \(C_1=6\beta V\epsilon\le12V\epsilon\). On the \(n^3\) retained centers the exponent can change only in the strip where the radius-two neighborhood is incomplete. This strip has at most \(12n^2\) sites. At a changed center compare first to the full exponent with exterior owners set to their canonical values, and then omit its perturbation term. The cost is at most \(2C_0+C_1\). There are at most \(27(n+9)^2\) missing owners. Adjoining them as free states adds \(V\log2\) per owner, and their local exponents cost at most \(C_0\) each. If \(Z^{\rm per}_{n+9}(h)\) denotes the physical torus partition sum, pointwise comparison followed by summation gives
\[
 \begin{aligned}
 |L_n(h)-\log Z^{\rm per}_{n+9}(h)|
 &\le 27(n+9)^2(C_0+V\log2)\\
 &\quad +12n^2(2C_0+C_1).
 \end{aligned}
\]
The estimate is uniform over the exterior labels, which can vary with \(n\). Removing the wrap bonds also costs surface order. Thus \(L_n(h)/(np)^3\) converges for every real \(h\) to the physical pressure per spin \(P(h)\). The right derivative of this limiting function at zero is the same \(M\) as in Section~\ref{sec:general}. This uses no interchange of a derivative with the volume limit.

\noindent\textbf{A prescribed perfect collar.}
For the hierarchy one can place the working cube inside a larger volume with a fixed-width collar of cells. Impose the designated perfect labels outside the working cube, allow marks only inside, and test the remaining stars, including those just outside. With a collar wider than the perturbation neighborhood this gives the unrestricted interior support weights. For a periodic comparison the exterior need only give the required perfect pattern in the region on which these tests are imposed.

The cost of enforcing the collar is at most exponential in its area for a fixed model. Pin the owner states in the collar and in a further band containing all inputs of its incident bus and test constraints to their canonical perfect values. The number of pinned states is of surface order. Conditional on the remaining states, the probability of this assignment is bounded below by the inverse number of pinned configurations times the exponential of minus the maximum change in the exponent. Only boundedly many local terms per pinned site can change, and all are bounded. The required nominal flags are now absent. Given the spins, perturbation flags are independent, and each is absent with probability at least \(e^{-6\beta V\epsilon}\). Forbid these flags wherever their footprints could reach the prescribed collar. This costs another factor exponential in the area, leaving the deep interior unrestricted. The opposite bound follows by dropping the restrictions in a nonnegative sum. The argument remains valid for bounded fields since the field term does not depend on the flags at fixed spins.

This comparison preserves events supported beyond the pinned collar and its guard, in the interior of the physical cube. At zero field their cell averages are controlled by \eqref{eq:cdisplay}, and the uniform probe in the pressure uses exactly those same spins.

\subsection{Boundary comparison for physical events}\label{sub:guard}

Apply Section~\ref{sub:crealization} to \(F_0\) with nondisplay fraction \(\eta<10^{-3}\) and penalty exponent at least \(2K_0\). Its bound \(e^{-2K_0|S|}\) implies \eqref{eq:ccost} at rank zero. Fix the common suppression scale for \(1\le\beta\le2\) and choose an open rational subbox of the allowed perturbations avoiding zero in each coordinate. This includes the bonds assigned zero in the nominal layout. We now work throughout this single box. Until the computability argument all parameters may be real.

In a physical cube of \(n^3\) cells, changing from free to periodic bonds changes the logarithm of any positive weight by \(O(n^2)\). On the torus regroup the spins by owners as in Section~\ref{sub:cwire}. The expansion there is positive. An unmarked owner has the prescribed display on its own physical cell, so the average of that cell differs from its rank-zero sign by at most \(2\eta\). This statement permits arbitrary values at the other sites of the cell.

Let \(\mathcal R\) be the width-\(r_0\) rim with the outermost three layers removed. On \(\mathcal R\) require the reference labels and no marks. For a sufficient restriction use two successive radius-two neighborhoods on the torus,
\[
 G=\mathcal R^{+2},\qquad A=G^{+2}.
\]
Pin the owner states on \(A\) to the canonical states obtained from the reference labels, and choose all three quiet terms at each center in \(G\). Every such center is at least one layer inside the cube, so its entire test star lies in the cube. The bus and test costs there vanish. The pinning set \(A\) can cross the seam, but the construction of its canonical states in Section~\ref{sub:cownerbox} requires no accepted tests on \(A\setminus G\). Equation~\eqref{eq:chalo} shows that no flag outside \(G\) can mark \(\mathcal R\).

To bound the price of this restriction, let \(C_0\) bound the absolute local exponent before expansion as in Section~\ref{sub:cownerbox}. Each pinned assignment has at most \(2^{V|A|}\) preimages. Only centers in \(A^{+2}\) can change their exponents, by at most \(2C_0\) each. Given the spins after pinning, choosing the quiet perturbation terms throughout \(G\) retains at least \(e^{-6\beta V\epsilon|G|}\) of the weight, uniformly in all endpoint spins. Hence the logarithmic cost is at most
\[
 V\log 2\,|A|+2C_0|A^{+2}|+12V\epsilon|G|.
\]
Here \(|\mathcal R|\le6r_0n^2\), and each enlargement multiplies cardinality by at most \(125\).

A physical cube of side \(l\) with start in the inset of width \(r_0+l+6\) lies entirely in the inset of width \(r_0+6\). The owners needed for each cell are within two steps of it. If a needed owner belonged to \(A\), the cell would be within six steps of \(\mathcal R\), yet every such cell is at least seven steps from \(\mathcal R\). Pinning therefore preserves all spin readings in these cubes.

Write \(Z_{\rm tor}\) for the torus sum in the normalization of \eqref{eq:ctorus}. Let \(Z_{\rm guard}\) be its subsum in which the indicated rim has its reference labels and no marks. Use \(Z(E)\) to restrict either sum to an interior shortfall event \(E\), retaining the physical variables. For sides \(l\le B_d\) take all starts at distance at least \(r_0+B_d+6\) from the exterior. Pinning, the preimage count and the quiet choices give the first inequality below. Positivity gives the second.
\[
   Z_{\rm tor}(E)\le e^{O_d(n^2)} Z_{\rm guard}(E),
   \qquad Z_{\rm guard}\le Z_{\rm tor}.
\]
In particular \(Z_{\rm tor}(E)/Z_{\rm tor}\le e^{O_d(n^2)}Z_{\rm guard}(E)/Z_{\rm guard}\). The cost of changing from free to torus weights, in both numerator and denominator, only enlarges the area constant.

The guard sum separates at the fixed rim. Footprints and tests from the outer three layers see only fixed labels towards the interior. The inner terms use the original tests and footprint weights with their collars, with marks and deviations confined to \(X_0^+=X_0^-\). The outer factor is positive and cancels upon normalization. Thus the last ratio uses the normalized inner sum with its conditional reconstruction of physical spins. One may assign the reference sign as a fictitious cell reading outside the inner box, since the event uses only actual readings inside. All comparisons here are at zero field.

\subsection{Following the displayed sign}\label{sub:tracking}

Call an unmarked site good. In each positive reconstruction from rank \(i+1\) to \(i\), the children of a good parent occupy a translated copy of \(Q_z\). Distinct good parents have disjoint child cubes and adjacent good parents have the same translation, by Section~\ref{sub:cembed} outside the large pads. At most one small species can affect a given cube. The changed entries and marks together affect at most \(E=D(2s+1)^3\) sites. Elsewhere the ideal chamber prescriptions hold.

In each cube take the union of all coordinate planes missing these exceptions. The union is face-connected and consists of good sites. Its complement has at most \(E^3\) points because each of their three indices must occur among the exceptions. For cubes sharing a face choose a transverse index clean on both sides, possible since \(2E<b_i\). Thus the unions over a face-connected family remain face-connected. We use even the nonprimary sites of these unions for connectivity.

Starting at one good rank-\(j\) site, iterate this procedure. In a connected family the next translation is common, so the new offset is the preceding offset multiplied by the new block side plus the new translation. Inductively the retained cell positions lie in a single translated cube of side \(B_j\), at their original relative positions. The retained portions belonging to distinct initial sites are disjoint by injectivity at each step, even if the geometric cubes enclosing them overlap. For sign fidelity count a failure at the first loss of a retained site or the first departure from a correct primary chamber. The resulting bound on the lost volume fraction \(\ell_j\) is
\begin{equation}\label{eq:cfidelity}
 \begin{aligned}
 \ell_j&\le\sum_{i<j}\left(\frac{4g}{t_i}+\alpha_i+
                            \frac E{b_i^3}+\frac{E^3}{b_i^3}\right)\\
 &\le \frac{2(4g+4E)}{q_0}+\frac1{512}\le\frac5{512}<0.01 .
 \end{aligned}
\end{equation}
Here \(E^3/b_i^3\le3E/b_i\), and \(1/m^B\le 2/m-2/(m+1)\). Each emission is charged once, irrespective of when it occurs. The same bound holds separately for every good site used as a starting point.

Consequently at least \(0.99B_j^3\) cells in the cube display the prescribed sign with magnitude at least \(0.998\). The signed mean of the whole cube exceeds \(0.97\), even with the worst readings on the remaining cells. Translating the start by any integer vector in \([0,\lfloor B_j/100\rfloor]^3\) changes the mean by at most \(2(1-0.99^3)<0.06\). Thus every such start has mean in the prescribed direction at least
\[
    0.99\cdot0.998-0.01-2(1-0.99^3)=0.918618>0.91 .
\] There are at least \(B_j^3/100^3\) starts per cube. Any one shifted start comes from at most ten original cubes, since they lie in a cube of side \(2B_j\) and their retained portions are disjoint.

At an emission \(e\) at rank \(j\), each good rank-\((j+1)\) site has a negative chamber, whichever sign it carries. The volume of that chamber is at least \(2^{-e-11}b_j^3\). Removing exceptions and passing to the clean planes leaves at least \(2^{-e-13}b_j^3\) good negative rank-\(j\) sites by Section~\ref{sub:scalemodel}. Each supplies the preceding count of shifted starts, in particular with \(X_{B_j}<-1/2\).

At fixed depth \(d\) take starts in a common inset of width \(r_0+B_d+6\). For each of the two counts, losing a cube because some shift fails to fit requires its entire retained portion to lie in a boundary strip of fixed width, by the bound on its diameter. Disjointness charges at most \(O_d(n^2)\) cell volume to all such losses. All remaining readings are physical. If at least half of the \(N^3\) terminal sites are good, then for sufficiently large \(N\) the empirical fractions of starts are bounded below as follows.
\begin{itemize}
\tightlist
\item At every depth \(d\), the fraction with \(|X_{B_d}|>0.91\) is at least \(1/200000000\).
\item For \(d=j+1\) at an emission \(e\), the fraction with \(X_{B_j}<-1/2\) is at least \(2^{-e-42}\).
\end{itemize}
Indeed the respective lower counts before boundary losses are \(N^3 B_d^3/(20\cdot100^3)\) and this quantity times \(2^{-e-13}\), whereas \(n^3/(N^3B_d^3)\to1\).

\section{Exact degree and robustness}\label{sec:degree}

\subsection{The terminal estimate}\label{sub:cterminal}

At the terminal rank \(d\), write \(Z_d^\pm=\mu_d^\pm(\mathbf1)\). The perfect reference with no marks contributes one. There are at most \((2|A_d|)^{N^3}\) states because the marked set determines its components. By \eqref{eq:ccost},
\begin{equation}\label{eq:cterminal}
 \begin{aligned}
       1&\le Z_d^\pm\le(2|A_d|)^{N^3},\\
 \mu_d^+\{|U|\ge N^3/2\}
       &\le (2|A_d|)^{N^3}e^{-K_d N^3/(2R)}
        \le e^{-K_d N^3/(4R)} .
 \end{aligned}
\end{equation}
Let \(E\) be a shortfall in either empirical fraction of Section~\ref{sub:tracking}. Use the conditional probability of \(E\) under the physical reconstruction as the test of the rank-zero state. Apply the upper inequality of \eqref{eq:ccomparison} successively to this test. Every contributing path requires at least half the top sites marked, and every upper kernel has mass at most one. Apply the lower inequality to total mass and retain the perfect terminal term, with each lower kernel of mass one on its support. The common scalar cancels up to the stated area error. Combining with the normalized comparison of Section~\ref{sub:guard}, the free probability of \(E\) is at most
\[
             \exp\big(O_d(n^2)-K_d N^3/(4R)\big).
\]
Here \(n=(N+2Hd)B_d\). The order of limits matters. First fix the depth \(d\) and hence \(B_d\). Even if the constant in \(O_d(n^2)\) is very large, the negative cubic term in \(N\) dominates as \(N\) tends to infinity.

The free and conditional probabilities on \(n^3\) cells differ by factors at most \(e^{12Cn^2}\) by Section~\ref{sub:gibbs}. Thus the shortfall probability tends to zero for every zero-field Gibbs law. For \(\nu\in\mathcal G_0\), the expected fraction equals the corresponding one-block probability. Letting \(N\to\infty\) at fixed depth proves the absolute and negative bounds of \eqref{eq:cold}. Applying the negative bound to the reversed law gives the positive one.

\subsection{Order and the degree of the endpoint}\label{sub:cendpoint}

\noindent\textbf{Proof of Theorem~\ref{thm:C}.} For any cell-ergodic \(\nu\), \(F=\nu Y\) almost surely. If \(|\nu Y|<0.91\), \eqref{eq:cold} would give
\[
             \Delta_{B_d}\ge (0.91-|\nu Y|)^2/200000000
\]
for every \(d\), contradicting \(B_d\to\infty\). Apply this to the ergodic maximizer. Evenness and convexity give \(M\ge0\), so throughout the real parameter ranges of our construction
\[
          M\ge0.91,\qquad P(h)-P(0)\ge0.91h\qquad(h\ge0).
\]
In particular, a maximizing law has \(\nu\{X_l>0.9\}\ge1/10\) at every side, since \(X_l\le1\). The zero-field free probability of this physical event is at least \(e^{-12Cl^2}/10\). Its logarithm per spin tends to zero.

For the assertion about degree, suppose \(J,\beta\) are computable. Finite partition sums and a computable upper bound \(C\) give \(P(h)\) uniformly from a name of \(h\). The secant formula makes \(M\) upper semicomputable. The halting set decides whether some rational positive secant is strictly below any given rational threshold, hence computes a name of \(M\).

Conversely, from any name of \(M\) the search of Section~\ref{sub:variance} finds a side \(l\) with \(\Delta_l<2^{-e-45}\) for a maximizing law. Lemma~\ref{lem:deadline} decides the input \(e\). The model parameters are computable here and may be built into the reduction. This proves equality of degrees in the stated sense. Every name computes the halting set and some name is computable from it.\hfill\(\square\)

\subsection{Effective compactness of the maximizing set}\label{sub:cover}

For comparison with the direct variance test, we record a general optimization argument. See also \cite[Propositions~14--15]{GST} on pressure and effective exclusion of equilibrium laws. For computable \(J,\beta\), relative to \(h\), coverage of \(\mathcal G_h\) by a finite collection of basic rational open conditions on cylinder probabilities is semidecidable. The same holds for the maximizing subset at zero relative to \(M\). In fact stationarity and the conditional equations, together with \(\nu Y=M\) when required, are countably many computable equalities of finite marginal expressions. Their strict violations are effectively open. Enumerate these violations along with the proposed cover. A finite subcover of the ambient space can be certified on a finite probability simplex. Take the union of the cylinder supports concerned, enumerate rational probability vectors on its patterns with common denominator \(q\), and use the resulting mesh. With \(m\) patterns, rounding down and distributing the remaining units gives error at most \(2m/q\) in total absolute mass. Every mesh point extends to a law. Certify one open condition at each point with enough strict margin for this error, using rational enclosures of the finitely many coefficients. A true finite open cover of the simplex has a positive uniform margin by compactness. Searching over finite subfamilies, denominators and precisions therefore terminates exactly for coverage. This also semidecides emptiness with additional finitely many closed rational constraints.

\section{What an individual Gibbs law computes}\label{sec:states}

\noindent\textbf{Proof of Theorem~\ref{thm:D}.}
Keep any real parameter pair in the box and temperature interval of Theorem~\ref{thm:C}. In any stationary zero-field Gibbs law, knowledge of \((a_l)_{l\ge1}\) uniformly and of \(a_\infty\) suffices. Given \(e\), dovetail strict rational upper tests on the dyadic sides for
\[
                          a_l-a_\infty<2^{-e-45}.
\]
The convergence in Section~\ref{sub:cdeadline} guarantees success. Apply Lemma~\ref{lem:deadline} to the first successful side. This search does not require a convergence rate.

For a cell-ergodic law, \(F=\nu Y\) almost surely and \(a_\infty=(\nu Y)^2\). Each \(a_l\) and \(\nu Y\) can be computed from a name of the finite-pattern probabilities by finite sums. The bound \(|\nu Y|\ge0.91\) was proved in Section~\ref{sub:cendpoint} for every such law. Ergodicity here is for the action of \(p\mathbb Z^3\). We do not assume extremality in the full set of Gibbs measures. A maximizing law mixed equally with its spin reversal has mean zero.\hfill\(\square\)

\begin{cor}[One-spin and two-spin observations]\label{cor:rawmoments}
Throughout the real parameter range of Theorem~\ref{thm:C}, every oracle giving the one-spin and two-spin expectations of a cell-ergodic zero-field Gibbs law uniformly in the sites and precision computes the halting set.
\end{cor}
\begin{proof}
Let \(D_l\) be the microscopic sites in the \(l^3\) cells. Then
\[
 \nu Y=\frac{1}{V}\sum_{x\in D_1}\nu\sigma_x,\qquad
 a_l=\frac{1}{(Vl^3)^2}\sum_{x,y\in D_l}\nu(\sigma_x\sigma_y).
\]
Only the one-spin values in the origin cell and the ordered two-spin values in origin-based cubes are needed. For \(D_l\) enumerate \(0\le i<(lp)^3\) by the three base-\(lp\) digits of \(i\). Dividing each digit by \(p\) gives the cell coordinate and the site within the cell as quotient and remainder. The double sum includes the diagonal, whose terms are one. The absolute error of either average is at most the largest error of its summands. Clipping the first average to \([-1,1]\) before squaring bounds the error in \(a_\infty=(\nu Y)^2\) by twice that error. Thus one extra bit of precision suffices for the square. The deadline search now uses only these names, the fixed period and the program for the schedule. It needs no oracle for \(J\) or \(\beta\).
\end{proof}

The same reduction applies to every maximizing cell-stationary law, even a nonergodic one. By Section~\ref{sub:variance}, \(X_l\) converges in mean square to \(M=\nu Y\) for each maximizer, so again \(a_\infty=(\nu Y)^2\). Its one-spin and two-spin expectations, and hence every name of its cylinder probabilities, compute the halting set.

This is a lower bound for individual laws. It gives no upper bound on their information content, or on the degree of \(M\) at noncomputable parameters. For a stationary mixture the first moment alone need not determine \(\nu(F^2)\).

\startpart{III}{Consequences and further questions}{Consequences}

\setlength{\parskip}{.8pt plus .3pt minus .2pt}

\section{Dimensional classification and Gibbs laws}\label{sec:consequences}

\subsection{All dimensions and the rate of approximation}\label{sub:stack}
A modulus for the secants in~\eqref{eq:secants} is a function \(r\)
such that \(|s_n-M|\le 2^{-k}\) whenever \(n\ge r(k)\).

\begin{cor}\label{cor:stack}
For \(d=1,2\) and fixed period, the secants have a computable uniform
modulus on every compact rational parameter box with \(\beta\) bounded
away from zero. For each \(d\ge3\) there is a rational table at
\(\beta=1\) for which \(\deg_T M=\Halt\) and the secants have no
computable modulus even pointwise.
\end{cor}
\begin{proof}
For \(d=1,2\), encode each coordinate of the box, including \(\beta\),
by mapping a base-four expansion in \([0,1]\) affinely onto its closed
interval. Interleave the finitely many digit streams into one sequence
\(w\in\{0,1,2,3\}^{\mathbb N}\). Every sequence gives a valid input
and every point of the box occurs. A prefix of \(m\) digits in a
coordinate leaves uncertainty at most \(4^{-m}\) times the length of
its interval, so the sequence computes parameter names uniformly.

Given \(w,k\), search for an index \(j=j(w,k)\) with
\(s_{2j}-M<4^{-k}\), using Section~\ref{sub:tiling},
Lemma~\ref{lem:line} and Theorem~\ref{thm:B}. The search terminates
by~\eqref{eq:secants}. Record the length \(b=b(w,k)\) of the shortest
initial segment containing every digit read in this computation.
Both \(j\) and \(b\) are unchanged on sequences sharing this segment.
For fixed \(k\) their sum is therefore continuous and bounded on the
compact sequence space.

To obtain a bound effectively, try successive lengths \(L\). For each
of the \(4^L\) prefixes of length \(L\), run the search on its extension
by zeros and test whether \(j+b\le L\). Eventually all tests pass.
Then every sequence agrees with its tested extension throughout the
computation, so \(j\le L\) throughout the box. By monotonicity of the
secants, \(r(k)=2L\) works for every subsequent index, including the
odd indices.

For \(d\ge3\), put the rational midpoint example of
Theorem~\ref{thm:C} on each parallel copy of \(\mathbb Z^3\) and set
the remaining couplings to zero. The partition function on a free
cube of side \(n\) is the cubic partition function raised to
\(n^{d-3}\), also at nonzero uniform field. Division of its logarithm
by \(n^d\) preserves the pressure per spin and hence the derivative.
A computable modulus here would compute \(M\) by evaluating
\(s_{r(k+1)}\) to error \(2^{-k-1}\), contrary to its degree.
\end{proof}

\subsection{Planar Gibbs probabilities and periodic fields}\label{sub:probes}
\begin{cor}\label{cor:probes}
On the square lattice the unique spin-flip symmetric member of
\(\mathcal G\) is uniformly computable from the model data. The right
response per spin to a periodic field \(h a_x\) is uniformly computable
from these data, a period for \(a\) and names of its real entries.

The law maximizing \(\nu Y\) in \(\mathcal G\) is uniformly computable
under the promise that it is unique. This applies whenever \(M>0\) or
the Fisher determinant has a unit-torus zero. At every computable
planar input there exists a computable maximizing law.
\end{cor}
\begin{proof}
\textbf{Symmetric law.}
Write \(\widehat\mu\) for the symmetric lift of
Section~\ref{sub:pl-symmetric}. If \(E\) is a cylinder and \(-E\)
its spin reversal, then \(f=(1_E+1_{-E})/2\) is even. Every
\(\nu\in\mathcal G\) has \(\nu f=\widehat\mu(E)\). This also proves
uniqueness among the symmetric laws.

By cell translation and finite summation, it suffices to treat a
complete pattern on a \(k\times k\) square of cells. Group the cells
into disjoint squares of this size, repeating the original bond table
at period \(kp\). Add \(tf\) to the exponent once per enlarged cell.
Let \(R(t)\) be the limiting log partition sum per enlarged cell.
Grouping preserves the zero-field energy. The probe lies entirely
within a cell, so the boundary estimate of Section~\ref{sub:tiling}
computes \(R(t)\) uniformly. The support inequality of
Section~\ref{sub:support}, applied to the disjoint squares, gives
for \(t>0\)
\[
 \frac{R(0)-R(-t)}{t}\ \le\ \widehat\mu(E)\
 \le\ \frac{R(t)-R(0)}{t}.
\]
Each limiting slope is attained by a zero-field law stationary for
the enlarged period. These laws agree on \(f\) by the even-observable
result applied at period \(kp\). Hence the bounds meet. Search over
\(t=4^{-n}\) and evaluation precisions until the certified interval is
sufficiently narrow. This requires no spectral decision.

\smallskip
\noindent\textbf{Periodic field.}
Use the product \(pq\) of the supplied periods of the couplings and
the field. Reduction modulo \(pq\) preserves both original residues.
Write \(M_a\) for the right derivative of the pressure per spin in
\eqref{eq:model} with \(h\sum_x a_x\sigma_x\) in place of the uniform
field term. The proof of Section~\ref{sub:support} maximizes the
weighted cell mean. Averaging a doubled-period law over the four cell
cosets leaves its weighted doubled-cell mean unchanged. Thus the
endpoint argument of Section~\ref{sub:pl-gram}, now with doubled cell
\(D\) of side \(2pq\), gives
\[
 M_a^2=|D|^{-2}\sum_{i,j\in D}a_i a_j G_{ij}.
\]
For a certified gap, compute the sum and take its nonnegative square
root. To obtain error at most \(\varepsilon\), approximate the sum
to error \(\varepsilon^2/4\), replace a negative approximation by
zero and evaluate the square root to error \(\varepsilon/2\).
The bound \(|\sqrt x-\sqrt y|\le\sqrt{|x-y|}\) for \(x,y\ge0\)
covers exact cancellation. In parallel, search for a positive-field secant certified
below the requested error. The field alters no cut bond, so the
estimate of Section~\ref{sub:tiling} still computes the pressure.
Reversal makes it even, so a successful secant test certifies zero
as an approximation. At a node every stationary site mean vanishes
and the secant search succeeds.

\smallskip
\noindent\textbf{Maximizing law.}
Uniqueness in the two stated cases follows from
Section~\ref{sub:pl-gram} and Corollary~\ref{cor:node-unique},
respectively. Under this promise the maximizer \(\mu\) is
cell-ergodic by Section~\ref{sub:support}. For a cylinder \(E\) set
\(g=(1_E-1_{-E})/2\), so \(\mu g=\mu(E)-\widehat\mu(E)\).
Let \(A_n\) average over the \(n^2\)
translations by original cells in a square. For \(a\in\mathbb Q\),
stationarity and Jensen's inequality give
\[
 \bigl(\mu(E)-\widehat\mu(E)-aM\bigr)^2
 \le \mu\bigl[(A_n(g-aY))^2\bigr]
 =\widehat\mu\bigl[(A_n(g-aY))^2\bigr].
\]
The last equality holds because the square is even. Its expectation
is a finite linear combination of computable cylinder probabilities.
We translate by one original cell at a time, allowing overlaps.
Thus ergodicity for the original cell action suffices.

Given rational \(\varepsilon>0\), search over \(a\) and \(n\) for a
right-hand side below \(\varepsilon^2/4\). For each fixed \(a\) the
mean ergodic theorem gives convergence to the left-hand side.
If \(M>0\), a rational \(a\) sufficiently close to
\((\mu(E)-\widehat\mu(E))/M\) makes that limit small enough.
If \(M=0\), uniqueness gives \(\mu=\widehat\mu\), so \(a=0\)
suffices. The search therefore terminates without testing which case
holds. Compute \(\widehat\mu(E)+aM\) to error \(\varepsilon/2\)
using the symmetric law algorithm and Theorem~\ref{thm:B}.

For pointwise existence at computable inputs use this program when
\(M>0\). When \(M=0\), the symmetric law already maximizes the mean,
even without uniqueness.
\end{proof}

Together with the reduction following
Corollary~\ref{cor:rawmoments}, this gives a dimensional contrast
for maximizing laws. Every computable planar input admits a
computable maximizer. No maximizer has a computable name anywhere
in the cubic parameter range of Theorem~\ref{thm:C}.

\subsection{Uniqueness among stationary laws at a node}\label{sub:node-extra}

\begin{cor}\label{cor:node-unique}
If the square-lattice Fisher determinant has a unit-torus zero, there
is exactly one zero-field Gibbs law invariant under translations by
the period lattice.
\end{cor}

\begin{proof}
Lemma~\ref{lem:pl-node} fixes every even cylinder expectation.
Multiplying an odd cylinder function by the spin at the origin gives
an even function. It depends on finitely many bond products, since
one can recover all relative spins along finite paths. Whenever a
path uses a horizontal edge of the row through the origin, replace
that edge by the other three sides of a unit square. The product is
unchanged. Expand the resulting function of finitely many signs in
products and cancel repeated factors. It suffices to show that
\(\mu F=0\) for every \(\mu\in\mathcal G\) and every
\[
 F=\sigma_0\prod_{\{x,y\}\in A}\sigma_x\sigma_y
\]
with \(A\) a fixed finite set of bonds avoiding all horizontal edges
of this row.

Let \(H\) translate by one horizontal period. The two unpaired spins
in \(F(F\circ H^n)\) give the product along the full row segment
from \(0\) to \(npe_1\). For large \(n\) the two copies of \(A\)
share no bonds with one another or with this segment. Apply the
nodal formula of Lemma~\ref{lem:pl-node} with \(a_e=-1,\ b_e=1\)
in~\eqref{eq:pl-gen} on the crossed edges, as in~\eqref{eq:pl-row}.
Order the row coordinates first and apply the diagonal row signs
of Section~\ref{sub:pl-jump}, leaving the other coordinates unchanged. With
\(R_n=\Pi_n\mathcal R\Pi_n\) on the compressed space, the resulting
matrix satisfies
\[
 B_n=\begin{pmatrix}R_n&X_n\\Y_n&D_n\end{pmatrix},
 \qquad
 |\mu(F(F\circ H^n))|^4=|\det(B_n^2)|.
\]
Here \(D_n\) has fixed size. The signs from the row coordinates and
the conversion of disagreements to spin products disappear on
squaring.

The coefficient calculation in Section~\ref{sub:pl-jump} applies
entrywise to the inverse symbol. Each fixed transverse offset
multiplies the integrand by a smooth character, so the same local
expansion gives \(O((1+|k|)^{-1})\) in the longitudinal displacement
\(k\) for the auxiliary endpoints as well. Thus the row kernel
belongs to \(\ell^{4/3}\), and the lists of entries of \(X_n,Y_n,D_n\)
have uniformly bounded \(\ell^{4/3}\) norms. Translating either end
pattern just shifts the relevant sequences. Extend the finite lists
by zero. Young's convolution inequality
\(\ell^{4/3}*\ell^{4/3}\subset\ell^2\) gives uniformly bounded
Hilbert--Schmidt norms for \(R_nX_n\) and \(Y_nR_n\).

It follows that the three border blocks of \(B_n^2\) have bounded
Hilbert--Schmidt norms and, by their bounded ranks, bounded trace
norms. The upper left block is \(R_n^2+X_nY_n\), where the added
product has bounded trace norm as well. Extend the fixed block
similarity of Section~\ref{sub:pl-decay} by the identity on the
border. It preserves these estimates up to a constant factor.
In these coordinates the trace norm estimate there, with the
exterior cutoff sent to infinity at fixed \(n\), gives
\[
 \|B_n^2\|_1\le \dim B_n-\frac{4}{\pi^2}\log n+O(1).
\]
The determinant bound therefore gives \(\det(B_n^2)\to0\).
No inverse of the row compression is needed.

By stationarity, the second moment of
\(N^{-1}\sum_{j=0}^{N-1}F\circ H^j\) tends to zero by Cesàro
averaging of the correlations just estimated. Its mean is \(\mu F\),
which must vanish. The odd and even parts now determine every
cylinder probability, proving uniqueness.
\end{proof}

\subsection{Degrees of stationary and ergodic laws}\label{sub:degreeslaws}
Fix computable parameters as in Theorem~\ref{thm:C}. A name \(X\)
of a law gives its cylinder probabilities uniformly. Complete
patterns on cubes of whole cells anchored at the origin suffice by
stationarity and finite summation. The name is
\emph{low} if its Turing jump \(X'\) has degree \(\Halt\).

\begin{cor}\label{cor:degreeslaws}
For every computable \(m\in[-M,M]\), in particular for every
computable \(m\in[-0.91,0.91]\), there is a nonergodic
\(\nu\in\mathcal G\) with \(\nu Y=m\) and a low name.
For any low name \(X\) of any law in \(\mathcal G\), the limiting
block second moment satisfies
\[
 a_\infty\not\le_T X,\qquad X\oplus a_\infty\equiv_T\Halt .
\]
The upper bound uses a suitable name of the real. The lower bound
holds for every oracle computing both \(X\) and \(a_\infty\).

For every \(\delta>0\) there is a cell-ergodic law
\(\nu\in\mathcal G\) with \(\nu Y>M-\delta\) and a name of degree
exactly \(\Halt\).
\end{cor}

\begin{proof}
\textbf{Prescribing the mean.}
By~\eqref{eq:support} and spin reversal there are laws with means
\(M\) and \(-M\). Convexity gives a law of mean \(m\).
We need no effective information about the mixing coefficient.

Enumerate the pairs of a cylinder and a precision \(k\). For each
pair allow an answer \(j2^{-k}\), \(0\le j\le 2^k\), provided the
probability lies in \([j2^{-k},(j+1)2^{-k}]\). These finite answer
sets give a computably bounded space of names. A finite prefix is
compatible if some law in \(\mathcal G\) of mean \(m\) satisfies
all its constraints.

Incompatibility is semidecidable. Write each constraint as
\(\nu f\le0\) for a computable local function \(f\), using both
signs for an equality. Include \(Y-m\) and \(m-Y\), the cell
stationarity tests and the conditional equations of
Section~\ref{sub:gibbs}. If no law meets all the tests, compactness
of the space of probability laws gives an infeasible finite list.
On its finite support the possible expectation vectors form the
convex hull of the vectors for individual patterns. This hull is
compact and disjoint from the closed negative orthant. Strict
separation gives a nonnegative linear combination of the tests
that is positive on every pattern. By finiteness we may take the
coefficients rational. Enumerating these combinations and checking
strict positivity on each pattern detects every incompatible prefix.
Conversely, compactness supplies a single law for every infinite
sequence of compatible answers.

The resulting nonempty effectively closed class has a low member by
the low basis theorem of Jockusch and Soare \cite{JS}
(see also \cite[Theorem~3.8]{DDS}). To see the oracle bound directly,
consider in turn the open sets witnessing the individual jump
queries. A halting computation reads only a finite prefix.
At each step require avoidance of the next open set if the
remaining class would still be nonempty. The halting set decides
this question, since emptiness is semidecidable by finding a finite
level on which every prefix is excluded. Compactness gives a name
\(X\) satisfying all retained requirements. If avoidance was
impossible, every surviving name answers that jump query positively.
Thus the decisions compute \(X'\), and \(\Halt\le_T X'\) by
ignoring the oracle.

\smallskip
\noindent\textbf{The limiting second moment.}
By strictness of the jump, a low \(X\) cannot compute \(\Halt\).
Theorem~\ref{thm:D} therefore forces nonergodicity. The name
computes all \(a_l\) uniformly, so adjoining \(a_\infty\) computes
\(\Halt\) by the same theorem. In particular \(X\) alone cannot
compute \(a_\infty\).

For the upper bound choose \(X\)-computable rationals \(b_l\) with
\(|b_l-a_l|\le 2^{-l}\). For each \(k\), use \(X'\) to find an
\(l\) for which no \(j\ge l\) has \(|b_j-b_l|>2^{-k}\).
Such an \(l\) exists by convergence, and the excluded condition is
semidecidable in \(X\). Passing to the limit gives
\(|b_l-a_\infty|\le 2^{-k}\). Since \(X\le_T X'\equiv_T\Halt\),
this proves the joint degree assertion.

\smallskip
\noindent\textbf{Ergodic laws near the maximum.}
For rational local \(f\) and rational \(q\), use closed slices
\[
 C(f,q)=\{\nu\in\mathcal G\mid \nu f\ge q\},\qquad
 q<S(f)=\max_{\nu\in\mathcal G}\nu f .
\]
Start with \(f=Y\) and \(M-\delta<q<M\). For each \(\delta\)
we may fix such a rational \(q\) in the program. Visit every cylinder
indicator \(g\) at every precision \(\varepsilon=2^{-k}\).
We refine the current slice by one contained in
\(\{\nu\mid \nu f>q,\ \ell<\nu g<u\}\) with rational
\(\ell,u\) satisfying \(u-\ell<\varepsilon\).

To see existence, let \(s=S(f)\) and let \(v\) be the maximum of
\(\nu g\) among the laws with \(\nu f=s\). Choose rational
\(\ell<v<u\) of the required spacing. Compactness gives \(q<t<s\)
such that \(\nu f>t\) implies \(\nu g<u\). Choose rational
\(\lambda>0\) so small that \(t+\lambda<s+\lambda\ell\), and
rational \(q'\) with
\[
 s+\lambda\ell<q'<s+\lambda v .
\]
Then \(C(f+\lambda g,q')\) has strict slack and works. Indeed
\(\nu f\le s\) forces \(\nu g>\ell\), while \(\nu g\le1\)
forces \(\nu f>t\).

The halting oracle finds such refinements by search. For a
candidate \(C(f',q')\), certify strict slack by finding rational
\(r>q'\) with \(C(f',r)\ne\varnothing\). Check that the candidate
meets none of the three closed half-spaces \(\nu f\le q\),
\(\nu g\le\ell\), \(\nu g\ge u\). The finite certificates above,
now without a prescribed mean, make all four feasibility questions
decidable with \(\Halt\).

The nested slices have a common law by compactness. The shrinking
bounds on every cylinder make it unique and supply a name computable
from \(\Halt\). In any convex decomposition of this law into two
members of \(\mathcal G\) with positive weights, each slice contains
at least one component. By nesting, one component belongs to every
slice and hence equals the common law. This proves extremality.
Conditioning on a nontrivial invariant event would give a nontrivial
decomposition in \(\mathcal G\), so the law is cell-ergodic.
Its mean exceeds \(M-\delta\) by the first slice.
Theorem~\ref{thm:D} gives the reverse reduction.
\end{proof}

\subsection{What a convergence modulus reveals}\label{sub:rates}

For the remaining results fix the box \(\mathcal B\) of Section~\ref{sub:cbox} for a prescribed interval \(I=[a,b]\), \(0<a\le b<\infty\). The endpoints of \(I\) may be arbitrary real numbers. The modulus \(r\) of Section~\ref{sub:stack} need not be increasing.

\begin{cor}[Secant moduli and pressure remainder]\label{cor:rates}
For every real \((J,\beta)\in\mathcal B\times I\), each modulus computes the halting set, without further oracles. At computable parameters the least possible degree of a modulus is \(\Halt\). For every real parameter pair in this region and every \(\alpha>0\),
\[
      \limsup_{h\downarrow0}\frac{P(h)-P(0)-Mh}{h^{1+\alpha}}=+\infty .
\]
\end{cor}

\begin{proof}
Choose an integer \(c\) bounding \(36\sum_{x\in Q,i}|\beta J_{x,i}|\) throughout the region. Boundedness of the box and interval suffices. This single constant is part of the reduction. For program \(e\) and field index \(k\), put
\[
 \rho=2^{-e-44},\qquad m=k+e+49,\qquad u=4^{-m},\qquad
 l=(c+1)4^{2m},\qquad T(e,k)=24l/\rho .
\]
An emission at rank \(j\ge T(e,k)\) has \(B_j\ge j+1>24l/\rho\). The tiling estimate in Lemma~\ref{lem:deadline} gives
\[
       \Delta_l\ge \Delta_{B_j}-12l/B_j>\rho/2
\]
for \emph{every} cell-stationary equilibrium law. The same \(l\) works at all real parameter pairs. Now use a maximizing law. For this law \(\Delta_l=\nu((X_l-M)^2)\). Section~\ref{sub:variance} applies with \(C=\sum_{x\in Q,i}|\beta J_{x,i}|\) and gives
\[
 \frac{\rho}{8}<\frac{\Delta_l}{4}
 \le s_{2m}-M+\frac{c+1}{u l}
 \le s_k-M+\frac{\rho}{32}.
\]
Here \((c+1)/(u l)=u\le2^{-e-49}\). Thus \(s_k-M>3\cdot2^{-e-49}\).

Query \(k=r(e+49)\) once. No emission can occur at or after \(T(e,k)\), so the finite simulation through this rank decides halting. At computable parameters the halting oracle also computes a name of \(M\). With this name and the computable secants, search in parallel for any \(k\) with \(s_k-M<2^{-n}\). Monotonicity gives a modulus, proving the degree assertion.

We record the uniform content of the argument. For every computable choice \(k=k(e)\), infinitely many \(e\) emit at ranks at least \(T(e,k(e))\). Otherwise a finite table of exceptions and simulation to that rank would decide the halting set. At every such \(e\), simultaneously throughout the region,
\begin{equation}\label{eq:common}
      s_{k(e)}-M>3\cdot 2^{-e-49},
      \qquad \Delta_{l(e)}>2^{-e-45}
      \quad\text{for every stationary equilibrium law}.
\end{equation}
Taking \(k(e)=(e+1)^2\) and \(h=2^{-k(e)}\) gives the asserted limsup, since the quotient is \((s_{k(e)}-M)2^{\alpha k(e)}\).
\end{proof}

Theorem~D of \cite{DMo} relates a power bound on the critical isotherm to one-sided computability of an ordering onset. Here the pressure already has a corner throughout the region. The estimate concerns the error after subtracting its right tangent, at every temperature of the interval.

\subsection{Connected correlations in an ergodic law}\label{sub:clustering}
For a cell-ergodic law \(\nu\), write \(C_\nu(z)=\nu(Y\,Y\circ\tau_z)-(\nu Y)^2\), \(z\in\mathbb Z^3\). Then \(\Delta_l\) is the variance of \(X_l\) and tends to zero.

\begin{cor}\label{cor:clustering}
For every real parameter pair in \(\mathcal B\times I\) and every cell-ergodic zero-field Gibbs law, this variance has no computable convergence modulus. For each \(\alpha>0\), \(l^\alpha\Delta_l\) is unbounded. Moreover,
\[
   \sum_{z\in\mathbb Z^3}|C_\nu(z)|=\infty,\qquad
   \sup_{z\in\mathbb Z^3}(1+\|z\|_\infty)^\alpha |C_\nu(z)|=\infty
   \quad(\alpha>0).
\]
\end{cor}

\begin{proof}
For \emph{any} positive computable side \(l(e)\), infinitely often \(\Delta_{l(e)}>2^{-e-45}\). Indeed, use \(24l(e)/\rho\) as the emission deadline in the preceding proof. A computable modulus would contradict this by giving sides accurate to \(2^{-e-45}\). Taking \(l(e)=2^{(e+1)^2}\) gives the unboundedness.

Set \(D_l=[0,l)^3\cap\mathbb Z^3\). By stationarity,
\[
 \Delta_l=l^{-6}\sum_{x,y\in D_l} C_\nu(y-x)
 \le l^{-3}\max_{x\in D_l}\sum_{z\in D_l-x}|C_\nu(z)|.
\]
Suppose a computable integer function \(K\) satisfies, for every \(e\) and finite \(S\subset\mathbb Z^3\),
\begin{equation}\label{eq:covcost}
 \sum_{z\in S}|C_\nu(z)|\le K(e)+|S|\,2^{-e-46}.
\end{equation}
At \(l=(K(e)+1)2^{e+46}\) this gives \(\Delta_l\le 2^{-e-45}\), a contradiction. Absolute summability would give a constant integer \(K\) by rounding the full sum up.

Finally, suppose \(|C_\nu(z)|\le A(1+\|z\|_\infty)^{-\alpha}\) with \(\alpha>0\). Fix integers \(C>\max(A,0)\) and \(d\ge 1/\alpha\). Outside radius \(R(e)=(C2^{e+46})^d\) each term is at most \(2^{-e-46}\). Inside, use the bound \(C\). This proves~\eqref{eq:covcost} with \(K(e)=C(2R(e)+1)^3\). Only the two fixed integers enter this algorithm, even when the putative constants are noncomputable.
\end{proof}

In particular, exponential clustering is impossible for these observations. For \(c>0\), the inequality \(c(1+r)\le e^{c(1+r)}\) turns an exponential upper bound into a power bound of exponent one. The argument leaves open whether the correlation tends to zero.

The indices in~\eqref{eq:common} also give a common subsequence for the two power bounds. With \(k(e)=(e+1)^2\) one has \(l(e)\ge 2^{k(e)}\). Along the same exceptional indices, both \(2^{\alpha k(e)}(s_{k(e)}-M)\) and \(l(e)^\alpha\Delta_{l(e)}\) tend to infinity for every \(\alpha>0\), uniformly over the respective parameters and stationary laws.

\subsection{Magnetization relative to the parameters}\label{sub:typical}
Fix the cubic box \(\mathcal B=\prod_e(L_e,U_e)\) for the prescribed compact
inverse-temperature interval \(I\subset(0,\infty)\). For
\(x\in(0,1)^m\) write
\[
 X_x(n)=\sum_{j=0}^{m-1}\lfloor 4^n x_j\rfloor\,4^{nj},
 \qquad J_e(x)=L_e+(U_e-L_e)x_{\sigma(e)},
\]
where \(\sigma\) assigns a coordinate to each bond in the period cell.
Distinct coordinates give the full box. Repeated indices allow several
couplings to vary together.

\begin{cor}\label{cor:typical}
Throughout \(\mathcal B\times I\), every oracle computing \(J,\beta\) and
\(M(J,\beta)\) computes the halting set. For each \(m,\sigma\), for
Lebesgue almost every \(x\in(0,1)^m\), one has simultaneously for all
\(\beta\in I\)
\[
 \beta\le_T X_x \quad\Longrightarrow\quad M(J(x),\beta)\not\le_T X_x .
\]
\end{cor}

\begin{proof}
From \(J,\beta\) the surface bound and finite partition sums compute
the secants \(s_k\) uniformly. Given \(M\) as well, search in parallel
for a \(k\) with \(s_k-M<2^{-r}\). Since \(s_k\downarrow M\), this
gives a modulus, and Corollary~\ref{cor:rates} gives the first claim.

For \(n\ge1\), unpacking \(X_x(n)\) yields \(\lfloor4^n x_j\rfloor\)
in base \(4^n\). Division by \(4^n\)
recovers each coordinate to within \(4^{-n}\), so \(X_x\) computes
\(J(x)\). Let \(\mu\) be the distribution of \(X_x\) for uniform
\(x\in[0,1)^m\). The length-\(n\) prefix is constant on each of the
\(4^{nm}\) half-open grid cubes of side \(4^{-n}\). Indeed the index
\(d_j\) of a coordinate interval gives \(\lfloor4^k x_j\rfloor\) by
integer division of \(d_j\) by \(4^{n-k}\) for \(k<n\). Thus the
probability of any decidable prefix test is exactly the fraction of
grid cubes passing it, computable by finite counting.

We give the upper cone argument for this distribution. For the classical result of de Leeuw, Moore, Shannon and Shapiro and of Sacks, see \cite[discussion of Theorem~2.4]{HT}. Fix an oracle
program and let \(A\) be the set of oracles on which it computes the
halting set. Let \(U\) be the union of all prefix cylinders witnessing
a wrong answer on some input. Then \(A\cap U=\varnothing\). If
\(\mu(A)>0\), continuity from below gives a finite subunion
\(V\subseteq U\) and a rational \(q\) with
\[
 \mu(U)<q<\mu(A\cup V).
\]
Fix this finite list and \(q\). On input \(i\), for each bit \(y\) and
stage \(n\), adjoin to \(V\) the cylinders on which the program returns
\(y\) on \(i\) within \(n\) steps using only the first \(n\) oracle
entries. The resulting probability is computable by the grid count,
taking a prefix long enough also to test membership in \(V\).
For the wrong bit the union lies in \(U\). For the correct bit these
unions increase to a set containing \(A\cup V\). Searching for a
probability exceeding \(q\) therefore decides the halting set, a
contradiction. Countably many programs give
\(\Halt\not\le_T X_x\) almost everywhere.

Now apply the first claim. For \(I=[1,2]\), assign distinct coordinates to the bonds and take \(\beta=1+x_j\) using one additional coordinate. This gives the assertion for almost every parameter pair. It also holds for almost every table at each fixed computable \(\beta\in I\).
\end{proof}

\subsection{Further questions}
Can a cell-ergodic law of degree \(\Halt\) attain \(M\) exactly? Can a nonergodic law be computable? Other questions concern the minimum cubic period, open boxes in higher dimensions and the cost of the planar algorithm.

\clearpage
\renewcommand{\runningpart}{Formal verification}
\appendix

\section{Formal verification and reproducibility}\label{sec:formal}
The archive \lid{Ising-Threshold-Lean-v2.zip} contains the Lean proofs. The table
uses names relative to \lid{Crystal}. The file \lid{ClaimMap.md} links the
manuscript to declarations, their types and source locations.
\lid{Dependencies.md} traces selected paths through the proofs.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Principal declaration & Source file\\
\midrule
\ref{thm:A} & \lid{Bulk.dimension_threshold} & \lid{DimensionThreshold.lean}\\
\ref{thm:B} & \lid{Bulk.physical_two} & \lid{PlanarPhysical.lean}\\
\ref{thm:C}, \ref{thm:D} & \lid{Bulk.physical_three} & \lid{PhysicalSemantics.lean}\\
\ref{thm:C}, \ref{thm:D} & \lid{Bulk.physical_three_quantitative} & \lid{BrightQuantitative.lean}\\
\ref{thm:C}, \ref{thm:D} & \lid{Bulk.Parameters.joint_box} & \lid{TypicalInputs.lean}\\
\ref{thm:E} & \lid{Fisher.triangular_full} & \lid{PlanarTriangular.lean}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{The observable.}
In \lid{Crystal.Bulk}, a table of type \lid{Couplings} assigns a real number
to each site of the period cell and each positive coordinate direction.
The field multiplies the sum of all microscopic spins.
Theorem \lid{translated_limit} gives convergence of \lid{freeCube}, the
logarithm of the free partition function divided by the number of spins,
to \lid{perSpin} for every field and every sequence of origins modulo the
period. There is no divisibility restriction on the side lengths.
\lid{Crystal.moment} takes the derivative of this limiting function at zero
within \( (0,\infty) \). The physical theorems include existence of the
right derivative. A \lid{BinaryName} supplies, at each precision \(k\),
a code for \((a-b)/c\) with \(a,b,c\) natural, \(c>0\) and error at most
\(2^{-k}\). The predicate \lid{BinaryComputable} requires the existence
of a computable name.

\smallskip
\noindent\textbf{Theorem~\ref{thm:A}.}
The formal statement is
\[
 \text{\lid{IsLeast}}\;\{d\in\mathbb N\mid 0<d\ \land\
 \text{\lid{NoncomputableMoment}}(d)\}\;3 .
\]
The predicate quantifies over a positive period, a computable table
and a positive computable inverse temperature for which the above
moment has no computable name. The proof uses \lid{line_moment} in one
dimension, \lid{planar_named} in two and \lid{rational_material} at
\(\beta=1\) in three. The last declaration uses the coordinatewise
rational midpoint. The complete transfer formula and analyticity appear
in \lid{Line.full_line}. The companion declaration
\lid{least_jump_dimension} gives minimality for exact halting degree.

\smallskip
\noindent\textbf{Theorem~\ref{thm:B}.}
A single finite \lid{Crystal.Plane.Program} precedes the quantifiers
over \(p>0\), \(J\), \(\beta>0\), the name of \(\beta\), the names of the
\(2p^2\) bonds and the requested precision. Its evaluation is partial
recursive relative to the supplied oracle. On every valid
\lid{tableName} it terminates for all \(k\) and returns the \(k\)th
entry of a name for \(M\). Neither a sign restriction nor a spectral
promise occurs. The proof establishes uniform computability without
a running-time bound.

\smallskip
\noindent\textbf{Theorems~\ref{thm:C} and~\ref{thm:D}.}
For computable inputs \lid{physical_three} gives the scalar degree and
the reduction for ergodic laws. For the original interval use \lid{physical_three_quantitative}.
It fixes one \(p>0\), one \lid{Region}, one schedule and one primitive
recursive sequence of scale factors before quantifying over \(J\)
and \(\beta\). The predicate \lid{Region.Inside} imposes independent
strict rational bounds on all \(3p^3\) coordinates. Every interval
has positive length and excludes zero. At all real parameters in this
box and \([1,2]\), the same theorem gives \(M\ge 91/100\),
\(P(h)-P(0)\ge 91h/100\) for \(h\ge0\), and
\(\lvert\nu Y\rvert\ge91/100\) for each cell-ergodic equilibrium.
For computable \(J,\beta\), every name of \(M\) computes
\lid{Spin.Effective.jump} and some name is Turing equivalent to it.

\clearpage
\noindent\textbf{Individual laws.}
The conjunct \lid{OrdinaryLawsRead} quantifies over cell-stationary
probability laws satisfying the Gibbs specification and ergodicity
by invariant events. Each \lid{CylinderName} of such a law computes
the jump. The name gives probabilities of microscopic patterns on boxes of whole cells
anchored at the origin. Cell translation and marginalization suffice
for all finite patterns. The conjunct \lid{MomentsRead} covers any
cell-stationary Gibbs law given the block second moments uniformly
for positive sides and their limit. Neither reduction requires names
of \(J,\beta\). For ergodic laws \lid{block_ergodic} identifies the
limit with \((\nu Y)^2\). The reduction from one-spin and two-spin expectations
is \lid{physical_three_raw_spins}. The construction proves existence of
a finite period without listing its microscopic table.

\smallskip
\noindent\textbf{Theorem~\ref{thm:E}.}
In \lid{Fisher.triangular_full}, \(w\) gives three positive external
weights per square. A positive array \(a\) assigns a weight to every
cyclic triangle edge. The argument \(1-a\) of the matrix is its
variation from the unit internal weights in the signed convention of
Section~\ref{sec:fisher}. The declaration includes reality and
nonnegativity of the determinant on the unit torus, uniqueness and
corner location of any zero, complex nullity two and a symmetric
positive definite angular Hessian there. For the physical specialization,
\lid{Bulk.singular_row_rate} gives the bound \(C(n+1)^{-1/\pi^2}\)
with \(C\) chosen before the stationary Gibbs law, starting site
and row distance in periods. The declarations \lid{Bulk.singular_site}
and \lid{Bulk.singular_derivative} give the two vanishing conclusions.

\subsection*{Corollaries and their joint hypotheses}
The following names are relative to \lid{Crystal.Bulk}. The statement
\lid{Parameters.joint_box} quantifies first over the prescribed interval,
then chooses one period, box and surface constant. Its conclusion includes
\lid{Layers.CommonScales}, \lid{Layers.Conclusions} and
\lid{Parameters.Typical}. In particular the simultaneous estimates use
one choice of the exceptional indices before the parameters and laws
are specified.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declarations\\
\midrule
\ref{cor:rawmoments} & \lid{physical_three_raw_spins}, \lid{ColdLaw.maximizersRead}\\
\ref{cor:stack} & \lid{Layers.compact_modulus}, \lid{Layers.all_higher}\\
\ref{cor:probes} & \lid{physical_two_symmetric}, \lid{LinearProbe.periodic_response}\\
& \lid{physical_two_maximizing}, \lid{computable_maximizing}\\
\ref{cor:node-unique} & \lid{singular_odd_zero}, \lid{singular_unique}\\
\ref{cor:degreeslaws} & \lid{physical_three_law_degrees}, \lid{MomentsRead.low_degrees}\\
\ref{cor:rates} & \lid{Layers.modulus_read}, \lid{Layers.power_failure}\\
\ref{cor:clustering} & \lid{Layers.no_sum}, \lid{Layers.no_power}, \lid{Layers.equilibrium_slow}\\
\ref{cor:typical} & \lid{LawDegree.cone_null}, \lid{Parameters.joint_box}\\
\bottomrule
\end{tabular}
\end{center}

\noindent The code uses complete cell cubes for cylinder queries.
\lid{RawSpinName} instead indexes single spins and pairs of microscopic
spins by positions within a cube. Finite marginalization and
stationarity allow either convention for locations. In the law-degree
statements lowness concerns a name. In the planar maximizing result
the uniform algorithm has a uniqueness hypothesis, whereas existence
of a computable maximizer at computable inputs is unconditional.

The proof paths sometimes differ in presentation. The row identity uses
finite compressions and a convolution square. At a node the proof for
odd tests bounds a finite border using squared Hilbert--Schmidt norms.
For the pressure remainder, arbitrarily small positive fields giving a
quotient above any prescribed real threshold express the infinite
limsup. The measure statement uses Lebesgue measure on the normalized
open cube, with the code of Section~\ref{sub:typical}.

\clearpage
\subsection*{Reproducing the checks}
Download \lid{Ising-Threshold-Lean-v2.zip} from the project repository.
\begin{center}\small
\url{https://github.com/thomasrcoverdale-debug/Ising-Threshold}
\end{center}
\noindent The SHA-256 digest of the ZIP file is
\begin{center}\footnotesize\ttfamily
682309f3d7ed446bb68d31292b9d6295404ccf9320da046088cff742025de470
\end{center}
\noindent The archive includes the manuscript source used for the proof release.
This submission adds the repository links and archive information.
The mathematical text and the locations in \lid{ClaimMap.tsv} are unchanged.

With Lean~4.24.0, Mathlib v4.24.0 and Python~3.9 or later, run the
following from the extracted directory.
\begin{quote}\small
\begin{verbatim}
sha256sum -c SHA256SUMS
python3 Lean/replay.py --manifest
cd Lean
lake update
python3 ../check_pins.py
lake exe cache get
lake env python3 replay.py --jobs 3 --details --kernel
\end{verbatim}
\end{quote}
\noindent The SHA-256 digest of the core proof manifest \lid{Lean/SOURCES.tsv} is
\begin{center}\footnotesize\ttfamily
ea9b713d5f179365989fb0a3868643aefc8a5deaa0eb023f856f4e2226553209
\end{center}
\noindent The dependency check compares the resolved versions with
\lid{Dependencies.lock.tsv}. The final command rebuilds in a fresh directory
with warnings treated as errors. It compares the declaration, axiom and
dependency reports, checks the section index and runs a second pass
through Lean's kernel.

The release records the clean build in \lid{Replay-edition.log}.
The audit covers 1,871 local proof modules. Of the 27,673 declaration
entries, 26 are generated partial helpers. The audit excludes their use
in the logical declarations. The kernel replay checks the remaining
27,647 entries. The complete transitive axiom set is
\lid{propext}, \lid{Quot.sound} and \lid{Classical.choice}.
\lid{CheckFull.lean} checks 180 individual statements. The file
\lid{Applications.lean} supplies ten further checks, including the
bounded seam operator, the sharp side cutoff and the common
subsequence. The kernel replays all 69 entries in this file separately.

This verification covers the mathematical results through their formal
statements. Correspondence with the text, historical comparisons and
bibliographic claims require separate judgment.

\clearpage

\renewcommand{\runningpart}{References}
\phantomsection\addcontentsline{toc}{part}{References}\label{sec:refs}

\end{document}